\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[mathscr]{eucal}
\usepackage[final]{microtype}
\usepackage{booktabs,tabularx,enumitem,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{xcolor}
\usepackage{xurl}
\definecolor{indigo}{RGB}{29,57,101}
\definecolor{ocean}{RGB}{10,94,106}
\definecolor{ember}{RGB}{161,65,32}
\usepackage[pdftex,pagebackref,bookmarksnumbered,bookmarksopen,
            colorlinks,citecolor=blue,linkcolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdfauthor={Xudong Lai and Siyu Liu},
  pdftitle={Exact Divergence Sets of Fourier Series},
  pdfkeywords={Fourier series, divergence sets, unbounded partial sums,
    disc algebra, boundary convergence of Taylor series, conjugate functions},
  pdfdisplaydoctitle=true,pdfstartview=FitH,linktoc=all,bookmarksnumbered=true}
\usepackage[depth=2]{bookmark}
\bookmarksetup{openlevel=1}
\renewcommand*{\backrefalt}[4]{%
  \ifcase#1\or (Cited on p.~#2.)\else (Cited on pp.~#2.)\fi}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi

\makeatletter
\renewcommand{\part}{%
  \clearpage
  \@startsection{part}{0}{\z@}{1.2\linespacing}{.6\linespacing}%
    {\normalfont\large\bfseries\centering\let\@secnumfont\bfseries}}
\renewcommand{\l@part}{\@tocline{0}{3pt}{0pt}{}{\bfseries}}
\makeatother
\newcommand{\outlinepart}[1]{%
  \par\smallskip\noindent
  {\bfseries\hypersetup{linkcolor=black}%
   \hyperref[#1]{Part~\ref*{#1}. \nameref*{#1}.}}\enspace\ignorespaces}
\setlist[enumerate]{label=\textup{(\roman*)},ref=(\roman*),leftmargin=2.3em,
  topsep=.3em,itemsep=.4em,parsep=0pt}
\setlist[itemize]{leftmargin=1.7em,topsep=.4em,itemsep=.35em,parsep=0pt}
\allowdisplaybreaks[1]
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{example}[thm]{Example}
\theoremstyle{remark}
\newtheorem{remark}[thm]{Remark}
\numberwithin{equation}{section}

\newcommand{\T}{\mathbb T}
\newcommand{\D}{\mathbb D}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\U}{\mathbb U}
\newcommand{\CR}{C(\T;\R)}
\newcommand{\CC}{C(\T;\C)}
\newcommand{\AD}{A(\D)}
\newcommand{\cD}{\mathcal D}
\newcommand{\cP}{\mathcal P}
\newcommand{\cE}{\mathcal E}
\newcommand{\cW}{\mathcal W}
\newcommand{\cI}{\mathcal I}
\newcommand{\cN}{\mathcal N}
\newcommand{\cR}{\mathcal R}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathop{}\!d}
\newcommand{\dm}{\dd m}
\newcommand{\eps}{\varepsilon}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ol}{\overline}
\newcommand{\wh}{\widehat}
\newcommand{\wt}{\widetilde}

\newcommand{\osc}{\operatorname{osc}}
\newcommand{\UD}{\operatorname{UD}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\clust}{\operatorname{Cl}}
\newcommand{\intr}{\operatorname{int}}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}

\newcommand{\sect}[1]{Section~\ref{#1}}

\newcommand{\artdoi}[1]{\href{https://doi.org/#1}{\urlstyle{same}\nolinkurl{#1}}}

\begin{document}

\author{Xudong Lai and Siyu Liu}

\address{Xudong Lai:
Institute for Advanced Study in Mathematics\\
Harbin Institute of Technology\\
Harbin
150001\\
China;
Zhengzhou Advanced Research Institute\\
Harbin Institute of Technology\\
Zhengzhou
450000\\
China}
\email{xudonglai@hit.edu.cn\ xudonglai@mail.bnu.edu.cn}

\address{Siyu Liu:
Institute for Advanced Study in Mathematics\\
Harbin Institute of Technology\\
Harbin
150001\\
China}
\email{syliu@stu.hit.edu.cn\ siyulliu@icloud.com}

\title{Exact Divergence Sets of Fourier Series}
\date{}

\begin{abstract}
For an integrable function $f$ on the circle, let $D$ and $K$ denote the
divergence and unboundedness sets of its symmetric Fourier partial sums.
We characterize $(D,K)$ for continuous real functions by weighted
lengths on adjacent arcs and for the disc algebra by an arc density
condition.

In both classes and in every $L^p$ with $1<p\le\infty$, the possible
sets $K$ are precisely the null $G_\delta$ sets. Ul'yanov asked whether
every such set $E$ admits a continuous real function with $D=K=E$.
The answer is negative even for bounded functions. Indeed, if
$f\in L^\infty$ and $K$ is dense in an open arc, every nonempty open
subarc contains a nonempty perfect subset of $D\setminus K$.
For every null $G_\delta$ set $E$, however, there is a real
$f\in\bigcap_{1\le p<\infty}L^p$ with $D=K=E$.

The class of divergence sets increases strictly from the disc algebra
to continuous real functions and then to bounded real functions.
We exhibit both strict inclusions using functions with uniformly
bounded partial sums.
\end{abstract}
\maketitle
% Keep the complete contents on the title page.
\vspace{-1.5\baselineskip}
{\small\setlength{\baselineskip}{10.5pt}\tableofcontents\removelastskip}
\clearpage

\section{Introduction}\label{sec:intro}

Let $E$ be a null $G_\delta$ set on the circle. Can the Fourier partial
sums of a continuous real function be unbounded precisely on $E$?
If so, can we also require convergence at every point outside $E$?
We show that the first question always has an affirmative answer.
The additional requirement fails whenever $E$ is dense in a nonempty
open arc: every open subarc then contains a nonempty perfect set of points
where the partial sums diverge but remain bounded.

Here and below $\T=\R/\Z$ carries normalized length $m$. We write
$d(x,y)=\min_{k\in\Z}|x-y-k|$ for the circular distance between
$x,y\in\T$ using any real representatives. We use $d(x,A)=\dist(x,A)$
for the infimum of distances from $x$ to points of $A\subseteq\T$,
and $\dist(A,B)=\inf_{x\in A}d(x,B)$, with $\inf\varnothing=\infty$.
Write $e(t)=\exp(2\pi\ii t)$ for $t\in\R$ or $t\in\T$, and
$\N=\{1,2,\ldots\}$, $\N_0=\N\cup\{0\}$. For $f\in L^1(\T;\C)$,
$k\in\Z$, $n\in\N_0$ and $x\in\T$ put
\begin{equation}\label{eq:partial}
 \wh f(k)=\int_\T f(y)e(-ky)\,\dm(y),\qquad
 S_nf(x)=\sum_{k=-n}^n\wh f(k)e(kx).
\end{equation}
Each $S_n$ maps $L^1(\T;\C)$ to $\CC$. In particular the sets
\begin{equation}\label{eq:sets}
 \begin{aligned}
 D(f)&=\{x\in\T:(S_nf(x))_{n\ge0}\text{ does not converge in }\C\},\\
 \UD(f)&=\{x\in\T:\sup_{n\ge0}|S_nf(x)|=\infty\}
 \end{aligned}
\end{equation}
are defined pointwise even when $f$ is given only up to equality almost
everywhere. We call $D(f)\setminus\UD(f)$ the set of \emph{bounded
divergence}. Uniform boundedness of the partial sums will always mean
$\sup_{n\ge0}\|S_nf\|_\infty<\infty$. We use the supremum norm
on continuous functions and the essential supremum in $L^\infty$.

On $\T$ or in a specified relative topology, $G_\delta$ sets are countable
intersections of open sets. Countable unions of closed sets and of
$G_\delta$ sets are denoted by $F_\sigma$ and $G_{\delta\sigma}$,
respectively. A perfect set is a closed set without isolated points.

Karagulyan \cite[\S\S1.1 and 5, Problem~1]{Kar24} asks which sets
can occur as $D(f)$ or $\UD(f)$ when $f$ is continuous or belongs to
$L^p$. For continuous real functions we give a geometric criterion
for prescribing $D(f)$ and $\UD(f)$ simultaneously. The possible
sets $\UD(f)$ are the same for the disc algebra, continuous real
functions and $L^p(\T;\R)$ with $1<p\le\infty$. The possible sets
$D(f)$ already distinguish the disc algebra, $\CR$ and $L^\infty(\T;\R)$.

\subsection{A test on adjacent arcs}
For $f\in\CC$ and $x\in\T$ put
\[
       \Lambda_f(x)=\limsup_{n\to\infty}|S_nf(x)-f(x)|\in[0,\infty].
\]
By Fej\'er averaging, if $(S_nf(x))_{n\ge0}$ converges, its limit is
$f(x)$. Thus $\Lambda_f(x)$ is zero at points of convergence, finite
and positive at points of bounded divergence, and infinite at points
of unboundedness. We now describe a geometric quantity with the same
three alternatives.

For $0<h\le1/64$ put $L(h)=\lfloor 1/(8h)\rfloor$. For $x\in\T$,
$\sigma\in\{-1,1\}$ and $k\in\Z$ with $0\le k<2L(h)$, define
\[
 I_k^\sigma(x,h)=\{x+\sigma u:kh\le u\le(k+1)h\}.
\]
For each sign these arcs are consecutive and have length $h$.
They extend at most a quarter turn from $x$. For measurable $E\subseteq\T$ put
\begin{align}
 B_k(E;x,h)
   &=\frac1{h^2}\sum_{\sigma=\pm1}\int_{E\cap I_k^\sigma(x,h)}
            d(y,\partial I_k^\sigma(x,h))\,\dm(y), \label{eq:arc-B}\\
 Z_h(E;x)
   &=\sum_{\ell=0}^{L(h)-1}
       \frac{B_{2\ell}(E;x,h)-B_{2\ell+1}(E;x,h)}{\ell+1}.
       \label{eq:arc-Z}
\end{align}
The distance in \eqref{eq:arc-B} is to the nearer endpoint. A completely
filled arc contributes $1/4$ to $B_k$ in each direction. Within each pair,
the points $x+\sigma u$ and $x+\sigma(u+h)$,
$2\ell h\le u\le(2\ell+1)h$, carry opposite weights of equal magnitude.
Figure~\ref{fig:arcs}
shows the weights for $\ell=0,1$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.85cm,y=2.05cm,>=Stealth,font=\small]
 \foreach \j/\a/\col in {0/.5/ocean,1/-.5/ember,2/.25/ocean,3/-.25/ember}{
   \fill[\col!9] (\j,0)--({\j+.5},\a)--({\j+1},0)--cycle;
   \draw[\col,thick] (\j,0)--({\j+.5},\a)--({\j+1},0);
 }
 \foreach \j/\a/\col/\l/\r in {0/.5/ocean/.21/.64,1/-.5/ember/.23/.75,2/.25/ocean/.42/.81,3/-.25/ember/.32/.55}{
  \begin{scope}
   \clip ({\j+\l},-.6) rectangle ({\j+\r},.6);
   \fill[\col!48] (\j,0)--({\j+.5},\a)--({\j+1},0)--cycle;
   \draw[\col,line width=1pt] (\j,0)--({\j+.5},\a)--({\j+1},0);
  \end{scope}
  \draw[line width=1.9pt,indigo] ({\j+\l},.79)--({\j+\r},.79);
 }
 \draw[->,thin] (-.08,0)--(4.12,0);
 \node[left] at (0,.79) {$E$};
 \foreach \j/\name in {0/x,1/x+h,2/x+2h,3/x+3h,4/x+4h}{
   \draw (\j,-.045)--(\j,.045);
   \node at (\j,-.69) {$\name$};
 }
 \node[ocean,above] at (.5,.48) {$+1$};
 \node[ember,below] at (1.5,-.48) {$-1$};
 \node[ocean,above] at (2.5,.25) {$+1/2$};
 \node[ember,below] at (3.5,-.25) {$-1/2$};
\end{tikzpicture}
\caption{The first two pairs of arcs to the right of $x$, in units
of $h$. The labels give the multipliers of the triangular weights.
The signed dark areas give the contribution of $E$ on the right.
On the left we integrate the reflected weights over $E$.}
\label{fig:arcs}
\end{figure}

A \emph{finite union of arcs} in the next definition is a nonempty proper
subset $E$ of $\T$ consisting of finitely many pairwise disjoint closed arcs
of positive length. Write $d(E)$ for the least distance between distinct
endpoints. This is the minimum of the component lengths and the intervening
gap lengths. Call a sequence $\cE=(E_j)_{j\ge1}$ of such sets
\emph{admissible} if, with $d_{-1}=d_0=1/8$ and $d_j=d(E_j)$ for $j\ge1$,
\begin{equation}\label{eq:spacing}
     d_j\le d_{j-1}^2,\qquad m(E_j)\le d_{j-2}^2\qquad(j\in\N).
\end{equation}
For $j\in\N$ and $x\in\T$ set
\begin{equation}\label{eq:height}
 H_j(\cE;x)=2^{-j}\sup_{d_j^2\le h\le d_{j-1}^2}
                 \left|Z_h(E_j;x)+\tfrac12 Z_h(E_{j+1};x)\right|.
\end{equation}
The two signed quantities are added before taking the absolute value.
The scales in \eqref{eq:height} cover $(0,1/64]$ as $j$ varies.

\begin{mainthm}\label{thm:geom}
For any $D\subseteq\T$, there exists $f\in\CR$ with $D(f)=D$ if and only
if there is an admissible sequence $\cE$ such that
\begin{equation}\label{eq:geomD}
        D=\{x\in\T:\limsup_{j\to\infty} H_j(\cE;x)>0\}.
\end{equation}
For $D,K\subseteq\T$, the pair $(D,K)$ is $(D(f),\UD(f))$ for a single
$f\in\CR$ if and only if there exists an admissible sequence $\cE$
satisfying both \eqref{eq:geomD} and
\begin{equation}\label{eq:geomK}
        K=\{x\in\T:\sup_{j\ge1} H_j(\cE;x)=\infty\}.
\end{equation}
In either criterion, for any prescribed numbers $\eps_j>0$ one may require
$m(E_j)<\eps_j$ for every $j$. One may simultaneously require that,
for each $j$, the components of $E_j$ have a common length $2^{-M_j}$
for some $M_j\in\N$ and have dyadic rational endpoints.

The following pointwise comparison holds in both directions.
For each $f\in\CR$ and each sequence $(\eps_j)_{j\ge1}$ of positive
numbers there is an admissible $\cE$ with all the additional properties
above for which, at every $x\in\T$,
\begin{equation}\label{eq:comparison}
 \frac{2\pi}{3}\Lambda_f(x)
 \ \le\ \limsup_{j\to\infty}H_j(\cE;x)
 \ \le\ \pi\Lambda_f(x).
\end{equation}
Conversely, for every admissible $\cE$ there exists $f\in\CR$ for which
\eqref{eq:comparison} holds at every $x\in\T$.
\end{mainthm}

For the $f$ and $\cE$ paired in \eqref{eq:comparison}, bounded
divergence has a particularly simple description:
\[
 x\in D(f)\setminus\UD(f)
 \quad\Longleftrightarrow\quad
 0<\limsup_{j\to\infty}H_j(\cE;x)<\infty.
\]
The same sequence $\cE$ works at every point. At a point of bounded
divergence, the positive threshold exceeded infinitely often by the
quantities in \eqref{eq:height} may depend on $x$.
The sets $D(f)$ and $\UD(f)$ alone do not determine $\Lambda_f$.
Indeed, Theorem~\ref{thm:classes} below gives a continuous real $f$
with nonempty $D(f)$ and uniformly bounded partial sums. Replacing
$f$ by $2f$ leaves both sets unchanged and doubles the finite positive
value of $\Lambda_f$ at every point of $D(f)$.

Corollary~\ref{cor:shortened} replaces the distance weights by lengths
of intersections with arcs shortened at both ends. For dyadic endpoints
and rational $b>0$, Proposition~\ref{prop:quadratic} determines the
entire set $\{x:H_j(\cE;x)>b\}$ from $E_j$, $E_{j+1}$ and the scale
range in \eqref{eq:height} by a finite calculation. Each boundary point
has algebraic degree at most two over $\Q$. The existence quantifier
in Theorem~\ref{thm:geom} still ranges over
infinite sequences. Appendix~\ref{sec:integers} gives a different
characterization using integer inequalities on finite initial segments.

\subsection{Unbounded partial sums and Ul'yanov's question}
Write $\D=\{z\in\C:|z|<1\}$ and $\U=\{z\in\C:|z|=1\}$. The disc algebra
$\AD$ consists of functions $F:\ol\D\to\C$ continuous on $\ol\D$ and
holomorphic in $\D$. We use $F$ also for $x\mapsto F(e(x))$. Its Fourier
coefficients vanish at negative integers, so $S_nF$ on the circle is its
ordinary Taylor polynomial through degree $n$, evaluated at $e(x)$.
We call $x\mapsto\Re(\omega F(e(x)))$ a \emph{real projection} for
$\omega\in\U$. More generally, for $F\in L^1(\T;\C)$ and $\omega\in\U$
we have $\wh{\ol F}(k)=\ol{\wh F(-k)}$ for $k\in\Z$. Thus symmetry
of the interval $[-n,n]$ gives
\begin{equation}\label{eq:projection}
        S_n(\Re(\omega F))(x)=\Re(\omega S_nF(x)).
\end{equation}
Buzdalin \cite[pp.~7--8 of the Russian original]{Buz70} records two
questions posed by P.~L.~Ul'yanov at the Moscow University seminar on
function theory. In both questions one seeks $f\in\CR$. The first asks whether,
for every null set $E$, one can arrange $E\subseteq\UD(f)$. The second
asks whether, for every null $G_\delta$ set $E$, one can arrange
\begin{equation}\label{eq:uly}
                    D(f)=\UD(f)=E .
\end{equation}
Buzdalin proved the first assertion and the second for closed null sets.
We use the numbering of these seminar questions. Problem~II in
Ul'yanov's earlier survey \cite[p.~130]{Uly57} concerns bounded
divergence for trigonometric or Fourier series.
The obstruction to \eqref{eq:uly} below applies even to essentially bounded
functions.

\begin{mainthm}\label{thm:U}
The following assertions hold for the sums \eqref{eq:partial}.
\begin{enumerate}
\item In each of $\AD$, $\CR$ and $L^p(\T;\R)$ for any fixed
$1<p\le\infty$, the sets $\UD(f)$ are exactly the null $G_\delta$ sets.
For every null $G_\delta$ set $K$ there exists $F\in\AD$ such that
\[
   \UD(F)=\UD(\Re(\omega F))=K\qquad(\omega\in\U).
\]
\item Let $f\in L^\infty(\T;\C)$. If $\UD(f)$ is dense in a nonempty
open arc $J$, then every nonempty open subarc of $J$ contains a nonempty
perfect subset of $D(f)\setminus\UD(f)$. In particular, \eqref{eq:uly}
is impossible for any dense null $G_\delta$ set $E$.
\item For every null $G_\delta$ set $E$ there exists
$F\in\bigcap_{1\le p<\infty}L^p(\T;\C)$ with $\wh F(k)=0$ for $k<0$
such that
\[
  D(F)=\UD(F)=D(\Re(\omega F))=\UD(\Re(\omega F))=E
  \qquad(\omega\in\U).
\]
For each $x\notin E$ and every $r>2$, the sequence $(S_nF(x))_{n\ge0}$
and all its real projections have finite $r$-variation
as defined in \eqref{eq:variation}.
\end{enumerate}
\end{mainthm}

Part (i) permits bounded divergence off $K$. In (ii) we can prescribe
a lower threshold $A>\|f\|_\infty$. Theorem~\ref{thm:obstruction}
gives an absolute constant $B$ and an index $N_0$ common to the
points of the perfect set such that
\[
          A\le\limsup_n|S_nf(x)|\le\sup_{n\ge N_0}|S_nf(x)|\le BA .
\]

\subsection{Local restrictions}
For $x\in\T$ and $r>0$ let $B(x,r)=\{y\in\T:d(x,y)<r\}$. A nonempty
closed set $P\subseteq\T$ has \emph{uniform lower density} if there are
$\kappa>0$ and $0<r_0\le1/4$ such that
\begin{equation}\label{eq:lower}
       m(P\cap B(x,r))\ge 2\kappa r\qquad(x\in P,\ 0<r\le r_0).
\end{equation}

\Needspace{7\baselineskip}
\begin{mainthm}\label{thm:local}
Let $f\in\CC$.
\begin{enumerate}
\item Let $P\subseteq\T$ be nonempty and closed, with uniform lower
density as in \eqref{eq:lower}. If $D(f)\cap P$ is a relative
$G_\delta$ in $P$, then $D(f)\cap P$ is nowhere dense in $P$.
In particular, if $D(f)$ is a $G_\delta$, it is nowhere dense in $\T$.
\item Let $\alpha>0$. If $\{\Lambda_f\ge\alpha\}$ is dense in a nonempty
open arc $J$, every nonempty open subarc of $J$ contains a nonempty
perfect set on which $\Lambda_f=\alpha$.
\end{enumerate}
There exist a nowhere dense null $G_\delta$ set $E$ and a
homeomorphism $h:\T\to\T$ such that $E\ne D(f)$ for every $f\in\CC$,
while $h(E)$ is null and $h(E)=D(F)$ for some $F\in\AD$.
\end{mainthm}

Thus the length distribution inside the closure of an exceptional set
matters. The examples in \sect{sec:examples} include a realizable
$G_\delta$ of Hausdorff dimension zero that lies in no null $F_\sigma$.
Every nonempty relatively open subset of its closure has positive length.

\subsection{The disc algebra}
For sets $A_j\subseteq\T$ we write
$\limsup_j A_j=\bigcap_{s\ge1}\bigcup_{j\ge s}A_j$.
For $\eta>0$ we say that a compact set $T$ and an open set $U$ form a pair
\emph{of density at most $\eta$} if $T\subseteq U\subseteq\T$ and
\begin{equation}\label{eq:density}
        m(I\cap T)\le\eta\,m(I)
        \qquad\text{for every arc }I\not\subseteq U\text{ of positive length}.
\end{equation}
We include the whole circle among the arcs and allow the empty pair.
We can test closed arcs, since adjoining endpoints does not change
lengths and preserves the presence of a point outside $U$.

\begin{defn}\label{def:array}
A set $D\subseteq\T$ satisfies the \emph{arc density condition} if
$m(D)=0$ and for every array $(\eta_{r,j})_{r,j\in\N}$ of positive reals
there are pairs $(T_{r,j},U_{r,j})$ of density at most $\eta_{r,j}$ with
\begin{equation}\label{eq:array}
       D=\bigcup_{r\ge1}\limsup_{j\to\infty}T_{r,j}
        =\bigcup_{r\ge1}\limsup_{j\to\infty}U_{r,j}.
\end{equation}
\end{defn}

For each $x\in D$ one row of compact sets must contain $x$ infinitely
often. For $x\notin D$ each fixed row of open sets must eventually omit
$x$. These requirements allow the two limsups in a particular row to
differ.

\begin{mainthm}\label{thm:disc}
A set $D\subseteq\T$ equals $D(F)$ for some $F\in\AD$ if and only if it
satisfies the arc density condition. To prescribe in addition $\UD(F)=K$,
the only further requirements are $K\subseteq D$ and that $K$ be a
$G_\delta$ in $\T$.
One may choose the same $F$ so that
\[
    D(\Re(\omega F))=D,\qquad \UD(\Re(\omega F))=K
                                              \quad(\omega\in\U).
\]
At every $x\in K$ the cluster set of $(S_nF(x))$ can simultaneously
be the Riemann sphere, and that of each projected sequence can be
$[-\infty,+\infty]$. When only $D$ is prescribed, one may require
$\sup_{n\ge0}\|S_nF\|_\infty<\infty$ while keeping $D(F)=D$ and
$D(\Re(\omega F))=D$ for every $\omega\in\U$.
\end{mainthm}

\subsection{Comparing function spaces}
Write $C_{\R}=\CR$ and $L^p_{\R}=L^p(\T;\R)$ for $1\le p\le\infty$.
For any of the function spaces $X$ considered here put
\[
      \cD_X=\{D(f):f\in X\},\qquad
      \cP_X=\{(D(f),\UD(f)):f\in X\}.
\]
We abbreviate $\cD_{\AD}$ and $\cP_{\AD}$ to $\cD_A$ and $\cP_A$.

\begin{mainthm}\label{thm:classes}
For $1<p<q<\infty$ the two families satisfy the following inclusions,
where the vertical arrows denote the projections $(D,K)\mapsto D$.
\begin{equation}\label{eq:chains}
\begin{tikzpicture}[x=2.23cm,y=1.08cm,baseline=-.6ex,>=Stealth,
                     every node/.style={inner sep=1.3pt}]
  \foreach \j/\X in {0/A,1/C_{\R},2/L^\infty_{\R},3/L^q_{\R},4/L^p_{\R}}{
   \node (D\j) at (\j,.52) {$\cD_{\X}$};
   \node (P\j) at (\j,-.52) {$\cP_{\X}$};
   \draw[->,indigo,semithick,shorten >=2pt,shorten <=2pt]
                      (P\j.north)--(D\j.south);
  }
  \foreach \j in {0,1}{
    \node at ({\j+.5},.52) {$\subsetneq$};
    \node at ({\j+.5},-.52) {$\subsetneq$};
  }
  \node at (2.5,.52) {$\subseteq$};
  \node at (2.5,-.52) {$\subsetneq$};
  \node at (3.5,.52) {$\subseteq$};
  \node at (3.5,-.52) {$\subseteq$};
\end{tikzpicture}
\end{equation}
There is a null $G_\delta$ set in $\cD_{C_{\R}}\setminus\cD_A$
that fails the arc density condition, and a dense null $G_\delta$
set in $\cD_{L^\infty_{\R}}\setminus\cD_{C_{\R}}$. Each can be
realized in the larger space by a function with uniformly bounded
partial sums. The corresponding pairs $(D,\varnothing)$ therefore
give the first two strict inclusions in the second row as well.
\end{mainthm}

The inclusions from $\AD$ to $C_{\R}$ use the simultaneous projections in
Theorem~\ref{thm:disc}. Taking the real part of an arbitrary analytic
function could remove exceptional points. The strict inclusion from $L^\infty_{\R}$ to $L^q_{\R}$
in the second row follows by taking $(E,E)$ for a dense null $G_\delta$
set $E$. That argument concerns a pair and leaves open the corresponding
comparison in the first row.

\subsection{Earlier results and the scope of the characterizations}
For any sequence of continuous functions the Cauchy criterion shows
that the divergence set is a $G_{\delta\sigma}$. The unboundedness
set is a $G_\delta$. For Fourier series of $L^p$ functions, $p>1$,
both sets are null by the Carleson--Hunt theorem \cite{Carleson,Hunt}. The situation at
$p=1$ is different. Zeller \cite{Zeller} realized \eqref{eq:uly} for
every $G_\delta$ set, of arbitrary measure, with an integrable real
function. See also the proof in \cite[Theorem~16]{Uly57} and the
formulation in \cite[Theorem~B]{Kar24}. Taikov \cite[\S3]{Tai61}
obtained the same behavior for a pair of conjugate Fourier series.
K\"orner's example \cite{Korner} of an $F_\sigma$ which cannot be the
exact divergence set of a Fourier series has positive measure
\cite[pp.~73--74]{Uly83}. Theorem~\ref{thm:local} shows how local density restricts the
possible divergence sets even among null sets.

A second distinction concerns the behavior off the given set.
The theorem of Kahane and Katznelson \cite{Katz,KK} gives, for any
null $E$, a continuous complex function with $E\subseteq\UD(f)$.
Buzdalin's real version \cite[Theorem~1]{Buz70} answers the first
seminar question. See \cite[p.~1019]{Uly96} for this history.
Taikov \cite[Lemma~3]{Tai63} obtains this inclusion for a null
$G_\delta$ and a single real function in every $L^m$ with $m\in\N$.
By outer regularity any null $E$ is contained in a null $G_\delta$,
and $L^m\subseteq L^p$ for $1\le p\le m$. Thus one real function
in all finite $L^p$ spaces suffices for the inclusion on $E$.
Taikov's lemma uses the ordinary order even though the main results
of \cite{Tai63} concern rearrangements. The convention of asking for divergence
everywhere on $E$ also occurs in work on systems of characters
\cite[\S1]{Oni}.

For exact prescriptions, early results used a stronger smallness
condition. Say that $E$ has \emph{logarithmic measure zero} if,
for every $\delta>0$, it has a countable cover by open arcs of lengths
$0<l_j<1$ with $\sum_j1/\log(1/l_j)<\delta$. Such a set is null since
$l\log(1/l)\le1$ on $(0,1)$. Erd\H os, Herzog and Piranian
\cite[Theorems~2 and~5]{EHP} realized $F_\sigma$ sets of logarithmic
measure zero with uniformly bounded sums. \'Sladkowska
\cite[Theorem~1]{Slad} and Staniszewska \cite[p.~322]{Stan} allowed a
$G_{\delta\sigma}$ subset of such an $F_\sigma$, for continuous real
functions and for the disc algebra, respectively. For \eqref{eq:uly},
\'Sladkowska \cite[Theorem~2]{Slad} assumed $E$ was a $G_\delta$ and
$\ol E\cap G$ had logarithmic measure zero for some open $G\supseteq E$.
In that case $\ol E\cap G$ is itself a null $F_\sigma$ containing $E$.

Buzdalin \cite[pp.~79--81 and Theorems~4--5]{Buz74} requires a real function and its
conjugate to be continuous, and both Fourier series to exhibit the
specified behavior. His Theorem~4 gives \eqref{eq:uly} in this sense
for every null set which is both $F_\sigma$ and $G_\delta$.
His Theorem~5 prescribes the full divergence set for certain null
$F_\sigma$ sets with an additional countable part. More precisely the
set is $E_0\sqcup Z$, where $E_0$ is a countable union of perfect sets
and is $G_\delta$, and $Z$ is at most countable. Our
Corollary~\ref{cor:conjugate} prescribes the exceptional sets for both
conjugate series simultaneously.
Theorem~\ref{thm:hull} and Corollary~\ref{cor:sigma-cover} give the
two cover results in Table~\ref{tab:history}.

\begin{table}[htbp]
\caption{Prescribing a set $E$ on the circle. In the last two rows
the condition in the first column concerns the earlier result.}
\label{tab:history}
\centering
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.219\linewidth}
             >{\raggedright\arraybackslash}X
             >{\raggedright\arraybackslash}X@{}}
\toprule
Set or class & Earlier conclusion & Conclusion here\\
\midrule
Null $G_\delta$
 & $E\subseteq\UD(f)$ for $f\in C_{\R}$ \cite{Buz70}
 & $E=\UD(f)$, even in $\AD$, also in every real projection\\
Null $G_\delta$, dense in an arc
 & $D(f)=\UD(f)=E$ in $L^1_{\R}$ \cite{Zeller}
 & The equality holds in all finite $L^p_{\R}$ at once and fails in
   $L^\infty_{\R}$\\
$G_{\delta\sigma}$ in an $F_\sigma$ of logarithmic measure zero
 & $D(f)=E$ with uniformly bounded sums in $C_{\R}$ and $\AD$
       \cite{Slad,Stan}
 & The same conclusions for every $G_{\delta\sigma}$ in a null $F_\sigma$\\
Null $F_\sigma$ which is $G_\delta$
 & $D(f)=\UD(f)=E$ for both conjugate series \cite{Buz74}
 & The equality for every $G_\delta$ in a null $F_\sigma$, with finite
   $2$-variation off $E$\\
\bottomrule
\end{tabularx}
\end{table}

S.~Yu.~Lukashenko \cite[Theorem~1]{Luk80} constructed a continuous
function with a nonmeagre divergence set belonging to neither $F_\sigma$
nor $G_\delta$ (see \cite[Lemma~1 and Theorem~1]{Luk82}).
A null $F_\sigma$ is meagre, since each of its closed constituents
is null and hence nowhere dense. Thus it cannot contain his divergence set.
Proposition~\ref{prop:thin} gives a different example in which the
divergence set \emph{is} a $G_\delta$, has Hausdorff dimension zero
and still lies in no null $F_\sigma$.

The cluster sets in Theorem~\ref{thm:disc} concern each point
separately. Given $x\in K$ and a complex value $w$, the subsequence
approaching $w$ may depend on $x$ as well as $w$. In pointwise
universality, a single subsequence must approximate a prescribed
Baire class one function on the whole set. See Papachristodoulos
and Papadimitrakis \cite[Definition~1.1 and, for countably infinite sets,
Theorem~3.1 of the preprint]{Pap}.

Finally, the localization theorems of Karagulyan \cite{Kar11,Kar24}
classify exceptional sets for several sequences of operators. The
trigonometric example in \cite[Corollary~1]{Kar11} concerns Ces\`aro
means of positive order. Condition C2 there requires a uniform bound
on bounded functions in the pointwise supremum norm. For ordinary
partial sums the corresponding operator norms grow as $\log(n+2)$,
as recalled in \sect{sec:kernels}. The question for $S_n$ is stated
separately in \cite[\S5]{Kar24}.

\subsection{Outline of the proofs}
In \sect{sec:kernels} we collect estimates for partial sums and prove
that $\UD(f)$ is a null $G_\delta$ in all the spaces of
Theorem~\ref{thm:U}(i).

\outlinepart{part:geometry}
We begin the proof of Theorem~\ref{thm:geom} with an admissible
sequence $\cE$. In \sect{sec:transfer} we replace the sine in
$\sin(\pi(2n+1)u)/u$ by an alternating triangular wave. The absolute
sums of the dilation coefficients and their M\"obius inverses give the
constants in \eqref{eq:comparison}. For $G=\sum_{i\ge1}2^{-i}\ind_{E_i}$
this leads to $\sum_{i\ge1}2^{-i}Z_h(E_i;x)$. At the scales in
\eqref{eq:height} we retain only $i=j,j+1$. The error tends to zero
at each point: endpoint spacing controls earlier layers and total
length controls later ones. In \sect{sec:layers} we justify this
reduction and smooth the indicators to obtain $f\in\CR$ such that,
for every $x\in\T$,
\[
 S_nf(x)-f(x)=S_nG(x)-\tfrac12\big(G(x+)+G(x-)\big)+o_x(1).
\]

Conversely, given $f\in\CR$, we construct sets $E_j$ for which the
same asymptotic identity holds.
The key fact is Proposition~\ref{prop:replace}.
For each smooth $p:\T\to(0,1/16]$ there is a finite union of arcs $E$
of length arbitrarily close to $\int_\T p\,\dm$ with
\[
                  \sup_{n\ge0}\|S_n(\ind_E-p)\|_\infty\le C
\]
for an absolute constant $C$. In Section~\ref{sec:variable} we vary the
length of the occupied subarc in each cell of a fine partition. To
remove the dependence on the derivatives of $p$, we split $p$ in
Section~\ref{sec:replace} into pieces supported on two families of
arcs, disjoint within each family. At most two arcs contain a given
point $x$. For each other piece the error at $x$ is small outside
a finite interval of orders. By choosing these intervals disjoint,
we need the full estimate for at most three pieces at any $(x,n)$.
Applying this construction to rescaled differences of polynomial
approximations to $f$ gives the $E_j$, with errors summable after
multiplication by $2^{-j}$. In \sect{sec:lengths} we give an equivalent
test using intersection lengths.

\outlinepart{part:local}
The proofs of Theorems~\ref{thm:U}(ii) and~\ref{thm:local}(ii)
in \sect{sec:local} use the two endpoints of the frequency interval
$[-n,n]$. For bounded $f$, the contribution to $S_nf$ from outside
an enlarged arc is close on the original arc to a linear combination
of $e((n+1)x)$ and $e(-nx)$. Fix $s\in\N_0$ and $b>0$. If the set
where $\sup_{n\ge s}|S_nf|\le b$ occupies half a short arc, the same
supremum is at most $C(b+\|f\|_\infty)$ on a set of positive length
in the other half.
When $\UD(f)$ is dense in an arc, iteration gives a perfect set of
bounded divergence there. For continuous $f$ we vary the proportion
of the arc to prescribe the value of $\Lambda_f$. In \sect{sec:topology}
we combine a relative version of the estimate with Baire's theorem
to prove Theorem~\ref{thm:local}(i).

For Theorem~\ref{thm:U}(iii) we allow large values on open neighborhoods
of $E$. In \sect{sec:finitep} we choose their lengths to ensure
integrability to every finite power and control the $r$-variation
of the partial sums off $E$ for every $r>2$.

\outlinepart{part:disc}
For $F\in\AD$ only the upper endpoint of $[0,n]$ varies. To prove
necessity in Theorem~\ref{thm:disc}, we remove a phase from each
Taylor tail. A bound on all sufficiently late tails at one point then
controls the proportion of \emph{every} arc through that point on
which the tails are large. In \sect{sec:analytic} we deduce the array
in Definition~\ref{def:array}.

For the converse, consider a pair $T\subseteq U$ of sufficiently small
density. We cover $T$ by arcs $I$ for which $m(T\cap I)/m(I)$ is
small. For each such arc, a separation argument involving two
probability measures (\sect{sec:testing}) gives a function whose
conjugate is large on $T\cap I$. In \sect{sec:blocks} we use these
functions to construct an analytic polynomial with large increments
of its partial sums on $T$ and small partial sums off $U$. The bound
on all partial sums is independent of the number of arcs.
In Section~\ref{sec:realize} we use one family of polynomials to
prescribe $D$ with uniformly bounded sums and a second to prescribe
unboundedness on $K$. A separate covering argument there realizes
every null $G_\delta$ as an unboundedness set, completing
Theorem~\ref{thm:U}(i).

In \sect{sec:examples} we treat conjugate series and $G_\delta$ sets
in null $F_\sigma$ sets. Mapping the example of \sect{sec:topology}
into a null Cantor set by a homeomorphism of the circle completes
Theorem~\ref{thm:local}.

\outlinepart{part:comparison}
For Theorem~\ref{thm:classes} we exploit cancellation between positive
and negative frequencies. In \sect{sec:cancellation} the partial sums
vanish at one point despite large deviations nearby. In \sect{sec:tree}
we repeat the construction on a tree of intervals to obtain a divergence
set that fails the arc density condition.
In Section~\ref{sec:comparison} we construct a bounded real function with
a dense $G_\delta$ divergence set $E$. Theorem~\ref{thm:local}(i)
excludes $E$ for continuous functions. By parts (ii) and (iii) of
Theorem~\ref{thm:U}, the pair $(E,E)$ occurs in every $L^p_{\R}$
with $1<p<\infty$ and is impossible in $L^\infty_{\R}$.

\section{Partial sums, local integrals and frequency intervals}\label{sec:kernels}

We collect the estimates used in more than one construction. Arc length
is also denoted by $|I|=m(I)$. Integrals on a lifted arc use ordinary
Lebesgue measure. We write $\ind_E$ for the indicator of a set $E$,
$\log$ for the natural logarithm and $\sgn t$ for the sign of a real
number $t$, taking $\sgn 0=0$. For a pointwise defined function $g:\T\to\C$ we set
$\supp g=\ol{\{x\in\T:g(x)\ne0\}}$. Positive absolute constants are written as $C$ or $c$
and can change between occurrences. A subscript, as in $C_f$, indicates
allowed dependence. For $u,v\in L^1(\T;\C)$ the convolution $u*v$ is
the element of $L^1(\T;\C)$ given almost everywhere by
$\int_\T u(x-y)v(y)\,\dm(y)$. If one factor is continuous we always
take the continuous representative. Fubini's theorem, applicable since
the integral of $|u(x-y)v(y)|$ on $\T^2$ is $\|u\|_1\|v\|_1$, gives
$\wh{u*v}(k)=\wh u(k)\wh v(k)$.

\subsection{Dirichlet and Fej\'er kernels}
For $n\in\N_0$ the Dirichlet kernel $D_n:\T\to\R$ is
\begin{equation}\label{eq:dirichlet}
 D_n(t)=\sum_{k=-n}^n e(kt)
       =\frac{e((n+1)t)-e(-nt)}{e(t)-1}
       =\frac{\sin((2n+1)\pi t)}{\sin(\pi t)}\qquad(t\ne0).
\end{equation}
The identities follow by summing the geometric progression.
We have $D_n(0)=2n+1$, $\int_\T D_n\,\dm=1$, $S_nf=D_n*f$ and
\begin{equation}\label{eq:dirbound}
 |D_n(t)|\le\min\{2n+1,(2d(t,0))^{-1}\}\qquad(t\ne0),
\end{equation}
since $\sin(\pi s)\ge2s$ on $[0,1/2]$.
The operator norm of $S_n:L^\infty(\T;\C)\to\CC$ equals $\|D_n\|_1$.
The upper bound follows from convolution. For $g=\sgn D_n$, evenness
gives $S_ng(0)=\int_\T |D_n|\,\dm$, so the bound is attained. Integration
of \eqref{eq:dirbound} gives
$\|D_n\|_1\le C\log(n+2)$. For $n\ge2$ we also have
\begin{equation}\label{eq:lebesgue-constant}
 \|D_n\|_1
 \ge \frac2\pi\int_1^n\frac{|\sin(\pi v)|}{v}\,\dd v
 \ge \frac4{\pi^2}\sum_{j=1}^{n-1}\frac1{j+1}.
\end{equation}
Indeed, on $(0,1/2]$ use $\sin(\pi t)\le\pi t$, set $v=(2n+1)t$
and integrate on $[j,j+1]$ for $1\le j<n$. On each interval
$v^{-1}\ge(j+1)^{-1}$ and $\int_j^{j+1}|\sin(\pi v)|\,\dd v=2/\pi$.

\begin{lem}\label{lem:primitive}
For every arc $I\subseteq\T$, $x\in\T$ and $n\in\N_0$,
\begin{equation}\label{eq:primitive}
 \left|\int_I D_n(x-y)\,\dm(y)\right|\le C.
\end{equation}
If $\dist(x,I)>0$, the integral in absolute value is
also at most $C/((n+1)\dist(x,I))$.
\end{lem}
\begin{proof}
Cut the circle at $x$ and its antipode. This leaves at most a fixed number
of intervals of integration in the variable $t=d(x,y)$. On any one of
them, say $[a,b]\subset(0,1/2]$, let
$w(t)=1/\sin(\pi t)$ and $\lambda=(2n+1)\pi$. Integration by parts gives
\[
 \left|\int_a^b w(t)\sin(\lambda t)\,\dd t\right|
 \le\frac{w(a)+w(b)+\int_a^b|w'(t)|\,\dd t}{\lambda}
 =\frac{2w(a)}{\lambda}\le\frac{C}{(n+1)a},
\]
because $w$ is decreasing. If $d(x,I)>0$, each lower endpoint $a$ is at least $d(x,I)$,
which gives the asserted decay.
For \eqref{eq:primitive} use $|D_n|\le2n+1$ on $t\le1/(n+1)$ and the
last estimate on each remaining interval.
\end{proof}

For $M\in\N$, define the Fej\'er kernel $\Phi_M:\T\to[0,\infty)$ by
\begin{equation}\label{eq:fejer}
 \Phi_M(t)=\frac1M\sum_{n=0}^{M-1}D_n(t)
       =\frac1M\left|\sum_{k=0}^{M-1}e(kt)\right|^2,\qquad
 \wh\Phi_M(k)=(1-|k|/M)_+\quad(k\in\Z),
\end{equation}
where $b_+=\max\{b,0\}$ for real $b$. In the square, $M-|k|$ pairs
have difference $k$ for $|k|<M$, the same count as in the average.
Thus $\int_\T\Phi_M\,\dm=1$, and summing the progression gives
\begin{equation}\label{eq:fejer-far}
 \sup_{d(t,0)\ge\delta}\Phi_M(t)\le
          \frac1{M\sin^2(\pi\delta)}\qquad(0<\delta\le1/2).
\end{equation}
Suppose that $g:\T\to\C$ is bounded and measurable and that at a point
$x\in\T$ there is an $a\in\C$ such that
\begin{equation}\label{eq:sym}
  \Delta_x(u)=g(x+u)+g(x-u)-2a\longrightarrow0\qquad(u\downarrow0).
\end{equation}
For this pointwise hypothesis we fix a representative of $g$ and write
$M_g=\sup_{\T}|g|$. Since $|a|\le M_g$, we have $|\Delta_x(u)|\le4M_g$.
For $0<\delta\le1/2$, evenness of $\Phi_M$ and \eqref{eq:fejer-far} yield
\[
 \begin{aligned}
 \left|\frac1M\sum_{n=0}^{M-1}S_ng(x)-a\right|
 &=\left|\int_0^{1/2}\Phi_M(u)\Delta_x(u)\,\dd u\right|\\
 &\le\sup_{0<u<\delta}|\Delta_x(u)|
           +\frac{2M_g}{M\sin^2(\pi\delta)} .
 \end{aligned}
\]
Let $M\to\infty$ and then $\delta\downarrow0$. We obtain convergence
of the averages to $a$, hence any limit of the full sequence must be $a$.
For $g\in\CC$ and $a=g(x)$ the estimate is uniform in $x$ by uniform
continuity. In particular $\Phi_M*g\to g$ uniformly. For $F\in\AD$,
Cauchy's formula applied first to $F(re(x))$, $0<r<1$, and then uniform
convergence as $r\uparrow1$ show that the negative coefficients vanish
and the others are the Taylor coefficients. Thus $\Phi_M*F$ is the
boundary value of an analytic polynomial. The maximum modulus principle
gives uniform approximation on $\ol\D$ as well.

\subsection{The maximal theorem and necessary set conditions}
We use the Carleson--Hunt theorem \cite{Carleson,Hunt} in the following
form, with the normalization of \cite[eqs.~(1)--(2) of the preprint]{OSTTW}.
For $1<p<\infty$ and $g\in L^p(\T;\C)$,
\begin{equation}\label{eq:CH}
 \left\|\sup_{n\in\N_0}|S_ng|\right\|_p\le C_p\|g\|_p,\qquad
             S_ng(x)\longrightarrow g(x)\quad\text{for a.e. }x .
\end{equation}
Only $p=2$ is needed in the local estimates. The almost everywhere
conclusion applies also to $L^\infty$ since $m(\T)=1$. For every
$g\in L^1(\T;\C)$ the Cauchy criterion and continuity of the partial
sums give
\begin{equation}\label{eq:borel}
\begin{aligned}
 D(g)
  &=\bigcup_{j\ge1}\bigcap_{N\ge1}\bigcup_{a,b\ge N}
                \{x:|S_ag(x)-S_bg(x)|>1/j\},\\
 \UD(g)&=\bigcap_{j\ge1}\bigcup_{n\ge0}\{x:|S_ng(x)|>j\}.
\end{aligned}
\end{equation}
All indices here are integers. Consequently $D(g)$ is $G_{\delta\sigma}$
and $\UD(g)$ is $G_\delta$. For $g\in L^p$, $p>1$, both are null by
\eqref{eq:CH}. These facts prove the necessary assertions about
$\UD(g)$ in Theorem~\ref{thm:U}(i).

\subsection{Joining consecutive intervals of frequencies}
We identify an analytic polynomial $P:\C\to\C$ with its boundary
function $x\mapsto P(e(x))$ on $\T$. Its degree bounds are understood
to allow the zero polynomial. A trigonometric polynomial on $\T$ of
degree at most $a\in\N_0$ is a linear combination of $e(kx)$ for
$k\in\Z$, $|k|\le a$. We will need the following convention for partial
sums inside a finite frequency interval. If $q\in\N_0$, $L\in\N$ and
$P(z)=\sum_{k=q}^{q+L-1}c_k z^k$ with $c_k\in\C$, put
\begin{equation}\label{eq:prefix}
 P_{u,v}(x)=\sum_{k=u}^{v-1}c_k e(kx)
 \quad(q\le u\le v\le q+L,\ u,v\in\Z,\ x\in\T).
\end{equation}
We call $P_{q,v}$ a prefix sum of $P$ and $v$ the first omitted
frequency. In particular, $P_{q,q}=0$ and $P_{q,q+L}(x)=P(e(x))$.
We set $S_{-1}=0$.

Suppose that $P_0$ is an analytic polynomial of degree $<q_1$ with
$q_1\in\N$, and $P_j$, $j\ge1$, have frequency intervals
$[q_j,q_{j+1})\cap\Z$ with $q_{j+1}>q_j$. Zero coefficients are allowed.
If $\sum_{j\ge1}\|P_j\|_\infty<\infty$, the boundary sum
$F=P_0+\sum_{j\ge1}P_j$ belongs to $\AD$ by the maximum modulus principle
and uniform convergence. Integration of the uniformly convergent sum
identifies its coefficients. Hence for $q_j\le v\le q_{j+1}$,
\begin{equation}\label{eq:join}
 \begin{aligned}
 S_{v-1}F
    &=P_0+\sum_{i<j,\ i\ge1}P_i+(P_j)_{q_j,v},\\
 S_{v-1}F-F
    &=(P_j)_{q_j,v}-P_j-\sum_{i>j}P_i,\\
 |S_{v-1}F(x)-F(e(x))|
    &\le |(P_j)_{q_j,v}(x)|+\sum_{i\ge j}\|P_i\|_\infty .
 \end{aligned}
\end{equation}
In particular, $S_{q_{j+1}-1}F\to F$ uniformly. For a fixed $x\in\T$,
\eqref{eq:join} gives $S_nF(x)\to F(e(x))$ provided that
$\max_{q_j\le v\le q_{j+1}}|(P_j)_{q_j,v}(x)|\to0$ as $j\to\infty$.
To detect divergence, observe that for $q_j\le u<v\le q_{j+1}$,
\[
        S_{v-1}F(x)-S_{u-1}F(x)=(P_j)_{u,v}(x).
\]
If some $\eta>0$ satisfies $|(P_j)_{u,v}(x)|\ge\eta$ for a choice of
$q_j\le u<v\le q_{j+1}$ in each of infinitely many intervals, the
Cauchy criterion fails at $x$. The same statements hold for
symmetric intervals $q_j\le |k|<q_{j+1}$ of real trigonometric
polynomials if prefixes are taken in order of $|k|$ and the limit
function is regarded as a continuous function on $\T$.

\subsection{Variation}
For a complex sequence $z=(z_n)_{n\in I}$ on an integer interval $I$
and $1\le r<\infty$ define
\begin{equation}\label{eq:variation}
 V_r(z;I)=
 \sup_{\substack{s\in\N\\ n_0<\cdots<n_s,\ n_i\in I}}
     \left(\sum_{i=1}^{s}|z_{n_i}-z_{n_{i-1}}|^r\right)^{1/r}
     \in[0,\infty],
\end{equation}
with value zero on a singleton. We omit $I$ when it is $\N_0$.
For $1\le r\le s<\infty$ the inequality $\|\cdot\|_{\ell^s}\le
\|\cdot\|_{\ell^r}$ on finite sequences gives $V_s(z;I)\le V_r(z;I)$.
Suppose $I$ is unbounded above. If $(z_n)_{n\in I}$ fails to
converge as $n\to\infty$, the Cauchy criterion yields $\eta>0$ and
$u_1<v_1<u_2<v_2<\cdots$ in $I$ with $|z_{v_j}-z_{u_j}|\ge\eta$
for all $j$. Hence $V_r(z;I)\ge s^{1/r}\eta$ for every $s\in\N$.
Thus finite $r$-variation forces convergence.

We shall use two ways of adding variations. Let consecutive finite
intervals $I_j=[a_j,a_{j+1}]\cap\Z$ share their endpoints, with
$a_j$ strictly increasing integers. Write $v_j=V_r(z;I_j)$ and
$e_j=|z_{a_{j+1}}-z_{a_j}|$. For $I=\bigcup_j I_j$ we have
\begin{align}
 V_r(z;I)&\le\sum_j v_j,\label{eq:sumvar}\\
 V_r(z;I)&\le\sum_j e_j+2\left(\sum_j v_j^r\right)^{1/r}.
                    \label{eq:joinvar}
\end{align}
For \eqref{eq:sumvar} fix $n_0<\cdots<n_s$ as in \eqref{eq:variation}.
If $[n_{i-1},n_i]\cap I_j$ has endpoints $u<v$, put
$b_{ij}=z_v-z_u$; otherwise put $b_{ij}=0$. Splitting at the intervening
$a_j$ gives $z_{n_i}-z_{n_{i-1}}=\sum_j b_{ij}$. For fixed $j$ the
nontrivial pieces are ordered with disjoint interiors, so we can use
all their endpoints in a single partition of $I_j$. Hence
\[
 \left(\sum_{i=1}^s\left|\sum_j b_{ij}\right|^r\right)^{1/r}
 \le \sum_j\left(\sum_{i=1}^s|b_{ij}|^r\right)^{1/r}
 \le \sum_j v_j .
\]
For \eqref{eq:joinvar} split each increment into its first
piece, all intervening whole intervals and its last piece. An increment
contained in one $I_j$ counts only as a first piece. The first pieces
from each $I_j$ have sum of $r$th powers at most $v_j^r$, and the same
holds for the last pieces. Each whole interval occurs at most once,
so the $\ell^r$ norm of the middle contributions is at most their
$\ell^1$ norm, bounded by $\sum_j e_j$. Minkowski gives
\eqref{eq:joinvar}. A finite partition meets only finitely many relevant
intervals, so both bounds pass to the supremum, including for infinite
$I$.

\part{A geometric characterization for continuous functions}\label{part:geometry}

To prove \eqref{eq:comparison} in both directions of
Theorem~\ref{thm:geom}, we use $G=\sum_{j\ge1}2^{-j}\ind_{E_j}$.
Given an admissible sequence $\cE$,
we compare the partial sums of $G$ with the quantities $H_j(\cE;x)$
and smooth the jumps of $G$ to obtain $f\in\CR$
(Sections~\ref{sec:transfer} and~\ref{sec:layers}). Given $f\in\CR$,
we construct the $E_j$ so that $S_nG(x)-S_nf(x)$ converges at every
point (Sections~\ref{sec:variable} and~\ref{sec:replace}).
In \sect{sec:lengths} we compute the superlevel sets of $H_j$ for
dyadic endpoints and positive rational thresholds, and examine
cancellation between the two terms in \eqref{eq:height}.

\section{From adjacent arcs to Fourier partial sums}\label{sec:transfer}

This section explains the triangular weight in \eqref{eq:arc-B}.
In the radial variable $u=d(x,y)$, the alternating triangles form a
periodic wave. We compare the two transforms obtained by integrating this
wave and a sine against $\Delta_x(u)\,\dd u/u$. Each transform can be
recovered from the other using only dilations towards higher frequencies.

We extend \eqref{eq:arc-B} to bounded measurable functions
$g:\T\to\R$ by setting
\[
 B_k(g;x,h)=\frac1{h^2}\sum_{\sigma=\pm1}
 \int_{I_k^\sigma(x,h)}g(y)d(y,\partial I_k^\sigma(x,h))\,\dm(y).
\]
Use these quantities in \eqref{eq:arc-Z} to define $Z_h(g;x)$.
Then $Z_h(E;x)=Z_h(\ind_E;x)$. For fixed $x,h$, the map
$g\mapsto Z_h(g;x)$ is linear and vanishes on constants.

\begin{prop}\label{prop:transfer}
Fix $x\in\T$. Suppose $g:\T\to\R$ is bounded and measurable and
\eqref{eq:sym} holds with $a\in\R$. For the chosen representative
write $M_g=\sup_{y\in\T}|g(y)|$. Then
\begin{equation}\label{eq:transfer}
 \frac{2\pi}{3}\limsup_{n\to\infty}|S_ng(x)-a|
 \le\limsup_{h\downarrow0}|Z_h(g;x)|
 \le\pi\limsup_{n\to\infty}|S_ng(x)-a|.
\end{equation}
In particular
\begin{align}
 S_ng(x)\text{ converges}
       &\quad\Longleftrightarrow\quad Z_h(g;x)\to0
                                     \quad(h\downarrow0),\label{eq:transconv}\\
 \sup_n|S_ng(x)|<\infty
       &\quad\Longleftrightarrow\quad
          \sup_{0<h\le1/64}|Z_h(g;x)|<\infty.\label{eq:transbound}
\end{align}
There is also an absolute $C$ such that for $2n+1\ge64$,
\begin{equation}\label{eq:transfinite}
 |S_ng(x)|\le C M_g+C\sup_{0<h\le1/(2n+1)}|Z_h(g;x)|.
\end{equation}
\end{prop}

\begin{proof}
To prove \eqref{eq:transfer}, we compare $S_ng(x)-a$ with a sine
integral at frequency $2n+1$, and $Z_h(g;x)$ with an integral against
a triangular wave at frequency $1/h$. We then express each integral
as a sum of dilates of the other. The sums of the absolute coefficients
will give the constants in \eqref{eq:transfer}.

Recall that $\Delta_x(u)=g(x+u)+g(x-u)-2a$ for $0<u\le1/2$.
For $v>0$ set
\[
        A_x(v)=\int_0^{1/4}\sin(\pi vu)\Delta_x(u)\,\frac{\dd u}u .
\]
Since $|\Delta_x|\le4M_g$ and
$|\sin(\pi vu)|\le\min\{\pi vu,1\}$,
\begin{equation}\label{eq:sine-size}
             |A_x(v)|\le C M_g\log(2+v).
\end{equation}
The Dirichlet kernel is even and has integral one. Thus
\[
 \begin{aligned}
 &S_ng(x)-a-\pi^{-1}A_x(2n+1)\\
 &\quad=\int_0^{1/4}\sin((2n+1)\pi u)\Delta_x(u)
            \left(\frac1{\sin(\pi u)}-\frac1{\pi u}\right)\dd u\\
 &\qquad+\int_{1/4}^{1/2}\sin((2n+1)\pi u)
                     \frac{\Delta_x(u)}{\sin(\pi u)}\,\dd u .
 \end{aligned}
\]
Taylor's formula gives $1/\sin(\pi u)-1/(\pi u)=O(u)$ on $(0,1/4]$. On
$[1/4,1/2]$ the factor $1/\sin(\pi u)$ is bounded. Both integrals
are bounded by $C M_g$ and tend to zero by the Riemann--Lebesgue lemma.
Also, differentiation under the integral, justified by the majorant
$\pi|\Delta_x(u)|$, gives
\[
       A_x'(v)=\pi\int_0^{1/4}\cos(\pi vu)\Delta_x(u)\,\dd u
                      \longrightarrow0\qquad(v\to\infty).
\]
For each $v\ge1$ there is $n\in\N_0$ with $|v-(2n+1)|\le1$. Integrating the
derivative over an interval of length at most one therefore yields
\begin{equation}\label{eq:odd-to-real}
 \limsup_{v\to\infty}|A_x(v)|
       =\pi\limsup_{n\to\infty}|S_ng(x)-a|.
\end{equation}

To express $Z_h(g;x)$ as an integral, we use the triangular wave $W:\R\to\R$.
For $t\in\R$ let $W(t)=(-1)^{\lfloor t\rfloor}\dist(t,\Z)$, where
$\dist(t,\Z)=\min_{j\in\Z}|t-j|$. This continuous odd function has
period two and $W(t+1)=-W(t)$. Put
\[
         J_x(v)=\int_0^{1/4}W(vu)\Delta_x(u)\,\frac{\dd u}u
                    \qquad(v>0).
\]
The integral converges absolutely since $|W(vu)|\le\min\{vu,1/2\}$.
Since $Z_h$ annihilates constants, $Z_h(g;x)=Z_h(g-a;x)$. In both
directions put $u=d(x,y)=ht$. For $k\le t\le k+1$ the distance to
the nearer endpoint is $h\min\{t-k,k+1-t\}=h\dist(t,\Z)$. Thus
the two factors of $h$ from the weight and the length element cancel
the denominator in \eqref{eq:arc-B}, giving
\[
 B_k(g-a;x,h)=\int_k^{k+1}\dist(t,\Z)\Delta_x(ht)\,\dd t .
\]
On subtracting the odd cell from the preceding even cell we obtain
\begin{equation}\label{eq:two-cells}
 Z_h(g;x)=\sum_{\ell=0}^{L(h)-1}
     \int_{2\ell}^{2\ell+2} W(t)\Delta_x(ht)\,\frac{\dd t}{\ell+1}.
\end{equation}
To replace $1/(\ell+1)$ by $2/t$, observe that
\[
 \left|\frac1{\ell+1}-\frac2t\right|
       \le\frac1{\ell(\ell+1)}
             \qquad(2\ell\le t\le2\ell+2,\ \ell\ge1).
\]
For $\ell=0$ the majorant $|W(t)|(1+2/t)$ is integrable on $(0,2)$.
For each fixed $\ell$ the integral of the error tends to zero by
\eqref{eq:sym}. More explicitly, for any integer $R\ge1$ and
$L(h)\ge R$, the sum of the absolute errors is at most
\[
 C\sup_{0<u\le 2Rh}|\Delta_x(u)|
 + C M_g\sum_{\ell\ge R}\frac1{\ell(\ell+1)}
 = C\sup_{0<u\le 2Rh}|\Delta_x(u)|+\frac{C M_g}{R}.
\]
Let $h\downarrow0$ first and then $R\to\infty$. After the replacement,
the substitution $u=ht$ gives the integral for $2J_x(1/h)$ up to
$2L(h)h$. The omitted part is bounded by
$4M_g\int_{2L(h)h}^{1/4}\dd u/u\le C M_g h$, since
$2L(h)h>1/4-2h$ and $h\le1/64$. We have proved
\begin{equation}\label{eq:ZJ}
 Z_h(g;x)=2J_x(1/h)+o_x(1)\quad(h\downarrow0),\qquad
 |Z_h(g;x)-2J_x(1/h)|\le C M_g.
\end{equation}
In fact the argument comparing \eqref{eq:two-cells} with the integral
uses only $|W(t)|\le\dist(t,\Z)$. This uniformity will allow a weight
depending on $h$ in \sect{sec:lengths}.

We next expand $W$ in a sine series to relate $J_x$ to $A_x$.
Define $\chi:\N\to\{-1,0,1\}$ by $\chi(q)=0$ for even $q$ and
$\chi(q)=(-1)^{(q-1)/2}$ for odd $q$. Multiplication of odd residue
classes modulo four gives $\chi(qr)=\chi(q)\chi(r)$. As
$W(t)=\min\{t,1-t\}$ on $[0,1]$, integration by parts gives
\[
 \begin{aligned}
 2\int_0^1 W(t)\sin(\pi qt)\,\dd t
 &=\frac2{\pi q}\left(\int_0^{1/2}-\int_{1/2}^1\right)
                                \cos(\pi qt)\,\dd t
 =\frac{4\chi(q)}{\pi^2q^2}.
 \end{aligned}
\]
The sine series with these coefficients converges absolutely and
uniformly to $W$, by uniqueness of Fourier coefficients for continuous
functions, which follows from \eqref{eq:fejer} after rescaling.
For fixed $v>0$,
\[
 \sum_{q\ge1}\frac1{q^2}
      \int_0^{1/4}|\sin(\pi qvu)\Delta_x(u)|\,\frac{\dd u}u
     \le C M_g\sum_{q\ge1}\frac{\log(2+qv)}{q^2}<\infty .
\]
Integrating the sine series term by term therefore gives
\begin{equation}\label{eq:direct}
             2J_x(v)=\frac8{\pi^2}\sum_{q\ge1}
                                \frac{\chi(q)}{q^2}A_x(qv).
\end{equation}
Let $\mu$ be the arithmetic M\"obius function on $\N$. Thus $\mu(1)=1$,
$\mu(q)=0$ when a prime square divides $q$, and $\mu(q)=(-1)^l$
when $q$ is a product of $l$ distinct primes. We claim that
\begin{equation}\label{eq:inverse}
       A_x(v)=\frac{\pi^2}8\sum_{q\ge1}\frac{\mu(q)\chi(q)}{q^2}
                                                      \,2J_x(qv).
\end{equation}
Substituting \eqref{eq:direct}, the double series of absolute values is
bounded by
\[
 C M_g\sum_{q,r\ge1}\frac{\log(2+qrv)}{q^2r^2}<\infty,
\]
by \eqref{eq:sine-size} and $\log(2+qrv)\le\log(2+v)+\log q+\log r$.
Grouping by $s=qr$, the coefficient of $A_x(sv)$ is
$\chi(s)s^{-2}\sum_{q\mid s}\mu(q)$. The divisor sum is $1$ for $s=1$
and zero otherwise, by expanding the product of $1-1$ over the distinct
prime divisors. This proves \eqref{eq:inverse}.

It remains to compute the absolute sums in \eqref{eq:direct} and \eqref{eq:inverse}.
Evaluating the sine series at $1/2$ and applying Parseval on a period give
\[
 \frac4{\pi^2}\sum_{q\ {\rm odd}}\frac1{q^2}=\frac12,\qquad
 \frac{16}{\pi^4}\sum_{q\ {\rm odd}}\frac1{q^4}
                   =2\int_0^1 W(t)^2\,\dd t=\frac16 .
\]
Every positive odd integer is uniquely an odd square times a square-free
odd number. Summing the inverse squares of these products gives
\[
   \sum_{q\ {\rm odd}}\frac{|\mu(q)|}{q^2}
   =\frac{\sum_{q\ {\rm odd}}q^{-2}}{\sum_{q\ {\rm odd}}q^{-4}}
   =\frac{12}{\pi^2}.
\]
The sums of the absolute coefficients in \eqref{eq:direct} and
\eqref{eq:inverse} are therefore $1$ and $3/2$. All arguments $qv$
are at least $v$. For every $V>0$ this yields, in the extended reals,
\begin{equation}\label{eq:tail-compare}
 \frac23\sup_{v\ge V}|A_x(v)|
     \le \sup_{v\ge V}|2J_x(v)|
     \le \sup_{v\ge V}|A_x(v)|.
\end{equation}
Let $V\to\infty$ and apply \eqref{eq:odd-to-real} and \eqref{eq:ZJ}.
This proves \eqref{eq:transfer}. By \eqref{eq:fejer} and \eqref{eq:sym}
the only possible limit is $a$. On scales bounded away from zero,
\eqref{eq:arc-Z} has a bounded number of bounded terms. These observations
give \eqref{eq:transconv} and \eqref{eq:transbound}.
Finally, take $V=2n+1\ge64$. Since $|a|\le M_g$, the uniform
error estimates above and \eqref{eq:tail-compare} give
\eqref{eq:transfinite}:
\begin{align*}
 |S_ng(x)|&\le C M_g+\pi^{-1}|A_x(V)|\\
 &\le C M_g+\frac{3}{2\pi}\sup_{v\ge V}|2J_x(v)|\\
 &\le C M_g+C\sup_{0<h\le1/V}|Z_h(g;x)|. \qedhere
\end{align*}
\end{proof}

\section{The two relevant layers at a given scale}\label{sec:layers}

Given an admissible sequence $\cE$, we first realize the sets on the
right of \eqref{eq:geomD} and \eqref{eq:geomK} as $D(G)$ and $\UD(G)$
for the bounded function
\begin{equation}\label{eq:G}
          G:\T\to[0,1],\qquad G=\sum_{j=1}^\infty2^{-j}\ind_{E_j}.
\end{equation}
There are two issues. The test \eqref{eq:height} uses just two terms of
this series at each scale, and $G$ can be discontinuous. We show first that
the other terms have vanishing total contribution at each point, then
remove the jumps with a summable error in the partial sums.

\subsection{The contribution of the other layers}
For a finite union of arcs $E$, a pair of adjacent arcs in a fixed
direction contributes zero if $\ind_E$ is constant almost everywhere
on their union. A nonzero contribution therefore requires an endpoint
of $E$ in the interior of the union, possibly at the common endpoint of
the two arcs. An endpoint at $x$ does not affect any integral. If instead an
endpoint $y$ lies inside pair $\ell$ at distance $u=d(x,y)>0$,
then $2\ell h\le u\le2(\ell+1)h$. Thus the coefficient
$1/(\ell+1)$ of this pair is at most $\min\{1,2h/u\}$. In a fixed direction each of the two normalized integrals in
\eqref{eq:arc-B} lies in $[0,1/4]$. It follows that
\begin{equation}\label{eq:endpoint-bound}
 |Z_h(E;x)|\le C\sum_{\substack{y\in\partial E\\0<d(x,y)\le1/4}}
                        \min\{1,h/d(x,y)\}.
\end{equation}
With $\rho=d(E)$ there are at most $1/\rho$ endpoints, of which at most
one lies at distance strictly less than $\rho/2$ from $x$. Hence
\begin{equation}\label{eq:early}
 \sup_{0<h\le\rho^2,\ h\le1/64}|Z_h(E;x)|\le C,\qquad
             \lim_{h\downarrow0}Z_h(E;x)=0 .
\end{equation}
For the bound use $C(1+2h/\rho^2)$, and for the limit use finiteness of
the sum in \eqref{eq:endpoint-bound} with all distances strictly positive.
This limit is for a fixed set and point. A second estimate, useful for a
set of small length, is
\begin{equation}\label{eq:late}
                      |Z_h(E;x)|\le m(E)/(2h).
\end{equation}
Indeed each distance in \eqref{eq:arc-B} is at most $h/2$, and the
integration arcs have disjoint interiors.

\begin{lem}\label{lem:two}
For every $x\in\T$,
\begin{equation}\label{eq:two}
 \lim_{j\to\infty}\sup_{d_j^2\le h\le d_{j-1}^2}
 \left|Z_h(G;x)-2^{-j}\left(Z_h(E_j;x)+\tfrac12 Z_h(E_{j+1};x)\right)\right|
 =0.
\end{equation}
\end{lem}
\begin{proof}
For fixed $h$, uniform convergence in \eqref{eq:G} allows us to
integrate term by term in \eqref{eq:arc-B}. Before taking the supremum in
\eqref{eq:two}, the triangle inequality bounds the absolute value by
\[
          \sum_{i<j}2^{-i}|Z_h(E_i;x)|
       +  \sum_{i\ge j+2}2^{-i}|Z_h(E_i;x)|.
\]
For $i\ge j+2$, the mass bound in \eqref{eq:spacing} gives
$m(E_i)\le d_{i-2}^2\le d_j^2\le h$. By \eqref{eq:late} the second sum
is at most $2^{-j-2}$. For $i<j$ we have $h\le d_{j-1}^2\le d_i^2$.
Thus each summand of the first sum is bounded by $C2^{-i}$ by
\eqref{eq:early}. For fixed $i$ its supremum over $0<h\le d_{j-1}^2$
tends to zero by the same formula. Summable domination over $i$ proves
\eqref{eq:two}.
\end{proof}

The one-sided limits of $G$ exist at every point, by uniform convergence
and the existence of those limits for each indicator. Write
$G^\circ(x)=(G(x+)+G(x-))/2$. Since the intervals of scales in
\eqref{eq:height} cover $(0,1/64]$ with upper endpoints decreasing to
zero, Lemma~\ref{lem:two} gives
\begin{equation}\label{eq:two-limsup}
             \limsup_j H_j(\cE;x)=\limsup_{h\downarrow0}|Z_h(G;x)|.
\end{equation}
Indeed, the supremum over the scale intervals with $j\ge J$ is the
supremum over $(0,d_{J-1}^2]$, and taking absolute values changes the
error by at most the quantity in \eqref{eq:two}. By
Proposition~\ref{prop:transfer}, it remains to pair $G$ with a continuous
real function $f$ in such a way that
\begin{equation}\label{eq:pair}
           S_nG(x)-G^\circ(x)=S_nf(x)-f(x)+o_x(1)
                           \qquad(n\to\infty)
\end{equation}
at every $x$. We shall use this same reduction in the converse direction.

\subsection{Changing a set near separated points}
The following estimate handles both smoothing and the eventual
equalization of arc lengths.

\begin{lem}\label{lem:short}
Let $0<\rho\le1/2$. Suppose that $y_1,\ldots,y_s\in\T$ are pairwise
at distance at least $\rho$, and that $J_i$ is an arc with endpoint $y_i$
and length at most $\rho^2/4$ for each $1\le i\le s$. Then
\[
    \sup_{n\ge0,\ x\in\T}\sum_{i=1}^s|S_n\ind_{J_i}(x)|\le C.
\]
\end{lem}
\begin{proof}
Fix $x\in\T$ and $n\in\N_0$. At most one $y_i$ can have $d(x,y_i)<\rho/2$. Use
\eqref{eq:primitive} for its arc. Every other $J_i$ has distance at least
$\rho/2-\rho^2/4\ge\rho/4$ from $x$. By \eqref{eq:dirbound} their
total contribution is bounded by $2s(\rho^2/4)/\rho\le1/2$, since
$s\le1/\rho$ by separation.
\end{proof}

\begin{cor}\label{cor:smoothing}
For every finite union of arcs $E$ there exists a smooth
$p:\T\to[0,1]$ such that
\begin{equation}\label{eq:smoothing}
                    \sup_{n\ge0}\|S_n(\ind_E-p)\|_\infty\le C .
\end{equation}
\end{cor}
\begin{proof}
Let $\rho=d(E)$ and let $\psi:\T\to[0,\infty)$ be smooth, of integral
one and supported in $B(0,\rho^2/100)$. Put $p=\psi*\ind_E$.
For $t$ in this ball, $\ind_E-\ind_{E+t}$ is, except at finitely many
endpoints, a signed sum of indicators of arcs from $y$ to $y+t$ for
$y\in\partial E$. The translation is shorter than every gap and every
component, so these arcs have disjoint interiors. Lemma~\ref{lem:short}
bounds the partial sums of the signed sum by $C$. Since $D_n$ is bounded for each $n$, Fubini's theorem gives
\[
 |S_n(\ind_E-p)(x)|
 \le\int_\T\psi(t)\big|S_n(\ind_E-\ind_{E+t})(x)\big|\,\dm(t)
 \le C,
\]
which proves \eqref{eq:smoothing}.
\end{proof}

\begin{lem}\label{lem:exchange}
For a function $v:\T\to\R$ with one-sided limits write
$v^\circ(x)=(v(x+)+v(x-))/2$. For $j\in\N$ let $u_j=\ind_{E_j}-p_j$, where each $E_j$ is a finite union of arcs and
$p_j:\T\to\R$ is smooth. Suppose
\[
        \sup_j\|p_j\|_\infty+\sup_{j,n}\|S_nu_j\|_\infty<\infty .
\]
Then $u=\sum_{j\ge1}2^{-j}u_j$ has one-sided limits everywhere, and
\begin{equation}\label{eq:exchange}
        \lim_{n\to\infty}S_nu(x)=u^\circ(x)
          =\sum_{j\ge1}2^{-j}\frac{u_j(x+)+u_j(x-)}2
                              \qquad(x\in\T).
\end{equation}
\end{lem}
\begin{proof}
The series for $u$ converges uniformly, which gives the assertion about
the one-sided limits and permits application of $S_n$ term by term for
each fixed $n$. For fixed $j,x$ we have
\[
        u_j(x+t)+u_j(x-t)-2u_j^\circ(x)=O_{j,x}(t)\quad(t\downarrow0)
\]
because $\ind_{E_j}$ is constant on each of two sufficiently short open
intervals abutting $x$. In the integral for $S_nu_j(x)-u_j^\circ(x)$,
the quotient of this symmetric difference by $\sin(\pi t)$ belongs to
$L^1(0,1/2)$. The Riemann--Lebesgue lemma gives
$S_nu_j(x)\to u_j^\circ(x)$. To see why the dependence on $j$ in
the local estimate causes no difficulty, put
$M=\sup_{i,n}\|S_nu_i\|_\infty$. The limit just proved gives
$|u_j^\circ(x)|\le M$. For every $J\in\N$ we therefore have
\[
 |S_nu(x)-u^\circ(x)|
 \le\sum_{j=1}^J2^{-j}|S_nu_j(x)-u_j^\circ(x)|+2M\,2^{-J}.
\]
First let $n\to\infty$ with $J$ fixed, then let $J\to\infty$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:geom} from an admissible sequence]
Use Corollary~\ref{cor:smoothing} to choose $p_j$ for $E_j$, and put
$f=\sum_{j\ge1}2^{-j}p_j$. The sum converges uniformly to a continuous
real function. Lemma~\ref{lem:exchange} applied to $u=G-f$ gives
\eqref{eq:pair}. Consequently \eqref{eq:two-limsup} and
\eqref{eq:transfer} for $g=G$, $a=G^\circ(x)$ give
\eqref{eq:comparison}. Each individual $H_j$ is bounded on $\T$, since
its scales are bounded away from zero. Thus a positive limsup gives
\eqref{eq:geomD}, and an infinite limsup is equivalent to the condition
in \eqref{eq:geomK}.
\end{proof}

\section{Arcs of variable length in a fine partition}\label{sec:variable}

For the converse in Theorem~\ref{thm:geom} we need to replace a smooth
$p:\T\to(0,1/16]$ by one indicator $\ind_E$. The crucial requirement is
an absolute bound for
\[
                 \sup_{n\ge0}\|S_n(\ind_E-p)\|_\infty,
\]
independent of the derivatives of $p$. Matching a prescribed finite
list of Fourier coefficients does not control the partial sums whose
orders grow with the number of components of $E$.

Fix a smooth function $r:\T\to[0,1/4]$.
For $N\in\N$ put
\begin{equation}\label{eq:pulse}
               E_N(r)=\{x\in\T:d(Nx,0)<r(x)/2\}.
\end{equation}
For each $j=0,\ldots,N-1$ consider the cell of length $1/N$ centered
at $j/N$. Use a lift of the cell to the line, also for $j=0$. The inequalities are
$-r(x)/2<Nx-j<r(x)/2$. If $N>\|r'\|_\infty$, both
$x\mapsto Nx\pm r(x)/2$ are strictly increasing. In each cell $E_N(r)$ is
then empty or an open interval contained in the
central quarter of the cell. Thus $\ol{E_N(r)}\setminus E_N(r)$ is finite.

For a continuous function $b:\T\to\C$ with absolutely summable Fourier
coefficients denote its Wiener norm by
$\|b\|_{\cW}=\sum_{k\in\Z}|\wh b(k)|$. For $\ell\in\Z$ let
$\beta_\ell:[0,1/4]\to\R$ and $b_\ell[r]:\T\to\R$ be given by
\begin{equation}\label{eq:beta}
 \beta_0(t)=t,\qquad
 \beta_\ell(t)=\frac{\sin(\pi\ell t)}{\pi\ell}\quad(\ell\ne0),\qquad
 b_\ell[r](x)=\beta_\ell(r(x)).
\end{equation}
Indeed $\int_{-r(x)/2}^{r(x)/2}e(-\ell t)\,\dd t=b_\ell[r](x)$.
This is the Fourier coefficient in an auxiliary circle variable before
that variable is set equal to $Nx$.

\begin{lem}\label{lem:profile}
Suppose that $B\ge1$ and $\sup_{\ell\in\Z}\|b_\ell[r]\|_{\cW}\le B$.
For all sufficiently large integers $N$,
\begin{equation}\label{eq:pulse-bound}
             \sup_{n\ge0}\|S_n\ind_{E_N(r)}\|_\infty\le C(1+B).
\end{equation}
The lower bound on $N$ may depend on $r$, while $C$ is absolute.
For each fixed $k\in\Z$ we also have
\begin{equation}\label{eq:pulse-weak}
              \wh{\ind_{E_N(r)}}(k)\longrightarrow\wh r(k)
                                           \quad(N\to\infty).
\end{equation}
\end{lem}

\begin{proof}
For $n>N^{3/2}$ the integral over each interval is small unless $x$ is
near its cell. For $n\le N^{3/2}$ we group the frequencies around the
integer multiples of $N$. At most two groups will need the Wiener bound.
The complete groups together reproduce a partial sum for a single
interval. The choice $N^{3/2}$ serves both estimates. Above it the
sum of the distant contributions is $O(N^{-1/2}\log(2N))$. Below it
we have $n/N\le\sqrt N$, so even for $|\ell|\le 2\sqrt N+4$ the
threshold $C_r\max\{1,|\ell|\}$ in \eqref{eq:nonstationary} will
be smaller than $N/2$ once $N$ is large.

First fix $n>N^{3/2}$ and $x\in\T$. At most five centers $j/N$ have $d(x,j/N)\le2/N$.
Use \eqref{eq:primitive} for each of their intervals. Of the other
centers, at most four have distance in $[a/N,(a+1)/N)$ for any integer
$a\ge2$. Points of such cells have distance at least $a/(2N)$ from $x$.
The second bound of Lemma~\ref{lem:primitive} gives
\[
 |S_n\ind_{E_N(r)}(x)|\le
       C+C\sum_{a=2}^N\frac{N}{(n+1)a}
       \le C+C\frac{\log(2N)}{\sqrt N}.
\]

To treat the remaining orders and prove \eqref{eq:pulse-weak}, we
compute the Fourier coefficients of $\ind_{E_N(r)}$. Write
$b_\ell=b_\ell[r]$. We first show,
with a constant $C_r\ge1$,
\begin{equation}\label{eq:nonstationary}
       |\wh b_\ell(s)|\le C_r|s|^{-2}
       \qquad(s,\ell\in\Z,\ |s|\ge C_r\max\{1,|\ell|\}).
\end{equation}
For $\ell=0$ integrate $r$ by parts twice in the Fourier coefficient.
For $\ell\ne0$ expand the sine in \eqref{eq:beta} into exponentials.
With $\phi_\pm(x)=\pm\ell r(x)/2-sx$ on $[0,1]$ we get
\[
 \wh b_\ell(s)=\frac{1}{2\pi\ii\ell}
       \left(\int_0^1 e(\phi_+(x))\,\dd x-\int_0^1 e(\phi_-(x))\,\dd x\right).
\]
Taking $C_r\ge1+\|r'\|_\infty$ ensures $|\phi_\pm'|\ge |s|/2$.
The boundary terms in integration by parts cancel since the
exponentials and $\phi_\pm'$ have equal values at the two endpoints.
Thus
\[
 \left|\int_0^1 e(\phi_\pm(x))\,\dd x\right|
 \le\frac1{2\pi}\int_0^1\frac{|\phi_\pm''(x)|}{|\phi_\pm'(x)|^2}\,\dd x
 \le C|\ell|\|r''\|_\infty |s|^{-2}.
\]
Restoring $1/(2\pi\ii\ell)$ proves \eqref{eq:nonstationary} upon
increasing $C_r$.

For $N>2C_r$ we claim the absolutely convergent identity
\begin{equation}\label{eq:pulse-coeff}
        \wh{\ind_{E_N(r)}}(k)=\sum_{\ell\in\Z}\wh b_\ell(k-\ell N)
                                                     \quad(k\in\Z).
\end{equation}
Take the Fej\'er mean of order $M$ in the auxiliary variable $t$ of
$\ind_{\{d(t,0)<r(x)/2\}}$ and then put $t=Nx$. The result is
\[
        \sum_{|\ell|<M}(1-|\ell|/M)b_\ell(x)e(\ell Nx).
\]
It lies between $0$ and $1$. It converges as $M\to\infty$ to
$\ind_{E_N(r)}(x)$ except possibly where $Nx$ is an endpoint of the
interval for a positive $r(x)$. There are at most two such points in
each cell by strict monotonicity. If $r(x)=0$ the means vanish.
Dominated convergence therefore applies when taking the $k$th
coefficient in $x$. On the other hand, if $|\ell|N>2|k|$, then
$|k-\ell N|>|\ell|N/2$, so \eqref{eq:nonstationary} bounds the summand
by $4C_r/(\ell N)^2$. This proves \eqref{eq:pulse-coeff}, including
absolute convergence. For $N>2\max\{C_r,|k|\}$ the sum of the nonzero $\ell$ terms
is $O_r(N^{-2})$, which gives \eqref{eq:pulse-weak}.

We now prove \eqref{eq:pulse-bound} for $0\le n\le N^{3/2}$.
Let $L$ be the nearest nonnegative integer to $n/N$, taking the
smaller in a tie. In particular $|n-LN|\le N/2$ and $L\le\sqrt N+1$.
The contribution with index $\ell$ in \eqref{eq:pulse-coeff} is
\[
       P_{\ell,n}(x)=e(\ell Nx)
            \sum_{\substack{s\in\Z\\|s+\ell N|\le n}}\wh b_\ell(s)e(sx).
\]
Indeed, the finite sum over $|k|\le n$ may be interchanged with the
absolutely convergent sum in \eqref{eq:pulse-coeff}; setting $s=k-\ell N$
then gives $S_n\ind_{E_N(r)}=\sum_\ell P_{\ell,n}$. The interval
$[-n,n]$ has its endpoints within $N/2$ of $-LN$ and $LN$. For
$|\ell|<L$ we complete the sum over $s$ to the full Fourier series
of $b_\ell$; for $|\ell|>L$ we discard it. Only the groups centered
at $\pm LN$ are left unchanged. The cost of these two operations is
bounded by the omitted and discarded coefficients, respectively:
\begin{equation}\label{eq:pulse-split}
 \begin{aligned}
 S_n\ind_{E_N(r)}
  &=\sum_{|\ell|<L} b_\ell(\cdot)e(\ell N\cdot)
          +\sum_{|\ell|=L}P_{\ell,n}+\mathcal R_{n,N},\\
 \|\mathcal R_{n,N}\|_\infty
  &\le\sum_{|\ell|<L}\sum_{|s+\ell N|>n}|\wh b_\ell(s)|
       +\sum_{|\ell|>L}\sum_{|s+\ell N|\le n}|\wh b_\ell(s)|.
 \end{aligned}
\end{equation}
The contribution of $|\ell|<L$ vanishes when $L=0$. For $L\ge1$ its value at
$x$ is the symmetric sum of order $L-1$ at $Nx$ for the indicator of
$(-r(x)/2,r(x)/2)$. It is bounded by \eqref{eq:primitive}.
The terms with $|\ell|=L$ contribute at most $2B$ in supremum norm,
including when $L=0$.

It remains to bound the two sums of coefficients in
\eqref{eq:pulse-split}. If $|\ell|\le2L+2$ and $|\ell|\ne L$, let
$a=\big||\ell|-L\big|\ge1$. For $|\ell|<L$, an omitted $s$ has
$|s|\ge n-|\ell|N\ge(a-1/2)N$. For $|\ell|>L$, a retained $s$ has
$|s|\ge|\ell|N-n\ge(a-1/2)N$. Increase the lower bound on $N$ so that
$N/2\ge C_r(2\sqrt N+4)$. In both cases \eqref{eq:nonstationary}
now applies, giving a bound $C'_r/(aN)$ after summation over $s$.
Each $a$ occurs at most four times. The total is at most
$C''_r\log(2N)/N$.

For $|\ell|>2L+2$ all $2n+1$ retained indices satisfy
$|s|\ge|\ell|N/2$. Their combined contribution is at most
\[
       \frac{4C_r(2n+1)}{N^2}
              \sum_{|\ell|>2L+2}\frac1{\ell^2}
       \le\frac{C'_r(2n+1)}{N^2(L+1)}\le\frac{C''_r}N .
\]
The last inequality uses $n\le(L+1/2)N$. Choose $N$ large enough that
the total bound for $\mathcal R_{n,N}$ is at most one throughout
$0\le n\le N^{3/2}$. Together with the complete and partially retained
groups in \eqref{eq:pulse-split} and the high-order estimate this proves
\eqref{eq:pulse-bound}.
\end{proof}

\section{Replacing smooth functions by finite unions of arcs}\label{sec:replace}

By \eqref{eq:beta}, $b_0[r]=r$. For a
general smooth function $p$ with small values, $\|p\|_{\cW}$ can be
large. We therefore apply Lemma~\ref{lem:profile} to separate pieces of
$p$, taking different cell sizes in different parts of the circle. We
will make the corresponding sets disjoint while keeping the total error
bounded independently of the number of pieces.

\begin{prop}\label{prop:replace}
There is an absolute constant $C$ with the following property.
For every smooth $p:\T\to(0,1/16]$ and every $\delta>0$ one can find a
finite union of arcs $E$ such that
\begin{equation}\label{eq:binary}
       \left|m(E)-\int_\T p\,\dm\right|<\delta,\qquad
       \sup_{n\ge0}\|S_n(\ind_E-p)\|_\infty\le C.
\end{equation}
\end{prop}

\subsection{A uniform Wiener norm bound under modulation}
For a smooth $F:\T^2\to\C$ let
\[
  \wh F(k,l)=\int_\T\int_\T F(x,t)e(-kx-lt)\,\dm(t)\,\dm(x),
  \qquad
  \|F\|_{\cW(\T^2)}=\sum_{k,l\in\Z}|\wh F(k,l)|.
\]
We use the following elementary bound to handle a rapidly varying
factor in a short arc. The second variable records that factor before
its frequency is chosen.

\begin{lem}\label{lem:wiener}
Let $0<h\le1/8$, $a\ge1$ and $M>0$. Suppose $F:\T^2\to\C$ is smooth,
vanishes outside $I\times\T$ for some arc $I$ of length at most $2h$,
and satisfies
\begin{equation}\label{eq:wiener-hyp}
         |F|\le M/a,\qquad h^2|\partial_x^2 F|+|\partial_t^2 F|\le Ma .
\end{equation}
For every $N\in\N$,
\begin{equation}\label{eq:wiener}
       \|x\mapsto F(x,Nx)\|_{\cW}\le\|F\|_{\cW(\T^2)}\le CM .
\end{equation}
\end{lem}
\begin{proof}
For $k,l\in\Z$ put $w(k,l)=1+(hk/a)^2+(l/a)^2$. By Cauchy--Schwarz it suffices to
bound the two factors in
\[
 \sum_{k,l}|\wh F(k,l)|\le
 \left(\sum_{k,l}w(k,l)^{-2}\right)^{1/2}
 \left(\sum_{k,l}w(k,l)^2|\wh F(k,l)|^2\right)^{1/2}.
\]
Since $w(k,l)^2\ge(1+(hk/a)^2)(1+(l/a)^2)$, the first sum is at most
\[
       \sum_{k\in\Z}\frac1{1+(hk/a)^2}
       \sum_{l\in\Z}\frac1{1+(l/a)^2}\le C a^2/h .
\]
Here comparison with the integral of $(1+t^2)^{-1}$ on the positive
half-line bounds the two sums by $Ca/h$ and $Ca$. For the other sum
use $(1+u+v)^2\le3(1+u^2+v^2)$ and Parseval to obtain
\[
 \begin{aligned}
 \sum_{k,l}w(k,l)^2|\wh F(k,l)|^2
 &\le C\left(\|F\|_2^2+\frac{h^4}{a^4}\|\partial_x^2F\|_2^2
                    +\frac1{a^4}\|\partial_t^2F\|_2^2\right)
 \le C M^2 h/a^2 .
 \end{aligned}
\]
All three norms are on $\T^2$, and the last bound follows from
\eqref{eq:wiener-hyp} and the support of measure at most $2h$.
Multiplication gives the second inequality of \eqref{eq:wiener}.
Absolute uniform convergence now allows substitution of $t=Nx$.
The coefficient at $s\in\Z$ becomes $\sum_{k+Nl=s}\wh F(k,l)$,
which proves the first inequality by summing absolute values.
\end{proof}

\subsection{Two interlacing families}
\begin{proof}[Proof of Proposition~\ref{prop:replace}]
We will write $\ind_E-p=\sum_i u_i$ almost everywhere. Each $u_i$
will satisfy $\sup_n\|S_nu_i\|_\infty\le C_*$. We also choose arcs
$V_i$ of overlap at most two and pairwise disjoint intervals $J_i$
of orders so that $|S_nu_i(x)|<\delta_i$ whenever $x\notin V_i$ and
$n\notin J_i$. Taking $\sum_i\delta_i<1$ then gives the bound
$3C_*+1$ in \eqref{eq:binary}.

We first decompose $p$ by a partition of unity. Take an even integer $2q\ge8$ so large that, with $h=1/(2q)$,
\begin{equation}\label{eq:hcondition}
               h\|p'\|_\infty+h^2\|p''\|_\infty\le1.
\end{equation}
Let $\cA$ and $\cB$ consist of the even and odd indices in
$\{0,\ldots,2q-1\}$, respectively. Choose smooth
$\theta_i:\T\to[0,1]$ for $i\in\cA\cup\cB$ such that
\[
 \sum_i\theta_i=1,\qquad \supp\theta_i\subset B(ih,3h/4),\qquad
             \|\theta_i^{(s)}\|_\infty\le C_s h^{-s}\quad(s=1,2).
\]
To obtain them, take a fixed nonnegative smooth function supported in
$(-3/4,3/4)$ and positive on $[-1/2,1/2]$. Dilate by $h$, translate to
each $ih$, periodize and divide each translate by their sum. At every
point the denominator has at most two nonzero summands and is bounded
below by the fixed minimum on $[-1/2,1/2]$. Differentiating the quotient
gives the asserted bounds.

Set $p_i=p\theta_i$ and $p_{\cB}=\sum_{i\in\cB}p_i$. By
\eqref{eq:hcondition}, the product rule and disjointness within each
family, every $v$ among the $p_i$ and $p_{\cB}$ satisfies
\begin{equation}\label{eq:spatial-deriv}
      0\le v\le1/16,\qquad h\|v'\|_\infty+h^2\|v''\|_\infty\le C.
\end{equation}
For each $\nu\in\cA$ take a smooth $\chi_\nu:\T\to[0,1]$ equal to one
on $\ol{B(\nu h,13h/16)}$ and zero outside $B(\nu h,7h/8)$, with the
same derivative bounds as for $\theta_i$. These functions have pairwise
disjoint supports. Finally fix a smooth $w:\T\to[0,2]$ with
\[
             \int_\T w\,\dm=1,\qquad w(t)=0\quad(d(t,0)\le1/16).
\]
For instance, normalize a smooth function between zero and one which
vanishes on this last arc and is one for $d(t,0)\ge1/8$. Its integral
is at least $3/4$.

To make the sets $E_{N_i}(r_i)$ disjoint, we choose the frequencies
for the even indices before those for the odd indices. At each index $i$ we define
$r_i:\T\to[0,1/8]$ using only the frequencies already chosen.
We then choose $N_i\in\N$ as specified below. Define
\begin{equation}\label{eq:interlacing}
 \begin{aligned}
       r_i&=p_i &&(i\in\cA),\\
       r_i(x)&=p_i(x)\left(1+\sum_{\nu\in\cA}\chi_\nu(x)
                   \big(w(N_\nu x)-1\big)\right) &&(i\in\cB).
 \end{aligned}
\end{equation}
At most one summand in the sum over $\nu$ is nonzero. The factor multiplying
$p_i(x)$ is a convex combination of $1$ and a value of $w$ and belongs
to $[0,2]$. Take $N_i>\|r_i'\|_\infty$ and put $E^{(i)}=E_{N_i}(r_i)$.

If $x\in E^{(\nu)}$ with $\nu\in\cA$, then
$d(x,\nu h)<3h/4$ and $d(N_\nu x,0)<1/32$. In a neighborhood of $x$
we have $\chi_\nu=1$ and $w(N_\nu\cdot)=0$. Thus $r_i$ vanishes there
for every $i\in\cB$. Within each family the supports are already
disjoint. Thus the open sets $E^{(i)}$ are pairwise disjoint. Let
$E=\ol{\bigcup_i E^{(i)}}$. We will check that $0<m(E)<1$.

For an odd index $i$, the indicator of $E^{(i)}$ approximates $r_i$ at low
frequencies. The difference $r_i-p_i$ in \eqref{eq:interlacing} is already fixed by the time
we choose $N_i$, so increasing $N_i$ cannot make its low frequencies
smaller. We therefore assign each term of $r_i-p_i$ to the even
index whose frequency it uses. Define
\begin{equation}\label{eq:pieces}
 \begin{aligned}
 u_\nu&=\ind_{E^{(\nu)}}-p_\nu+
      p_{\cB}\chi_\nu\big(w(N_\nu\cdot)-1\big) &&(\nu\in\cA),\\
 u_i&=\ind_{E^{(i)}}-r_i &&(i\in\cB).
 \end{aligned}
\end{equation}
Indeed, \eqref{eq:interlacing} gives
\[
 \sum_{i\in\cB}r_i=p_{\cB}+
 \sum_{\nu\in\cA}p_{\cB}\chi_\nu\big(w(N_\nu\cdot)-1\big).
\] Since passage to the closure
adds only finitely many endpoints,
\begin{equation}\label{eq:replacement-sum}
    \ind_E-p=\sum_{i\in\cA\cup\cB}u_i\quad\text{a.e.},\qquad
    \supp u_i\subseteq\ol{B(ih,7h/8)} .
\end{equation}

To bound the partial sums of each $u_i$ independently of the
frequencies already chosen, we first prove
\begin{equation}\label{eq:uniform-W}
   \sup_{i\in\cA\cup\cB,\ \ell\in\Z}\|\beta_\ell(r_i)\|_{\cW}\le C.
\end{equation}
For $i\in\cB$, the function $r_i$ involves the frequencies $N_\nu$,
$\nu\in\cA$, which can be arbitrarily large. Put $a=\max\{1,|\ell|\}$. From
\eqref{eq:beta}, for $0\le t\le1/4$,
\[
       |\beta_\ell(t)|\le1/a,\qquad
       |\beta_\ell'(t)|\le1,\qquad |\beta_\ell''(t)|\le\pi a .
\]
By the chain rule and \eqref{eq:spatial-deriv},
\[
 h^2|(\beta_\ell(p_i))''|
 \le \pi a(h|p_i'|)^2+h^2|p_i''|\le C a.
\]
Lemma~\ref{lem:wiener}, applied to a function independent of $t$, bounds
$\|\beta_\ell(p_i)\|_{\cW}$ by an absolute constant. This covers the
even indices.

For fixed $i\in\cB$, at most two even $\nu$ have
$\supp\chi_\nu\cap\supp p_i\ne\varnothing$. For each of them let
\[
 \begin{aligned}
 v_{i,\nu}(x,t)&=p_i(x)\big(1+\chi_\nu(x)(w(t)-1)\big),\\
 F_{i,\nu,\ell}(x,t)&=\beta_\ell(v_{i,\nu}(x,t))-\beta_\ell(p_i(x))
                         \qquad((x,t)\in\T^2).
 \end{aligned}
\]
Both functions are real and smooth, and $0\le v_{i,\nu}\le1/8$.
Disjointness of the $\chi_\nu$ supports gives the pointwise identity
\[
        \beta_\ell(r_i(x))=\beta_\ell(p_i(x))+
                        \sum_\nu F_{i,\nu,\ell}(x,N_\nu x).
\]
Indeed, when all the $\chi_\nu(x)$ vanish, each correction is zero.
Otherwise there is a unique active index $\nu_0$. If $p_i(x)\ne0$,
then $r_i(x)=v_{i,\nu_0}(x,N_{\nu_0}x)$ and the $\nu_0$ term replaces
$\beta_\ell(p_i(x))$ by precisely $\beta_\ell(r_i(x))$. If $p_i(x)=0$,
both sides vanish.
Before substitution, the product rule bounds
\[
 h|\partial_x v_{i,\nu}|+h^2|\partial_x^2 v_{i,\nu}|
      +|\partial_t v_{i,\nu}|+|\partial_t^2v_{i,\nu}|\le C
\]
using only the fixed functions and \eqref{eq:spatial-deriv}.
Consequently $|F_{i,\nu,\ell}|\le2/a$ and
$h^2|\partial_x^2F_{i,\nu,\ell}|+|\partial_t^2F_{i,\nu,\ell}|\le Ca$.
The support in $x$ has length at most $3h/2$. Lemma~\ref{lem:wiener}
bounds each substituted term uniformly in $N_\nu$, proving
\eqref{eq:uniform-W}. The same lemma with $a=1$ and support in
$\ol{B(\nu h,7h/8)}$ gives
\[
 \|p_{\cB}\chi_\nu(w(N_\nu\cdot)-1)\|_{\cW}
 \le\|(x,t)\mapsto p_{\cB}(x)\chi_\nu(x)(w(t)-1)\|_{\cW(\T^2)}\le C .
\]
Since $\|S_nr_i\|_\infty\le\|\beta_0(r_i)\|_{\cW}\le C$ by
\eqref{eq:uniform-W}, Lemma~\ref{lem:profile} and \eqref{eq:pieces}
give an absolute $C_*$ such that
\begin{equation}\label{eq:piece-all}
              \sup_{n\ge0}\|S_nu_i\|_\infty\le C_*
\end{equation}
as soon as $N_i$ is sufficiently large for the fixed $r_i$.
In particular, once the even frequencies are chosen, each odd
profile $r_i$ is fixed. The minimum size of $N_i$ required by
Lemma~\ref{lem:profile} may depend on all these earlier choices.
The constant $C_*$ is independent of them by \eqref{eq:uniform-W}
and the bound for the correction.

We now choose the $N_i$ so that, outside a neighborhood of $\supp u_i$,
the sums $S_nu_i$ can be large only for $n$ in an interval $J_i$
disjoint from the intervals already chosen. Let $V_i=B(ih,15h/16)$. At most two $V_i$ contain any given point.
Choose $\delta_i>0$ with
\[
  \sum_i\delta_i<
       \min\left\{\delta,\ \tfrac12\int_\T p\,\dm,\ 1/4\right\}.
\]
Choose the $N_i$ first for $i\in\cA$ and then for $i\in\cB$.
Starting with $M=0$, we choose $N_i$ so that \eqref{eq:piece-all} holds
and
\begin{equation}\label{eq:piece-low}
                \max_{0\le n\le M}\|S_nu_i\|_\infty<\delta_i.
\end{equation}
For the difference $\ind_{E^{(i)}}-r_i$ this is possible by
\eqref{eq:pulse-weak}, since only finitely many coefficients occur.
For $i\in\cA$ the $k$th coefficient of the correction in
\eqref{eq:pieces} is
\[
         \sum_{l\ne0}\wh w(l)\wh{p_{\cB}\chi_i}(k-lN_i)
                               \longrightarrow0\qquad(N_i\to\infty).
\]
Indeed $\wh w(0)=1$, the fixed smooth $w$ has absolutely summable
coefficients, and each coefficient at $k-lN_i$ tends to zero by the
Riemann--Lebesgue lemma. Domination by
$|\wh w(l)|\|p_{\cB}\chi_i\|_1$ justifies the limit. In either family,
\[
 \max_{0\le n\le M}\|S_nu_i\|_\infty
          \le\sum_{|k|\le M}|\wh u_i(k)|\longrightarrow0
                         \qquad(N_i\to\infty).
\]

Having fixed $N_i$, take $M'>M$ so large that
\begin{equation}\label{eq:piece-high}
             \sup_{x\notin V_i,\ n>M'}|S_nu_i(x)|<\delta_i .
\end{equation}
The set $E^{(i)}$ has finitely many interval components, each at distance at least $h/16$
from $\T\setminus V_i$. Lemma~\ref{lem:primitive} bounds their total
there by $C$ times their number divided by $(n+1)h$. The smooth terms
vanish there and their Fourier series converge absolutely and uniformly,
as follows by twice integrating their coefficients by parts. Assign
the orders $J_i=(M,M']\cap\Z$ to $i$ and replace $M$ by $M'$ before the
next index. The even terms, including their corrections, use only
$p_{\cB}$ and their own $N_i$. Thus subsequent choices leave all
previous estimates intact.

For fixed $x\in\T$ and $n\in\N_0$, at most two indices have $x\in V_i$ and at most one
has $n$ in its assigned interval. By \eqref{eq:replacement-sum},
\eqref{eq:piece-all}, \eqref{eq:piece-low} and \eqref{eq:piece-high},
\[
    |S_n(\ind_E-p)(x)|\le\sum_i|S_nu_i(x)|
                           \le3C_*+\sum_i\delta_i\le3C_*+1.
\]
At $n=0$ every term satisfies \eqref{eq:piece-low}. Hence the mass error
is less than $\sum_i\delta_i$, giving both the desired accuracy and
$0<m(E)<1$ since $\int p\,\dm\le1/16$. After joining any touching
closed intervals, $E$ is a finite union of arcs as required.
\end{proof}

\subsection{Equal lengths and dyadic endpoints}

\begin{lem}\label{lem:equal}
Let $E$ be a finite union of arcs. For all $\gamma,\delta>0$ there is
a finite union of arcs $E'\subseteq E$ with dyadic rational endpoints,
all of whose components have the same length $2^{-M}$ for some $M\in\N$,
such that
\begin{equation}\label{eq:equal}
 d(E')\le\gamma,\qquad m(E\setminus E')<\delta,\qquad
         \sup_n\|S_n(\ind_E-\ind_{E'})\|_\infty\le C .
\end{equation}
\end{lem}
\begin{proof}
We control two kinds of deleted intervals separately. The end pieces
are attached to the old endpoints, while the new gaps are attached to
a regularly spaced grid. Lemma~\ref{lem:short} will apply at two
different values of $\rho$.

Cut the circle at a dyadic rational point of the open complement of $E$
and lift it to an interval of length one. Put $\rho=d(E)$ and take
$t=2^{-M}<\min\{\gamma,\rho^2/100\}$. Starting from the cut, lay off
cells of length $t+t^2$. Increase $M$ so that the last incomplete cell,
if present, lies in the complement. In each closed cell contained in
$E$ retain its closed left subinterval of length $t$. Each old component
has length at least $\rho>2(t+t^2)$ and contains a whole cell. The
retained intervals form $E'$ with dyadic endpoints, since both the cut
and the step $t+t^2$ are dyadic rational. In particular
$d(E')\le t<\gamma$.

Up to endpoints the deleted set consists of pieces of length at most
$2t$ at old endpoints and gaps of length $t^2$ at the right ends of
whole cells. There are at most $1/\rho$ of the former and $1/t$ of
the latter. Thus $m(E\setminus E')\le2t/\rho+t$, which we make
less than $\delta$. The old endpoints are $\rho$-separated. The right
ends of the cells are $t$-separated, including across the cut since the
complementary arc there has length at least $\rho$. Apply
Lemma~\ref{lem:short} to the first family with separation $\rho$ and to
the second with separation $t$ after splitting each gap into a fixed
number of pieces. More explicitly, split each gap into four equal parts,
and group the parts with the same position in their gap. In each of
the four families the right endpoints are still $t$-separated and the
lengths are $t^2/4$. This gives the absolute bound in \eqref{eq:equal}.
\end{proof}

\subsection{Constructing the layers in order}
\begin{proof}[Proof of Theorem~\ref{thm:geom} from a continuous function]
Given $f\in\CR$ and $\eps_j>0$ for $j\in\N$, we seek \eqref{eq:pair}
with $G$ of the form \eqref{eq:G}. We will replace scaled successive
differences of real trigonometric polynomials $P_j$ uniformly
approximating $f$. The mass available for $E_j$ has to be known already
when choosing $P_{j-1}$. This is the reason for the index $j-2$ in
\eqref{eq:spacing}.

Starting with $d_{-1}=d_0=1/8$, impose
\begin{equation}\label{eq:budget}
 b_j=\min\{d_{j-2}^2,\eps_1,\ldots,\eps_j\},\qquad
             \|P_{j-1}-f\|_\infty\le 2^{-j}b_j/16 .
\end{equation}
First choose $P_0$ using $b_1$ and Fej\'er approximation. At step $j$,
the polynomial $P_{j-1}$ and the distance $d_{j-1}$ are known, so
$b_{j+1}$ is known. Choose $P_j$ using \eqref{eq:budget} with $j+1$.
Only after this choice do we construct $E_j$ and hence $d_j$.

To apply Proposition~\ref{prop:replace} define the real trigonometric polynomial
$p_j=2^j(P_j-P_{j-1})+b_j/8$. The sequence $(b_j)$ is nonincreasing,
so that
\[
 \begin{aligned}
 \|p_j-b_j/8\|_\infty
    &\le 2^j(\|P_j-f\|_\infty+\|P_{j-1}-f\|_\infty)
     \le b_{j+1}/32+b_j/16\le3b_j/32,\\
             b_j/32&\le p_j(x)\le7b_j/32<1/16\qquad(x\in\T).
 \end{aligned}
\]
Use Proposition~\ref{prop:replace} with mass accuracy $b_j/128$. Apply
Lemma~\ref{lem:equal} to the resulting set with
$\gamma=d_{j-1}^2$ and $\delta=b_j/128$, and call the final set $E_j$.
Adding the two mass errors and the two partial sum bounds gives
\begin{equation}\label{eq:chosen}
 \begin{gathered}
 b_j/64<m(E_j)<b_j,\qquad d_j=d(E_j)\le d_{j-1}^2,\\
                \sup_n\|S_n(\ind_{E_j}-p_j)\|_\infty\le C .
 \end{gathered}
\end{equation}
This completes the induction with all the prescribed restrictions.

To recover $f$, sum the definition of $p_j$ up to $J\in\N$:
\[
 \sum_{j=1}^J 2^{-j}p_j
 =\sum_{j=1}^J(P_j-P_{j-1})+\sum_{j=1}^J2^{-j}b_j/8
 =P_J-P_0+\sum_{j=1}^J2^{-j}b_j/8 .
\]
Subtract this identity from the first $J$ terms of \eqref{eq:G}
and let $J\to\infty$. Since $P_J\to f$ uniformly, we obtain
\begin{equation}\label{eq:telescope}
  G-f=\sum_{j\ge1}2^{-j}(\ind_{E_j}-p_j)-P_0+
                                 \sum_{j\ge1}2^{-j}b_j/8 .
\end{equation}
Both series in \eqref{eq:telescope} converge uniformly. By
\eqref{eq:chosen} and Lemma~\ref{lem:exchange}, the Fourier partial
sums of $\sum_{j\ge1}2^{-j}(\ind_{E_j}-p_j)$ converge at each $x$
to the average of its two one-sided limits there. The remaining terms
in \eqref{eq:telescope} form a fixed trigonometric polynomial. Hence
$S_n(G-f)(x)\to G^\circ(x)-f(x)$, as required in \eqref{eq:pair}.
As in \sect{sec:layers}, \eqref{eq:two-limsup} and
Proposition~\ref{prop:transfer} give \eqref{eq:comparison} and the two
set equalities.
\end{proof}

\begin{cor}\label{cor:complex}
Let $D,K\subseteq\T$. There exists a continuous function $f:\T\to\C$
with $D(f)=D$ and $\UD(f)=K$ if and only if there are two admissible
sequences $\cE^{(1)},\cE^{(2)}$
such that, on putting
\[
 M_j(x)=\max\{H_j(\cE^{(1)};x),H_j(\cE^{(2)};x)\},
\]
one has $D=\{\limsup_j M_j>0\}$ and $K=\{\sup_j M_j=\infty\}$.
To prescribe $D$ alone, omit the equality for $K$. Both sequences
may satisfy the additional restrictions of Theorem~\ref{thm:geom}.
\end{cor}
\begin{proof}
Write $f=u+\ii v$ with $u,v\in\CR$. The symmetric kernels are real,
so $S_nf=S_nu+\ii S_nv$. A complex sequence converges, or is bounded,
exactly when both real coordinates have the property. Thus
\[
            D(f)=D(u)\cup D(v),\qquad
            \UD(f)=\UD(u)\cup\UD(v).
\]
Apply Theorem~\ref{thm:geom} separately to $u$ and $v$. Conversely,
construct the two functions separately from the sequences and use the
same equalities.
\end{proof}

\begin{cor}\label{cor:head}
For $f\in\CC$, a trigonometric polynomial $P:\T\to\C$,
$a\in\N_0$ and $\eps>0$, there is $g\in\CC$ with $\Lambda_g=\Lambda_f$,
$\|g-P\|_\infty<\eps$ and $\wh g(k)=\wh P(k)$ for $|k|\le a$.
If $P$ and $f$ are real, so is $g$.
\end{cor}
\begin{proof}
For $M\in\N$ let $V_M=2\Phi_{2M}-\Phi_M$. By \eqref{eq:fejer},
$\wh V_M(k)=1$ for $|k|\le M$, and $V_M*f\to f$ uniformly.
Take $M\ge a$ so large that $\|f-V_M*f\|_\infty<\eps$, and set
$g=P+f-V_M*f$. This gives the coefficient and norm requirements.
The partial sums of $g-f$ eventually equal $g-f$ identically, which
preserves the limsup at every point.
\end{proof}

\section{Intersection lengths and finite calculations}\label{sec:lengths}

We give an equivalent test for Theorem~\ref{thm:geom} using only
intersection lengths, and a finite procedure for computing $H_j$ itself.
First we shorten each arc of length $h$ by $th$ at both ends, where
$0\le t\le1/2$. We combine the signed intersection lengths for $E_j$
and $E_{j+1}$, take the absolute value and then integrate in $t$.
The second method uses the endpoints of $E_j$ and $E_{j+1}$ and the
scale range in \eqref{eq:height} to determine an entire superlevel set
of $H_j$ by finitely many calculations. An example at the end of the
section explains why both $E_j$ and $E_{j+1}$ occur in \eqref{eq:height}.

\subsection{Shortening the arcs}
For $0\le t\le1/2$ and the indices of \eqref{eq:arc-B}, define
\begin{align*}
 I_{k,t}^{\sigma}(x,h)
    &=\{x+\sigma u:(k+t)h\le u\le(k+1-t)h\},\\
 B_{k,t}(E;x,h)
    &=\frac1h\sum_{\sigma=\pm1}m(E\cap I_{k,t}^{\sigma}(x,h)),\\
 Z_{h,t}(E;x)
    &=\sum_{\ell=0}^{L(h)-1}
         \frac{B_{2\ell,t}(E;x,h)-B_{2\ell+1,t}(E;x,h)}{\ell+1}.
\end{align*}
For bounded measurable $g:\T\to\R$, define $B_{k,t}(g;x,h)$ and
$Z_{h,t}(g;x)$ by replacing $m(E\cap I_{k,t}^\sigma(x,h))$ with
$\int_{I_{k,t}^\sigma(x,h)}g\,\dm$. Set
\begin{equation}\label{eq:shortened}
 H_j^*(\cE;x)=2^{-j}\sup_{d_j^2\le h\le d_{j-1}^2}
     \int_0^{1/2}|Z_{h,t}(E_j;x)+\tfrac12 Z_{h,t}(E_{j+1};x)|\,\dd t .
\end{equation}

\begin{cor}\label{cor:shortened}
Theorem~\ref{thm:geom} holds with $H_j^*$ in place of $H_j$,
including the constants in \eqref{eq:comparison}. For every admissible
$\cE$ and $x\in\T$,
\begin{equation}\label{eq:shortened-compare}
     H_j(\cE;x)\le H_j^*(\cE;x),\qquad
     \limsup_j H_j^*(\cE;x)\le\tfrac32\limsup_j H_j(\cE;x).
\end{equation}
\end{cor}
\begin{proof}
Within $I_k^\sigma$ the set of $t$ for which a point $y$ survives the
shortening has length $d(y,\partial I_k^\sigma)/h$. Fubini gives
$Z_h(E;x)=\int_0^{1/2}Z_{h,t}(E;x)\,\dd t$. This proves the first
inequality by the triangle inequality. For the reverse comparison we
first put back the other layers and then estimate the integral of the
absolute value by a sine integral.

The endpoint bound \eqref{eq:endpoint-bound} holds uniformly for
$Z_{h,t}$, with an adjusted absolute constant. Indeed, when a pair
has no jump in its interior, its two shortened arcs have equal length
and the same constant value of the indicator almost everywhere.
Otherwise the absolute contribution is at most $C/(\ell+1)$ as before.
The analogue of \eqref{eq:late} is $|Z_{h,t}(E;x)|\le m(E)/h$.
Thus both sums in the proof of Lemma~\ref{lem:two} tend to zero uniformly
in $t$ for fixed $x$. With $G$ as in \eqref{eq:G}, this gives
\begin{equation}\label{eq:shortenedG}
        \limsup_j H_j^*(\cE;x)
             =\limsup_{h\downarrow0}\int_0^{1/2}|Z_{h,t}(G;x)|\,\dd t .
\end{equation}

Fix $x\in\T$ and $0<h\le1/64$. Set $\omega(t)=\sgn Z_{h,t}(G;x)$ on $[0,1/2]$,
with $\sgn 0=0$. This is measurable because the integrals over moving
intervals are continuous in $t$. Let $W_\omega:\R\to\R$ be defined by
\[
 W_\omega(s)=\int_0^{\min(s,1-s)}\omega(t)\,\dd t\quad(0\le s\le1),
 \qquad W_\omega(s+1)=-W_\omega(s)\quad(s\in\R).
\]
This is an odd $2$-periodic Lipschitz function with
$|W_\omega(s)|\le\dist(s,\Z)$ and $|W_\omega'|\le1$ almost everywhere.
Take $\Delta_x$ from \eqref{eq:sym} with $g=G$ and $a=G^\circ(x)$.
For $s\in[k,k+1]$ the point $x+\sigma hs$ belongs to the shortened
arc precisely when $0\le t\le\min\{s-k,k+1-s\}$. Its signed weight
after integration in $t$ is therefore
\[
 (-1)^k\int_0^{\min\{s-k,k+1-s\}}\omega(t)\,\dd t=W_\omega(s).
\]
The shortened arcs in a pair have equal length, so subtracting
$G^\circ(x)$ leaves $Z_{h,t}(G;x)$ unchanged. By Fubini and
$\omega(t)Z_{h,t}(G;x)=|Z_{h,t}(G;x)|$,
\[
 \begin{aligned}
 \int_0^{1/2}|Z_{h,t}(G;x)|\,\dd t
 &=\sum_{\ell=0}^{L(h)-1}\int_{2\ell}^{2\ell+2}
           W_\omega(s)\Delta_x(hs)\,\frac{\dd s}{\ell+1}\\
 &=2\int_0^{1/4}W_\omega(u/h)\Delta_x(u)\,\frac{\dd u}{u}+o_x(1).
 \end{aligned}
\]
The error tends to zero even though $\omega$ depends on $h$:
the proof of \eqref{eq:ZJ} gives the same summable majorant for
every $W_\omega$ satisfying $|W_\omega(s)|\le\dist(s,\Z)$.

Write $a_q=2\int_0^1 W_\omega(s)\sin(\pi qs)\,\dd s$ for $q\in\N$.
Symmetry about $1/2$ makes $a_q=0$ for even $q$. Integration by
parts and Bessel's inequality for the orthonormal functions
$\sqrt2\cos(\pi qs)$ on $[0,1]$ give
\[
 \pi q a_q=2\int_0^1 W_\omega'(s)\cos(\pi qs)\,\dd s,\qquad
        \sum_{q\ge1}(\pi q)^2|a_q|^2\le2\int_0^1|W_\omega'|^2\le2.
\]
Cauchy--Schwarz and the identity $\sum_{q\ {\rm odd}}q^{-2}=\pi^2/8$ from
\sect{sec:transfer} give
\[
  \sum_{q\ge1}|a_q|
     \le\sqrt2\left(\sum_{q\ {\rm odd}}\frac1{\pi^2 q^2}\right)^{1/2}
     =\frac12,\qquad
  \sum_{q\ge1}|a_q|\log(2+q)
   \le\frac{\sqrt2}{\pi}
             \left(\sum_{q\ge1}\frac{\log^2(2+q)}{q^2}\right)^{1/2}.
\]
The first bound gives absolute uniform convergence of the sine series
for $W_\omega$. The logarithmically weighted bound justifies integrating
it term by term against $\Delta_x(u)\,\dd u/u$ as in \eqref{eq:direct}. For each $h$,
\[
 \left|2\int_0^{1/4}W_\omega(u/h)\Delta_x(u)\,\frac{\dd u}u\right|
       =\left|2\sum_{q\ge1}a_q A_x(q/h)\right|
       \le\sup_{v\ge1/h}|A_x(v)|.
\]
Using \eqref{eq:shortenedG} and the left inequality in
\eqref{eq:tail-compare}, we obtain
\[
 \begin{aligned}
 \limsup_j H_j^*(\cE;x)&\le\limsup_{v\to\infty}|A_x(v)|\\
 &\le\tfrac32\limsup_{v\to\infty}|2J_x(v)|\\
 &=\tfrac32\limsup_{h\downarrow0}|Z_h(G;x)|
  =\tfrac32\limsup_j H_j(\cE;x).
 \end{aligned}
\]
The last line follows from \eqref{eq:ZJ} and \eqref{eq:two-limsup}.
For the functions paired in \eqref{eq:pair}, we can stop at the first
line: $\limsup_{v\to\infty}|A_x(v)|=\pi\Lambda_f(x)$ by
\eqref{eq:odd-to-real}. This proves the
upper bound with the constant $\pi$ in \eqref{eq:comparison}. The
lower one follows from $H_j\le H_j^*$. Each fixed $H_j^*$ is bounded,
so both set identities follow as well.
\end{proof}

\subsection{A formula using endpoints}
For $v\ge0$ set $t=\dist(v,2\Z)$ and define $A:[0,\infty)\to\R$ by
\begin{equation}\label{eq:endprimitive}
 A(v)=\frac1{1+\lfloor v/2\rfloor}
 \begin{cases}
       t^2/2,&0\le t\le1/2,\\
       1/4-(1-t)^2/2,&1/2\le t\le1.
 \end{cases}
\end{equation}
Here $A$ is the primitive of the piecewise linear weight, distinct from
the sine integral $A_x$ of \sect{sec:transfer}. For each endpoint
$y\in\partial E$ with $0<d(x,y)<2L(h)h$,
follow the shorter arc from $x$ through $y$. Set $\epsilon_y=1$ if
we leave $E$ at $y$ and $\epsilon_y=-1$ if we enter $E$. Then
\begin{equation}\label{eq:endformula}
      Z_h(E;x)=
        \sum_{\substack{y\in\partial E\\0<d(x,y)<2L(h)h}}
                \epsilon_y A\big(d(x,y)/h\big).
\end{equation}
Indeed, in the variable $v=u/h$ the primitive starting at $2\ell$ of
$W(v)/(\ell+1)$ is \eqref{eq:endprimitive} on $[2\ell,2\ell+2]$.
The two triangles have opposite signed areas, so the primitive
vanishes at both ends. The integral on each traversed piece of $E$
is its exit value minus its entrance value. The starting and final
positions contribute zero even when they are endpoints.

For a fixed $x$ the supremum \eqref{eq:height} is a finite calculation.
Put $s=1/h$ in $[d_{j-1}^{-2},d_j^{-2}]$. Cut this interval at the
multiples of $8$ and at every $s$ for which $s\,d(x,y)$ is an integer
or a half-integer for an endpoint $y$ of either layer at positive
distance from $x$. On each resulting open interval $L(h)=\lfloor s/8\rfloor$
is constant, and \eqref{eq:endformula} makes the signed sum a
polynomial of degree at most two in $s$. Evaluate its absolute value
at interior stationary points of nonconstant pieces and at both
one-sided limits. Include the actual values at every subdivision point
and both ends of the scale range. The largest of these values, multiplied
by $2^{-j}$, is $H_j$. Keeping the actual values matters where
$\lfloor s/8\rfloor$ changes.

\begin{example}\label{ex:jump}
To see the change at an endpoint of the scale range, take
\[
    E_1=[1/2,1/2+1/64],\qquad
    E_2=[1022/4096,1023/4096],\qquad x=0 .
\]
Here $d_1=1/64$, $d_2=d_1^2$, and both mass bounds in
\eqref{eq:spacing} hold. At $s=d_1^{-2}=4096$, the right-hand
traversal ends at $1024/4096$. The arc $E_2$ fills the first cell
of the last pair, with $\ell=511$. The left-hand traversal misses
$E_2$, and both miss $E_1$. Thus the signed value at this scale is
\[
       2^{-1}\big(Z_{1/s}(E_1;0)+\tfrac12 Z_{1/s}(E_2;0)\big)
         =\tfrac14\,\frac{1/4}{512}=\frac1{8192}.
\]
As $s\uparrow4096$ from below, $L(1/s)=511$ eventually and the
right-hand traversal ends at $1022/s$. Its intersection with $E_2$
has length tending to zero. The left limit of the signed value is
therefore zero.
\end{example}

\begin{prop}\label{prop:quadratic}
Fix $j\in\N$ and an admissible sequence $\cE$. Suppose that the
endpoints of $E_j$ and $E_{j+1}$ and those of the scale range in
\eqref{eq:height} are rational. For every $b\in\Q$, $b>0$,
\[
                  V_{j,b}=\{x\in\T:H_j(\cE;x)>b\}
\]
is a finite union of open arcs, possibly empty or the whole circle.
The representatives in $[0,1)$ of its boundary points have algebraic
degree at most two over $\Q$. The set is determined by finitely many
rational operations, real square roots and comparisons.
\end{prop}

\begin{proof}
Openness follows because for each fixed $h$ the integrals
\eqref{eq:arc-B} against a translated continuous triangular weight
vary continuously with $x$. A strict inequality for the supremum is
witnessed by some allowed $h$. We show that existence of such an $h$
reduces to signs of finitely many polynomials in $x$ of degree at most
two.

Use $0\le x<1$, $s=1/h$ and periodically lift the two layers. Only
copies meeting $[-1,2]$ are needed because the traversals lie between
$x-1/4$ and $x+1/4$. The two directed coordinates of an endpoint $y$
are $sy-sx$ and $sx-sy$. Compare these with integers and half-integers
in the bounded traversal range, and compare $s$ with its bounds and
multiples of $8$. Keep the three cases $<$, $=$ and $>$ separately.
The comparisons determine all active endpoints, signs and polynomial
pieces in \eqref{eq:endformula}. They are rational affine conditions
in the two coordinates $(s,sx)$. On each piece the signed expression
in \eqref{eq:height}, now including $2^{-j}$, has the form
\begin{equation}\label{eq:piece-quadratic}
          a(x)s^2+b_1(x)s+c,\qquad
          a,b_1\in\Q[x],\quad \deg a\le2,\quad\deg b_1\le1,\quad c\in\Q,
\end{equation}
allowing zero polynomials. Indeed, on a fixed piece the variable $t$
in \eqref{eq:endprimitive} is of the form $\pm s(y-x)+d$ for an
integer $d$, and the denominator is constant. Squaring this affine
expression in $s$ gives precisely the degree bounds in
\eqref{eq:piece-quadratic}.

For a fixed $x$ each condition compares $\lambda(x)s$ with $d$ for rational
affine $\lambda$ and rational $d$. Split according to the sign of $\lambda(x)$.
If it vanishes, compare zero with $d$. The other comparisons determine
an interval, a singleton or the empty set on the $s$ axis. Nonemptiness
and endpoint inclusion follow by comparing numbers $d/\lambda(x)$, using the
known signs of the denominators. On a nonempty piece, an endpoint or
one-sided endpoint limit of \eqref{eq:piece-quadratic} has absolute
value greater than $b$ precisely when
\[
   |d^2 a(x)+d\lambda(x)b_1(x)+c \lambda(x)^2|>b \lambda(x)^2 .
\]
On a nondegenerate interval a strict inequality for an excluded endpoint
limit gives a strict inequality at an interior point by continuity.
For $a(x)\ne0$ the only other candidate is $s=-b_1(x)/(2a(x))$.
Comparison with $d/\lambda(x)$ uses the identity
\[
       -\frac{b_1(x)}{2a(x)}-\frac d{\lambda(x)}
       =\frac{-b_1(x)\lambda(x)-2da(x)}{2a(x)\lambda(x)}.
\]
Use the two denominator signs separately. At an allowed stationary
point the test is $|4ca(x)-b_1(x)^2|>4b|a(x)|$.
When $a(x)=0$ the endpoint tests suffice.

Thus all decisions use signs of polynomials of degree at most two.
Discard identically zero polynomials after recording their zero signs,
order all remaining roots in $[0,1]$, and check the roots as well as
one point in each intervening interval. The quadratic formula suffices,
and comparisons of real radicals can also be made by squaring after
fixing signs. Identifying $0$ and $1$ and using openness proves the
claim.
\end{proof}

For the dyadic choice in Theorem~\ref{thm:geom}, $d_j$ and $d_{j-1}$
are rational, and we obtain $D=\bigcup_{l\ge1}\limsup_j V_{j,1/l}$.
Each finite computation uses the specified arcs and the scale range.

\subsection{Cancellation between consecutive layers}

\begin{prop}\label{prop:omit}
There is an admissible sequence $\cE$ with equal component lengths in
each layer and dyadic endpoints such that $H_j(\cE;x)\to0$ for every
$x\in\T$, whereas
\[
       \limsup_{j\to\infty}2^{-j}
          \sup_{d_j^2\le h\le d_{j-1}^2}|Z_h(E_j;0)|=\infty .
\]
\end{prop}
\begin{proof}
For each odd $j$ we construct smooth functions $p_j,p_{j+1}$ so that
$S_np_j(0)$ is large for some $n$, whereas $p_j+p_{j+1}/2$ is constant.
We then choose the sets $E_i$ in \eqref{eq:G} so that
$\|S_m(\ind_{E_i}-p_i)\|_\infty$ is bounded uniformly in $i$ and $m$.

Suppose $j$ is odd and the preceding layers have been chosen. Fix
\[
    0<\alpha<\frac1{100}\min\{d_{j-2}^2,d_{j-1}^2\}.
\]
By \eqref{eq:lebesgue-constant} choose $n\in\N$ such that
$2n+1\ge d_{j-1}^{-2}$ and $(\alpha/2)\|D_n\|_1>2j2^j$.
For $M\in\N$ put $R=(\alpha/2)\Phi_M*\sgn D_n$.
We have $\|R\|_\infty\le\alpha/2$. At this fixed $n$ each of the
finitely many multipliers $\wh\Phi_M(k)$ for $|k|\le n$ tends to one.
Thus $S_n R(0)\to(\alpha/2)\|D_n\|_1$ by evenness, and we may fix
$M$ so that $S_nR(0)>j2^j$. Define
\[
           p_j=\alpha+R,\qquad p_{j+1}=2(\alpha-R).
\]
Both ranges lie in $[\alpha/2,3\alpha]\subset(0,1/16]$.
Apply Proposition~\ref{prop:replace} and Lemma~\ref{lem:equal} to each,
with mass errors less than $\alpha/10$ at each application.
Choose $E_j$ first with $d_j\le d_{j-1}^2$, then $E_{j+1}$ with
$d_{j+1}\le d_j^2$. The mass bounds use $d_{j-2}^2$ and $d_{j-1}^2$,
both known before the pair was started. This gives an admissible
sequence with $\sup_{i,m}\|S_m(\ind_{E_i}-p_i)\|_\infty\le C$.

Since $p_j+p_{j+1}/2=2\alpha$ on each pair,
$\sum_i2^{-i}p_i$ is constant. Lemma~\ref{lem:exchange} gives convergence
of $S_mG$ everywhere. By \eqref{eq:two-limsup} and
\eqref{eq:transconv}, $H_j(\cE;x)\to0$ at every point.
But $S_n\ind_{E_j}(0)\ge j2^j-C$ for the order chosen in an odd layer.
Use \eqref{eq:transfinite} for $g=\ind_{E_j}$ at $0$, taking its
one-sided average there. The supremum in that estimate only involves
$h\le(2n+1)^{-1}\le d_{j-1}^2$. The part $h\le d_j^2$ is bounded by
an absolute constant by \eqref{eq:early}. In particular, even though
$d_j$ was chosen after $n$, we have
\[
 \begin{aligned}
 j2^j-C&\le C+C\sup_{0<h\le(2n+1)^{-1}}|Z_h(E_j;0)|\\
       &\le C'+C\sup_{d_j^2\le h\le d_{j-1}^2}|Z_h(E_j;0)|.
 \end{aligned}
\]
Consequently, for all
sufficiently large odd $j$,
\[
       2^{-j}\sup_{d_j^2\le h\le d_{j-1}^2}|Z_h(E_j;0)|
                                  \ge c j-C'2^{-j}.
\]
This proves the assertion.
\end{proof}

Proposition~\ref{prop:omit} compares two readings of the \emph{same}
sequence. The question whether a different representation can use a
single layer at a time is separate.

\part{Ul'yanov's question and local restrictions on divergence}\label{part:local}

Let $E$ be a null $G_\delta$ set. If the partial sums are unbounded
on $E$, can they converge at every point of $\T\setminus E$?
For bounded functions, density of $E$ in an arc already rules this
out (\sect{sec:local}). In \sect{sec:topology} we construct a nowhere
dense $E$ that is dense in a closed set of uniform lower density and
show that no continuous function has divergence set $E$.
In \sect{sec:finitep}, for every null $G_\delta$ set $E$ we obtain
$D(f)=\UD(f)=E$ with a single $f\in\bigcap_{1\le p<\infty}L^p_{\R}$.

\section{Dense unboundedness forces bounded divergence}\label{sec:local}

We prove the obstruction in Theorem~\ref{thm:U} quantitatively, together
with the assertion about exact values of $\Lambda_f$ in
Theorem~\ref{thm:local}. Both follow from an estimate for two exponentials
on a short arc. For $f\in L^1(\T;\C)$ and $x\in\T$ define the oscillation by
\[
       \osc_f(x)=\inf_{N\in\N_0}\sup_{a,b\ge N}|S_af(x)-S_bf(x)|,
\]
where $a,b$ range over integers.

\begin{thm}\label{thm:obstruction}
There is an absolute $B>1$ with the following property. Let
$f\in L^\infty(\T;\C)$ and suppose $\UD(f)$ is dense in a nonempty open
arc $J$. For each $A>\|f\|_\infty$ and every nonempty open subarc
$J'\subseteq J$ there exist a nonempty perfect set $P\subset J'$ and
$N_0\in\N$ such that, for all $x\in P$,
\begin{equation}\label{eq:obstruction}
  A\le\limsup_n|S_nf(x)|\le\sup_{n\ge N_0}|S_nf(x)|\le BA,\qquad
  \osc_f(x)\ge A-\|f\|_\infty .
\end{equation}
In particular $P\subseteq D(f)\setminus\UD(f)$.
\end{thm}

To explain the construction, fix $s\in\N_0$ and $b>0$.
Suppose that $\{x\in I:\sup_{n\ge s}|S_nf(x)|\le b\}$ has length
$|I|/2$ in a short arc $I$. On a subset of its complement in $I$ of
length at least $3|I|/8$, we will bound the same supremum by
$C_0(b+\|f\|_\infty)$. Repetition gives a perfect set on which one
tail satisfies the larger bound and every tail exceeds the lower
threshold. For continuous functions, varying the fraction of the
arc lets us prescribe arbitrarily close lower and upper thresholds for
$|S_nf-f|$.

\subsection{Bounding a sum of two exponentials on an arc}

\begin{lem}\label{lem:twofreq}
Let $I$ be a real interval of length $h>0$, $E\subset I$ measurable,
$n\in\N_0$ and $a,b\in\C$. Put
\[
             Q(x)=a e((n+1)x)+b e(-nx)\qquad(x\in\R).
\]
For $0<\gamma\le1$ and $|E|\ge\gamma h$ we have
\begin{equation}\label{eq:twobound}
 \sup_I|Q|\le C_\gamma\sup_E|Q|,\qquad
 |a|\min\{1,(2n+1)h\}\le C_\gamma\sup_E|Q|.
\end{equation}
If $0<\eta<1/4$ and $|I\setminus E|\le\eta h$, then
\begin{equation}\label{eq:almostfull}
                   \sup_I|Q|\le(1+C\eta)\sup_E|Q|.
\end{equation}
\end{lem}
\begin{proof}
Multiplication by $e(nx)$ reduces the problem to $|a e(lx)+b|$ with
$l=2n+1$. Fix $y\in E$ and set $\delta=\gamma/100$. The set of $x\in I$
with $\dist(l(x-y),\Z)<\delta\min\{1,lh\}$ has length at most
\[
        (lh+2)\frac{2\delta\min\{1,lh\}}{l}\le6\delta h.
\]
Indeed, the interval $l(I-y)$ can meet at most $lh+2$ of these
neighborhoods of integers. There is therefore a $z\in E$ with
\[
       |e(lz)-e(ly)|\ge4\delta\min\{1,lh\}.
\]
Subtracting $ae(ly)+b$ from $ae(lz)+b$ gives the bound for $|a|$ in
\eqref{eq:twobound}. For $x\in I$, use
$|e(lx)-e(ly)|\le2\pi\min\{1,lh\}$ to obtain the first bound.

When $|I\setminus E|\le\eta h$ we may use $\gamma=1/2$ in
\eqref{eq:twobound}. If $lh<1$, each $x\in I$ is within $\eta h$
of the closure of $E$. Comparing at a nearest point gives a loss
at most $2\pi\eta lh|a|\le C\eta\sup_E|Q|$.
If $lh\ge1$, take $\lfloor lh\rfloor$ whole periods of $e(lx)$ in $I$
with disjoint interiors. Their total length is at least $h/2$, so one
period has proportion at least $1-2\eta$ in $E$. On that period
$lx\bmod1$ traverses $\T$ once at constant speed. Thus the phases
coming from $E$ miss a set of length at most $2\eta$ on $\T$.
Every phase is within distance $2\eta$ of their closure, since
otherwise the missing set would contain an arc of length $4\eta$.
Now the loss is at most $4\pi\eta|a|\le C\eta\sup_E|Q|$. Adding
$\sup_E|Q|$ proves \eqref{eq:almostfull}.
\end{proof}

\begin{lem}\label{lem:localapprox}
Let $I$ be an arc of length $0<h\le1/16$ and
$g\in L^\infty(\T;\C)$. For $0<\delta\le1$ there is a measurable
$T\subseteq I$ with $m(I\setminus T)\le\delta h$ and there are
$\alpha_n,\beta_n\in\C$, $n\in\N_0$, such that
\begin{equation}\label{eq:approx-two}
 \sup_{x\in T}\sup_{n\ge0}
    |S_ng(x)-\alpha_ne((n+1)x)-\beta_ne(-nx)|
                      \le C\delta^{-1/2}\|g\|_\infty.
\end{equation}
\end{lem}
\begin{proof}
Let $y$ be the center of $I$, and $4I$ the concentric arc of length $4h$.
Write $u=g\ind_{4I}$, $v=g-u$. For $Q_n(x)=\alpha_ne((n+1)x)+\beta_ne(-nx)$
we will use
\[
 \sup_n|S_ng(x)-Q_n(x)|
   \le\sup_n|S_nu(x)|+\sup_n|S_nv(x)-Q_n(x)|.
\]
The first term has squared $L^2$ norm at most
$C\|u\|_2^2\le4Ch\|g\|_\infty^2$ by \eqref{eq:CH}.
Chebyshev's inequality bounds it by $C'\delta^{-1/2}\|g\|_\infty$
on a set $T$ as required. For $g=0$ almost everywhere we take $T=I$.

To estimate $\sup_n|S_nv(x)-Q_n(x)|$ on $I$, use the exponential
form of \eqref{eq:dirichlet} and replace $x$ by the center $y$ in the
denominator alone. This determines the coefficients of $Q_n$:
\[
 \alpha_n=\int_{\T\setminus4I}\frac{g(t)e(-(n+1)t)}{e(y-t)-1}\,\dm(t),
 \qquad
 \beta_n=-\int_{\T\setminus4I}\frac{g(t)e(nt)}{e(y-t)-1}\,\dm(t).
\]
For $x\in I$ and $t\notin4I$ we have $s=d(y,t)\ge2h$ and
$d(x,t)\ge s-h/2\ge3s/4$. Thus
\[
 \left|\frac1{e(x-t)-1}-\frac1{e(y-t)-1}\right|
  =\frac{|e(y)-e(x)|}{|e(x-t)-1|\,|e(y-t)-1|}
  \le C h/s^2 .
\]
The two exponentials in the numerator have modulus one. Consequently
\[
 \sup_{x\in I,\ n\ge0}|S_nv(x)-Q_n(x)|
       \le C\|g\|_\infty h\int_{2h}^{1/2}s^{-2}\,\dd s
       \le C'\|g\|_\infty .
\]
Adding $C'\|g\|_\infty$ to the bound for $\sup_n|S_nu|$ on $T$ gives
\eqref{eq:approx-two} on the same set for all orders.
\end{proof}

\subsection{Passing from one part of an arc to the other}
For any sequence of continuous functions $a_n:\T\to[0,\infty)$ put
\begin{equation}\label{eq:Fs}
 F_s(b)=\{x:\sup_{n\ge s} a_n(x)\le b\}
           \qquad(s\in\N_0,\ b>0).
\end{equation}
Each set is closed as an intersection of closed sets.
For fixed $b$ the sets increase with $s$. We record three consequences
of Lemmas~\ref{lem:twofreq} and \ref{lem:localapprox}.

\begin{lem}\label{lem:transfer-local}
Let $I$ be an arc of length $h\in(0,1/16]$.
\begin{enumerate}
\item For $f\in L^\infty(\T;\C)$ put $a_n=|S_nf|$.
There is an absolute $C_0\ge2$ such that whenever $s\in\N_0$, $b>0$
and $m(I\cap F_s(b))=h/2$,
\begin{equation}\label{eq:half-bdd}
 m\{x\in I\setminus F_s(b):\sup_{n\ge s}a_n(x)
                       \le C_0(b+\|f\|_\infty)\}\ge3h/8 .
\end{equation}
\item For $f\in\CC$ put $a_n=|S_nf-f|$. For every $0<b<c$ there
are $\theta\in(0,1)$ and $s_*\in\N_0$ independent of $I$ such that
for $s\ge s_*$,
\begin{equation}\label{eq:theta}
 \begin{aligned}
 m(I\cap F_s(b))=\theta h\quad\Longrightarrow\quad
 m\{x\in I\setminus F_s(b):\sup_{n\ge s}a_n(x)<c\}>0.
 \end{aligned}
\end{equation}
\item Continue to use $f\in\CC$ and $a_n=|S_nf-f|$. For every
$c>0$ and $0<\kappa\le1$ there exist $0<b<c$ and $s_*\in\N_0$,
independent of $I$ and $P$, such that for $s\ge s_*$ and every
measurable $P\subseteq\T$ with
$m(I\cap P)\ge\kappa h$,
\begin{equation}\label{eq:theta-relative}
 \begin{aligned}
  m(I\cap P\cap F_s(b))&=\tfrac12m(I\cap P)\\
   &\Longrightarrow\
     m\{x\in (I\cap P)\setminus F_s(b):\sup_{n\ge s}a_n(x)<c\}>0 .
 \end{aligned}
\end{equation}
\end{enumerate}
\end{lem}
\begin{proof}
For (i), take $\delta=1/8$ and $g=f$ in Lemma~\ref{lem:localapprox}.
The set $E=T\cap F_s(b)$ has length at least $3h/8$.
For $n\ge s$, let $Q_n$ be the sum of two exponentials in
\eqref{eq:approx-two}. On $E$ we have
\[
 |Q_n(x)|\le |S_nf(x)|+|Q_n(x)-S_nf(x)|
 \le b+C\|f\|_\infty .
\]
By \eqref{eq:twobound} with $\gamma=1/4$ and another use of
\eqref{eq:approx-two},
\[
       \sup_{x\in T}\sup_{n\ge s}|S_nf(x)|
                   \le C_0(b+\|f\|_\infty).
\]
Since $m(T\setminus F_s(b))\ge3h/8$, this is \eqref{eq:half-bdd}.

For both (ii) and (iii), let $\epsilon>0$ and choose a trigonometric
polynomial $P_0$ with $\|f-P_0\|_\infty\le\epsilon$. For
$s_*\ge\deg P_0$ and $n\ge s_*$ we have $a_n=|S_ng-g|$ with
$g=f-P_0$. For each $0<\delta\le1$, Lemma~\ref{lem:localapprox} applied to $g$
gives one set $T\subseteq I$ with $m(I\setminus T)\le\delta h$ and
two-frequency sums $Q_n$ such that, for every $x\in T$ and $n\ge s_*$,
\begin{equation}\label{eq:anQ}
       \bigl|a_n(x)-|Q_n(x)|\bigr|\le C_1\delta^{-1/2}\epsilon=:\xi .
\end{equation}
In each case we first fix $\delta$, then choose $\epsilon$ and hence
$P_0$ and $s_*$ independently of $I$.

In (ii) choose $\eta\in(0,1/4)$ so that $(1+C\eta)b<c$ with $C$
from \eqref{eq:almostfull}. Set $\theta=1-\eta/2$, $\delta=\eta/4$
and then choose $\epsilon$ so that
$(1+C\eta)(b+\xi)+\xi<c$. If $m(I\cap F_s(b))=\theta h$, then
$E=T\cap F_s(b)$ misses at most $3\eta h/4$ of $I$. For $n\ge s$
apply \eqref{eq:almostfull} on $E$ to get
\[
           \sup_{x\in T}a_n(x)\le(1+C\eta)(b+\xi)+\xi<c .
\]
The right side is independent of $n$ and
$m(T\setminus F_s(b))\ge\eta h/4$. This proves \eqref{eq:theta}.

In (iii) set $\delta=\kappa/8$ and use \eqref{eq:twobound} with
$\gamma=\kappa/4$. First choose $b\in(0,c)$ with $C_\gamma b<c/2$,
then $\epsilon$ so small that $C_\gamma(b+\xi)+\xi<c$.
Under the hypothesis of \eqref{eq:theta-relative}, the sets
$T\cap P\cap F_s(b)$ and $(T\cap P)\setminus F_s(b)$ both have
measure at least $3\kappa h/8$. From the bound on $Q_n$ on the former
we obtain $\sup_T a_n\le C_\gamma(b+\xi)+\xi$ for every $n\ge s$.
This supplies the required strict upper bound on the latter set.
\end{proof}

\subsection{Choosing a prescribed proportion}
We isolate the elementary step that will also be used for closed subsets
of the circle and in the interval construction of \sect{sec:tree}.

\begin{lem}\label{lem:proportion}
Let $P\subseteq\T$ be nonempty and closed and satisfy
\eqref{eq:lower}. Let $F\subseteq P$ be relatively closed and let
$y\in F$ be a Lebesgue density point of $F$ in the circle. Suppose that
$y$ lies in the closure of $P\setminus F$.
For every $0<\theta<1$ there are arbitrarily small balls $I=B(z,r)$
with $z\in P$, contained in any prescribed neighborhood of $y$, such
that
\[
                     m(I\cap F)=\theta m(I\cap P).
\]
\end{lem}
\begin{proof}
Choose $0<\delta<1/4$ so that $(1-\delta)/(1+\delta)>\theta$.
Choose $R>0$ arbitrarily small with $2R<r_0$ and
$m(B(y,R)\cap F)>2R(1-\delta)$. Take $z\in P\setminus F$ at distance
less than $\delta R$ from $y$. The ball $B(z,(1+\delta)R)$ contains
$B(y,R)$, so
\[
 \frac{m(B(z,(1+\delta)R)\cap F)}{m(B(z,(1+\delta)R)\cap P)}
 \ge\frac{m(B(y,R)\cap F)}{2(1+\delta)R}
 >\frac{1-\delta}{1+\delta}>\theta.
\]
For $0<r<d(z,F)$ the same ratio with radius $r$ is zero. The denominator is positive by \eqref{eq:lower}, and both
measures are continuous in $r$ because the measure of the symmetric
difference of two concentric balls tends to zero as their radii approach
each other. The intermediate value theorem gives a radius
$r\le(1+\delta)R$. The whole ball lies in $B(y,2R)$.
\end{proof}

\subsection{Constructing the perfect sets}
The next lemma handles two choices of thresholds. In one case the lower
and upper thresholds stay fixed. In the other they approach the same
number from either side.

\begin{lem}\label{lem:perfect}
Let $a_n:\T\to[0,\infty)$ be continuous for $n\in\N_0$, and use
\eqref{eq:Fs}. Fix a nonempty open arc $J$. For each $j\in\N$ let
$0<b_j<c_j$ with $c_{j+1}\le c_j$. Assume the following conditions hold for each $j\in\N$.
\begin{enumerate}
\item $\bigcup_{s\ge0}F_s(b_j)$ has full measure in $J$, and no
$F_s(b_j)$ contains a nonempty open subarc of $J$,
\item for some $\theta_j\in(0,1)$ and $s_j\in\N_0$, implication
\eqref{eq:theta} holds with $b_j,c_j,\theta_j$ for all $s\ge s_j$
and arcs $I\subset J$ of length at most $1/16$.
\end{enumerate}
Then each nonempty open subarc $J'\subseteq J$ contains a nonempty
perfect set $P$ such that every $x\in P$ has a strictly increasing
sequence $N_j\in\N$ with
\begin{equation}\label{eq:branch-thresholds}
            b_j<\sup_{n\ge N_j}a_n(x)\le c_j\qquad(j\in\N).
\end{equation}
The first index $N_1$ can be taken common to $P$.
\end{lem}
\begin{proof}
In each parent arc we choose two open child arcs with disjoint closures. At the
$j$th step the subarcs will avoid $F_{N_j}(b_j)$, while keeping a
positive measure of points satisfying the upper bounds strictly.
For each fixed $n$, continuity of $a_n$ will give the nonstrict
upper bound at the limit point of a branch.

Start with $V=J'$ and no constraints. At a general step let $V$ be a
parent open arc, with indices $N_i$ already chosen for $1\le i<j$
on its branch. Our induction hypothesis is
\[
 m(V\cap A)>0,\qquad A=\bigcap_{1\le i<j}\{x:\sup_{n\ge N_i}a_n(x)<c_i\}.
\]
The set $A$ is Borel, since a strict inequality on a countable supremum
can be written as a union of closed bounds with rational thresholds
strictly below the given value. Choose $N_j\ge\max\{s_j,j\}$ strictly
larger than the previous indices and so large that
\[
                 m(V\cap A\cap F_{N_j}(b_j))>0 .
\]
This is possible by (i) and monotonicity in the starting index.
We need room to leave $F_{N_j}(b_j)$ without losing the earlier
upper bounds. The set $A$ itself need not contain an open arc. We
therefore impose the old bounds only up to $N_j-1$ on a neighborhood
and use the new bound $c_j$ for all later orders. The finitely many inequalities
\[
             a_n<c_i\qquad(1\le i<j,\ N_i\le n<N_j)
\]
hold on an open set containing $A$. A countable cover by arcs whose
closures stay in that open set and in $V$ gives an open arc $V'$ with
these properties and $m(V'\cap F_{N_j}(b_j))>0$.

Choose a density point $y$ in $V'\cap F_{N_j}(b_j)$.
By (i) it is approached by points outside $F_{N_j}(b_j)$.
Lemma~\ref{lem:proportion} with ambient set $\T$ gives an arc
$I\subset V'$ of length at most $1/16$ with the required fraction
$\theta_j$. By (ii) the set
\[
           (I\setminus F_{N_j}(b_j))
                 \cap\{x:\sup_{n\ge N_j}a_n(x)<c_j\}
\]
has positive measure. Every point of this set also belongs to $A$
because $a_n<c_i$ for $N_i\le n<N_j$ throughout $V'$ and $c_j\le c_i$
for $i<j$. In fact, for each $i<j$ and every such $x$,
\[
 \sup_{n\ge N_i}a_n(x)
 =\max\left\{\max_{N_i\le n<N_j}a_n(x),\,\sup_{n\ge N_j}a_n(x)\right\}<c_i .
\]
Take two distinct density points of this set in
$\intr I\setminus F_{N_j}(b_j)$. Around them choose open child arcs
of length less than $2^{-j}$ whose closures are disjoint and contained
in $\intr I\setminus F_{N_j}(b_j)$. Each child retains positive
measure for all $j$ constraints.

Intersect the decreasing finite unions of child closures. The result
$P$ is compact and nonempty. Each infinite branch gives one point
because diameters tend to zero, and changing to the other child at an
arbitrarily late generation gives a distinct point arbitrarily close.
Thus $P$ is perfect. Each branch point $x$ avoids $F_{N_j}(b_j)$.
For fixed $j$ and fixed $n\ge N_j$, choose points satisfying the
strict constraints in successively deeper arcs of its branch. They
tend to $x$, so continuity gives $a_n(x)\le c_j$. Taking the supremum
over $n$ proves \eqref{eq:branch-thresholds}. The first split used only
one $N_1$, as claimed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:obstruction}]
Take $a_n=|S_nf|$, $b_j=A$ and $c_j=BA$ for all $j$, with $B=3C_0$
from Lemma~\ref{lem:transfer-local}(i). As $f\in L^2$, \eqref{eq:CH}
and $A>\|f\|_\infty$ give full measure to $\bigcup_s F_s(A)$.
Every $F_s(A)$ misses $\UD(f)$, so the density hypothesis gives empty
interior in $J$. By \eqref{eq:half-bdd} with $\theta_j=1/2$, the upper
bound on a positive part of the complement is at most
$C_0(A+\|f\|_\infty)<BA$. Lemma~\ref{lem:perfect} applies.
Its common first index provides $N_0$ in \eqref{eq:obstruction}, and
$N_j\to\infty$ along every branch gives the limsup lower bound.

For $x\in P$ and fixed integers $a\ge N\ge0$, average the differences
$S_af(x)-S_bf(x)$ over $N\le b<M$. The triangle inequality gives
\[
 \sup_{b\ge N}|S_af(x)-S_bf(x)|
    \ge |S_af(x)|-
       \left|\frac1{M-N}\sum_{b=N}^{M-1}S_bf(x)\right|.
\]
We need a bound for this average even at points where the Fej\'er
means may fail to converge. Since $\Phi_M$ is nonnegative of integral
one, \eqref{eq:fejer} gives
\[
 \left|\frac1{M-N}\sum_{b=N}^{M-1}S_bf(x)\right|
 \le \frac{M}{M-N}\|f\|_\infty
      +\frac1{M-N}\sum_{b=0}^{N-1}|S_bf(x)|.
\]
For fixed $N$ the second term tends to zero. Letting $M\to\infty$
and then taking the supremum over $a\ge N$ gives
\[
 \sup_{a,b\ge N}|S_af(x)-S_bf(x)|
 \ge \sup_{a\ge N}|S_af(x)|-\|f\|_\infty\ge A-\|f\|_\infty .
\]
The infimum over $N$ gives the claimed lower bound for $\osc_f(x)$.
All terms before $N_0$ are finite, so $x$ is a point of bounded
divergence. This proves Theorem~\ref{thm:U}(ii) as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}(ii)]
For $a_n=|S_nf-f|$ and the given $\alpha>0$, put
\[
            b_j=(1-2^{-j})\alpha,\qquad c_j=(1+2^{-j})\alpha .
\]
By \eqref{eq:CH}, $a_n\to0$ almost everywhere. Since $b_j<\alpha$,
every $F_s(b_j)$ misses the dense subset $\{\Lambda_f\ge\alpha\}$
of $J$. Lemma~\ref{lem:transfer-local}(ii) supplies the fractions
$\theta_j$ and the starting indices $s_j$.
Applying Lemma~\ref{lem:perfect} in each subarc yields a perfect set
on which the tail suprema in \eqref{eq:branch-thresholds} tend to
$\alpha$. They tend to $\Lambda_f(x)$ since $N_j\to\infty$, proving
the assertion.
\end{proof}

In particular, if $\UD(f)$ is dense in $J$ for continuous $f$, every
open subarc has a perfect set of bounded divergence for each prescribed
finite $\alpha>0$. The perfect sets for distinct $\alpha$ are disjoint.
For bounded $f$, Theorem~\ref{thm:obstruction} alone implies that an
identity $D(f)=\UD(f)$ forces this set to be nowhere dense. Otherwise
an open arc in its closure would contain points of bounded divergence.

\section{Closed sets of uniform lower density}\label{sec:topology}

Fix $f\in\CC$ and a nonempty closed $P\subseteq\T$ of uniform lower
density as in \eqref{eq:lower}. Set $a_n=|S_nf-f|$ for $n\in\N_0$.
The convergence set relative to $P$ is
\[
        C_P=\{x\in P:a_n(x)\to0\}=P\setminus D(f)
\]
by Fej\'er averaging. It has full length in $P$ by \eqref{eq:CH}.
We prove Theorem~\ref{thm:local}(i) locally by excluding any nonempty
relatively open $W\subseteq P$ for which $D(f)\cap W$ is a dense
$G_\delta$ in $W$. If such a $W$ existed, $C_P\cap W$ would be a countable union of
closed nowhere dense subsets of $P$. We will construct a point of
$C_P\cap W$ outside every set in this union.

\subsection{An application of the Baire category theorem}
We will use the following observation twice, here and for the tree in
\sect{sec:tree}. The support of a finite positive Borel measure on $\T$
is the closed set of points every open neighborhood of which has positive
measure. Its complement has measure zero for this measure, by the
countable base of the circle.

\begin{lem}\label{lem:baire}
Let $\nu$ be a nonzero finite positive Borel measure on $\T$. Suppose
its support $S$ is contained in $\bigcup_{s\ge1}F_s$, where
$F_1\subseteq F_2\subseteq\cdots$ are closed subsets of $\T$.
There are an open set $O\subseteq\T$ and $s_0\in\N$ for which
\[
          \nu(O)>0,\qquad \nu(O\setminus F_s)=0\quad(s\ge s_0).
\]
\end{lem}
\begin{proof}
The nonempty compact space $S$ is covered by the relatively closed
sets $S\cap F_s$. By Baire's theorem one of them has relative interior.
Choose $O$ open in $\T$ with $\varnothing\ne O\cap S\subseteq F_{s_0}$.
The definition of support gives $\nu(O)>0$, and $O\setminus F_s$ misses
$S$ for all $s\ge s_0$.
\end{proof}

\subsection{Avoiding a closed set of convergence points}
Recall that $F_s(b)=\{x:\sup_{n\ge s}|S_nf(x)-f(x)|\le b\}$
for $s\in\N_0$ and $b>0$. For a finite list $N_i\in\N_0$, $c_i>0$, $1\le i\le l$, write
\begin{equation}\label{eq:constraints}
            A=P\cap\bigcap_{i=1}^l\{x:\sup_{n\ge N_i}a_n(x)<c_i\}.
\end{equation}
For the empty list take $A=P$. These are Borel sets as in the proof of
Lemma~\ref{lem:perfect}.

\begin{lem}\label{lem:avoid}
Let $V\subseteq P$ be relatively open with $m(V\cap A)>0$.
If $F\subseteq C_P$ is closed and nowhere dense in $P$, then
\[
                          m((V\cap A)\setminus F)>0.
\]
\end{lem}
\begin{proof}
Suppose, to the contrary, that the measure
$\nu=\ind_{V\cap A}\,m$ is concentrated on $F$. The support is then
contained in $F$ because $F$ is closed in $\T$. Choose $c>0$
strictly smaller than all $c_i$, taking $c=1$ for the empty list.
Use Lemma~\ref{lem:transfer-local}(iii) with the constant $\kappa$ in
\eqref{eq:lower} to choose $0<b<c$ and $s_*$. Since every point of $F$
is a convergence point, $\bigcup_s F_s(b)$ covers the support of $\nu$.
By Lemma~\ref{lem:baire} there is an open set $O$ such that for all
sufficiently large $s$,
\begin{equation}\label{eq:forced}
       m(O\cap V\cap A)>0,\qquad m((O\cap V\cap A)\setminus F_s(b))=0 .
\end{equation}
Fix such an $s\ge s_*$ larger than every $N_i$. We will find a subset
of $(O\cap V\cap A)\setminus F_s(b)$ of positive length, contradicting
\eqref{eq:forced}.

Choose $y\in O\cap V\cap A\cap F_s(b)$ which is a Lebesgue density
point of that intersection in $\T$. The conditions $a_n<c_i$ with
$N_i\le n<s$ are finitely many strict inequalities between continuous
functions and constants. There is an open neighborhood $W$ of $y$ in
$\T$ such that
\[
       W\cap P\subseteq O\cap V,\qquad
       a_n(x)<c_i\quad(x\in W,\ 1\le i\le l,\ N_i\le n<s).
\]
The set $W\cap P\cap F_s(b)$ has empty interior relative to $P$.
Otherwise it would contain a nonempty relatively open set $V_1$.
For $x\in V_1$ and $1\le i\le l$,
\[
 \sup_{n\ge N_i}a_n(x)
 \le\max\left\{\max_{N_i\le n<s}a_n(x),\,b\right\}<c_i .
\]
Thus \eqref{eq:constraints} gives $V_1\subseteq V\cap A$. Since $F$ is nowhere
dense, $V_1\setminus F$ contains a nonempty relatively open set,
which has positive length by \eqref{eq:lower}. This contradicts
concentration of $\nu$ on $F$.

Thus $y$ is approached by points of $P\setminus F_s(b)$.
Use Lemma~\ref{lem:proportion} with the closed set $P\cap F_s(b)$
and $\theta=1/2$. Choose the resulting ball $I\subset W$ centered
in $P$ of radius at most $\min\{r_0,1/32\}$. Then
\[
         m(I\cap P)\ge\kappa |I|,\qquad
         m(I\cap P\cap F_s(b))=\tfrac12 m(I\cap P).
\]
By \eqref{eq:theta-relative}, a subset of $(I\cap P)\setminus F_s(b)$
of positive length has $\sup_{n\ge s}a_n<c$. On this subset all the
earlier inequalities hold and $c<c_i$ for each $i$. The subset lies
in $(O\cap V\cap A)\setminus F_s(b)$, contradicting \eqref{eq:forced}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}(i)]
Assume there is a nonempty relatively open $W\subseteq P$ such that
$D(f)\cap W$ is a dense relative $G_\delta$ in $W$.
Then $C_P\cap W$ is a countable union of relatively closed sets in
$W$, each with empty interior there. Intersect them with a compact
exhaustion of $W$, for example the sets of points of $P$ at distance
at least $1/l$ from $P\setminus W$, $l\in\N$, taking $P$ itself when
$W=P$. Enumerate the resulting compact subsets as $F_1,F_2,\ldots$.
Each is nowhere dense in $P$ because it is contained in $W$ and has
no interior there. Their union is $C_P\cap W$.

Our aim is to find a point in $C_P\cap W$ outside every $F_j$ by
imposing a further tail bound at each step. Start with $V_0=W$,
$A_0=P$ and $N_0=0$. Suppose
$m(V_{j-1}\cap A_{j-1})>0$, with $V_{j-1}$ relatively open in $P$
and $A_{j-1}$ of the form \eqref{eq:constraints}.
Cover $V_{j-1}\setminus F_j$ by countably many relatively open
balls $B_l$ in $P$ with $\ol{B_l}\subset V_{j-1}\setminus F_j$ and
$\diam B_l<2^{-j}$. Such balls form a cover by relative openness,
and $P$ has a countable base. Lemma~\ref{lem:avoid} gives
\[
 0<m((V_{j-1}\cap A_{j-1})\setminus F_j)
 \le\sum_l m(B_l\cap A_{j-1}).
\]
Take $V_j$ to be a ball contributing a positive summand. Then
\[
 \ol V_j\subset V_{j-1}\setminus F_j,\qquad
       \diam V_j<2^{-j},\qquad m(V_j\cap A_{j-1})>0 .
\]
Since $a_n\to0$ almost
everywhere, some $N_j>N_{j-1}$ gives
\[
       A_j=A_{j-1}\cap\{x:\sup_{n\ge N_j}a_n(x)<2^{-j}\},\qquad
                            m(V_j\cap A_j)>0.
\]
Indeed, as $N$ increases the sets $\{\sup_{n\ge N}a_n<2^{-j}\}$
increase to a set containing every convergence point.

The nested closures have a unique common point $x\in W$ which avoids
all $F_j$. Hence $x\notin C_P$. On the other hand, take
$x_j\in V_j\cap A_j$. Then $x_j\to x$, and for each fixed $i$ and
$n\ge N_i$, $a_n(x_j)<2^{-i}$ when $j\ge i$. Continuity gives
$a_n(x)\le2^{-i}$ for every $n\ge N_i$, so $x\in C_P$. This proves
the local assertion. If $D(f)\cap P$ is a relative $G_\delta$ and its
closure in $P$ has nonempty interior, taking $W$ to be that interior
contradicts the assertion. The case $P=\T$ gives the conclusion for
the whole circle.
\end{proof}

\subsection{A nowhere dense counterexample}
We describe a closed set used again in Sections~\ref{sec:examples}
and~\ref{sec:tree}. Given a closed arc $H$ with $0<|H|\le1/4$, use
a lift to the line. At step $l\in\N$ remove from the center of each
surviving interval an open interval of relative length $2^{-l-2}$.
Let $R_H$ be the intersection of the surviving compact sets. It contains
both endpoints of $H$, is perfect and has empty interior, since at each
step the two closed children have lengths between one quarter and one
half of their parent's length. In particular every neighborhood of
a point of $R_H$ contains a whole component of $H\setminus R_H$.
To see this, take two points of $R_H$ in a smaller interval inside
that neighborhood and use the empty interior between them.

We shall need the two lower bounds
\begin{equation}\label{eq:fat}
 m(R_H)\ge \tfrac34 |H|,\qquad
 m(B(y,r)\cap R_H)\ge \tfrac3{16}r
                \quad(y\in R_H,\ 0<r\le |H|).
\end{equation}
The retained proportion is
$\prod_{l\ge1}(1-2^{-l-2})\ge1-\sum_{l\ge1}2^{-l-2}=3/4$.
In any interval at any finite step the later proportion is at least
as large. Follow the intervals containing $y$ to the first one of
length at most $r$, including $H$ if $r=|H|$. Its length is at least
$r/4$ and apart from possibly endpoints it lies in $B(y,r)$. This
proves the second inequality and hence \eqref{eq:lower} with
$\kappa=3/32$.

Take a countable dense subset $Z$ of $R_H$. For $j\in\N$ choose open
$O_j\supseteq Z$ with $m(O_j)<2^{-j}$ and put
\begin{equation}\label{eq:fat-negative}
                 E=R_H\cap\bigcap_{j\ge1}O_j .
\end{equation}
The set $E$ is a null $G_\delta$ in $\T$ since $R_H$ is closed.
It is nowhere dense in $\T$ and dense in $R_H$. By
Theorem~\ref{thm:local}(i) it cannot be the exact divergence set of
any continuous complex function. Thus even adding nowhere density to
nullity and the $G_{\delta\sigma}$ condition in \eqref{eq:borel} does
not suffice. In \sect{sec:examples} we will map \eqref{eq:fat-negative}
onto a realizable null set by a homeomorphism of the circle.

\section{Convergence off a prescribed set for all finite exponents}
\label{sec:finitep}

We now prove Theorem~\ref{thm:U}(iii). We construct a complex function
$F$ with only nonnegative frequencies. On the prescribed set we force
large increments in the partial sums of each $\Re(\omega F)$,
$\omega\in\U$. Away from it we control both the sums over
complete frequency intervals and the variation inside the intervals.
Small neighborhoods of the exceptional set will give integrability
in all finite powers.

\begin{thm}\label{thm:finitep}
Let $E\subseteq\T$ be a null $G_\delta$, $a\in\N_0$ and $P$ an
analytic polynomial of degree at most $a$. Fix a continuous nondecreasing
$\Psi:[0,\infty)\to[0,\infty)$ with $\Psi(0)=0$, an exponent
$r_*>2$ and a number $\eps>0$. There exists
$F\in\bigcap_{1\le p<\infty}L^p(\T;\C)$ with $\wh F(k)=0$ for $k<0$
and $S_aF=P$ such that, for every $\omega\in\U$,
\begin{equation}\label{eq:allp}
        D(F)=\UD(F)=D(\Re(\omega F))=\UD(\Re(\omega F))=E.
\end{equation}
For every $r>2$ the variation
\[
 \mathcal V_r(x)=V_r((S_nF(x))_{n\ge a};[a,\infty)\cap\Z)
                                    \qquad(x\in\T)
\]
is finite at every $x\notin E$ and belongs to $L^p(\T)$ for all
$1\le p<\infty$. In addition,
\begin{equation}\label{eq:gauge}
 \int_{\T\setminus E}\Psi(\mathcal V_{r_*}/\eps)\,\dm<\eps,\qquad
 \int_{\T\setminus E}\Psi(\mathcal V_r)\,\dm<\infty\quad(r>2).
\end{equation}
\end{thm}

All the variation bounds pass to the real projections by
\eqref{eq:projection}. We give the details of the construction since
pointwise control on the whole complement of $E$ is essential here.

\subsection{Three increments for all real projections}
Erd\H os, Herzog and Piranian \cite[p.~265]{EHP} and Taikov
\cite[Lemma~2]{Tai61} use two modulations to obtain a large real
component. We use three copies. At each point of the prescribed arc,
for each real projection, at least one of the three increments
will have absolute value at least the prescribed height. The key
is the positive absolute constant
\begin{equation}\label{eq:three-phase}
 \kappa_0=\min_{\alpha,\beta\in\U}
  \max\{|\Re\alpha|,|\Re(\alpha\beta)|,|\Re(\ii\alpha\beta^2)|\}>0 .
\end{equation}
Indeed if the first two real parts vanish, then
$\alpha=\pm\ii$, $\beta=\pm1$, and the third has modulus one.
Compactness yields positivity. In particular the same three factors
work after an arbitrary common rotation.

\begin{lem}\label{lem:linear-pulse}
For every $A\ge1$ there exist $C_A\ge1$ and $\delta_A>0$ with the
following property. For every closed arc $I$ of length
$0<l<\delta_A$ and center $y_I$, and every first frequency $q\in\N$,
there is an analytic polynomial $P_I$ with frequencies in
$[q,q+3L)\cap\Z$ for some $L\in\N$. Denote its prefixes by
$z_v(x)=(P_I)_{q,v}(x)$, $q\le v\le q+3L$. For all $x\in I$
and $\omega\in\U$,
\begin{equation}\label{eq:pulse-proj}
    \max_{i=0,1,2}|\Re(\omega(z_{q+(i+1)L}(x)-z_{q+iL}(x)))|\ge A .
\end{equation}
For every $x\in\T$ and $2\le r\le3$, writing
$v_r(I,x)=V_r((z_v(x))_v;[q,q+3L]\cap\Z)$, we have
\begin{align}
   |P_I(e(x))|&\le C_A(1+d(x,y_I)/l)^{-2},\label{eq:pulse-full}\\
   v_r(I,x)^r&\le C_A(1+d(x,y_I)/l)^{1-r}.
                    \label{eq:pulse-var}
\end{align}
\end{lem}
\begin{proof}
Choose once and for all a nonnegative smooth
$\chi:\R\to\R$ supported in $(0,1)$ with integral one.
Set $B=4A/\kappa_0$. Fix $0<\beta<1/8$, let
$L=\lfloor\beta/l\rfloor$ and put $s_j=(B/L)\chi(j/L)$ for
$j\in\Z$. The sequence is supported on $0\le j<L$.
Choose $\delta_A$ so small that $L\ge\beta/(2l)$ and, by convergence
of the Riemann sums,
\[
             3B/4\le\sum_js_j\le2B .
\]
Put $(\omega_0,\omega_1,\omega_2)=(1,1,\ii)$. In three successive
intervals set
\begin{equation}\label{eq:pulse-coeff-p}
 \wh P_I(q+iL+j)=\omega_i s_j e(-(q+iL+j)y_I)
 \qquad(0\le j<L,\ i=0,1,2).
\end{equation}
All other coefficients are zero. At $x$ write $z=e(x-y_I)$.
The three increments in \eqref{eq:pulse-proj} before projection are
\[
                \omega_i z^{q+iL}\sum_j s_j z^j .
\]
For $x\in I$, taking the lift $|x-y_I|\le l/2$ gives
$|2\pi j(x-y_I)|\le\pi\beta$ on the support. The real part of the sum
over $j$ is at least $(3B/4)\cos(\pi\beta)>B/2$. Apply
\eqref{eq:three-phase} to the unit phase of
$\omega z^q\sum_j s_j z^j$ and the multiplier $z^L$. This proves
\eqref{eq:pulse-proj}.

For the decay estimates we distinguish a complete interval of length
$L$ from a prefix. For a finitely supported sequence $u_j$, $j\in\Z$,
write $\Delta u_j=u_j-u_{j-1}$. Shifting the sum by one gives
\[
             (1-z)^d\sum_j u_j z^j=\sum_j\Delta^d u_j z^j
                                               \qquad(d=1,2).
\]
By the first and second derivative bounds of the fixed $\chi$,
\[
 \sum_j|\Delta s_j|\le CB/L,\qquad
 \sum_j|\Delta^2 s_j|\le CB/L^2 .
\]
In fact each difference of order $d$ is at most
$B\|\chi^{(d)}\|_\infty/L^{d+1}$ by repeated integration on intervals
of length $1/L$, and at most $L+2$ indices occur. Replacing $s_j$ by
$s_j\ind_{\{j<m\}}$ for $0\le m\le L$ adds at most
$\|s\|_\infty\le C B/L$ to the first bound. Since
$|1-z|\ge4d(x,y_I)$, and trivially $\sum|s_j|\le2B$, we obtain
\[
  \left|\sum_j s_j z^j\right|\le\frac{CB}{(1+Ld(x,y_I))^2},
  \qquad
  \max_{0\le m\le L}\left|\sum_{j<m}s_jz^j\right|
                           \le\frac{CB}{1+Ld(x,y_I)} .
\]
The sum over each complete interval equals $\sum_j s_jz^j$ multiplied
by a unit scalar. Each prefix of the three intervals contains at most
three of the displayed sums, also up to unit factors. Since $L\ge\beta/(2l)$, we obtain
\eqref{eq:pulse-full} and
$\max_v |z_v(x)|\le C_A/(1+d(x,y_I)/l)$.
For any partition, each increment is at most $2\max_v|z_v(x)|$
and the sum of absolute increments is at most $3\sum_j s_j\le6B$.
Consequently
\[
       v_r(I,x)^r\le6B(2\max_v|z_v(x)|)^{r-1}.
\]
Since $1\le r-1\le2$, increasing $C_A$ independently of $r$ proves
\eqref{eq:pulse-var}.
\end{proof}

\subsection{Covering one open set}
The estimates below are independent of the first frequency chosen
for each arc. We can therefore enumerate all the arcs from countably
many open sets in a single sequence and assign frequencies in that order.
For $m'\in\N$ put $r_{m'}=2+1/m'$. A subscript $m'$ here indexes the
variation exponent, while $m$ without a prime denotes length measure.

\begin{lem}\label{lem:one-open}
Fix $k,M\in\N$, $0<\nu\le1$, and an open set $O$ with $m(O)<1/4$.
There is a countable family $\cI_k$ of closed subarcs of $O$ covering
$O$, with disjoint interiors, to which Lemma~\ref{lem:linear-pulse}
applies with $A=k$. For arbitrary first frequencies in that lemma put
\begin{equation}\label{eq:layer-cost}
 Q_{k,m'}(x)=
   \sum_{I\in\cI_k}|P_I(e(x))|
      +2\left(\sum_{I\in\cI_k}v_{r_{m'}}(I,x)^{r_{m'}}\right)^{1/r_{m'}}.
\end{equation}
There are finite constants $B_{k,m'}$ depending only on $k,m'$ such
that
\begin{align}
         Q_{k,m'}(x)&\le B_{k,m'} &&(x\in\T,\ m'\in\N),\label{eq:Q-global}\\
         Q_{k,m'}(x)&\le \nu2^{-k} &&(x\notin O,\ 1\le m'\le M+k).
                                             \label{eq:Q-out}
\end{align}
\end{lem}
\begin{proof}
The empty set requires no arcs. Lift each component $(a,b)$ of a
nonempty $O$ to the line, and set $d_0=b-a$. Partition it into the
closed central interval $[a+d_0/4,b-d_0/4]$ and the intervals
\[
 [a+2^{-j-2}d_0,a+2^{-j-1}d_0],\quad
 [b-2^{-j-1}d_0,b-2^{-j-2}d_0]\qquad(j\in\N).
\]
Endpoints may be shared. Call these intervals $H$, with lengths $h=|H|$.
Enlarge each by $h/8$ at both ends to $H^+$. Since $H$ is at distance
at least $h/2$ from the complement and its immediate neighbors have
length at least $h/4$, the enlargements stay in $O$ and at most three
contain any one point. Indeed a point in a given interval can be
reached only from that interval and its neighbors. At an endpoint the
same bound follows since the enlargements do not cross a whole neighbor.

Subdivide each $H$ into equally long closed arcs $I$ of length $l$.
By \eqref{eq:pulse-full} and \eqref{eq:pulse-var}, enlarging $C_k$ if
needed, we have for every $m'\in\N$
\begin{equation}\label{eq:one-open-majorant}
 |P_I(e(x))|+v_{r_{m'}}(I,x)^{r_{m'}}
       \le C_k(1+d(x,y_I)/l)^{-1-1/m'} .
\end{equation}
We want the sum over the $h/l$ children of a distant parent $H$ to
be small. At distance at least $h/8$ the decay in
\eqref{eq:one-open-majorant} leaves a factor $(8l/h)^{1/m'}$ after
summation. We will use this factor twice: to obtain a summable
bound over $H$ for every fixed $m'$, and to meet the prescribed
bound in \eqref{eq:Q-out} simultaneously for $m'\le M+k$.
Choose the subdivision of each $H$ so fine that
\begin{equation}\label{eq:division}
 l<\delta_k,\qquad
 \frac{8l}h\le e^{-1/h},\qquad
 8C_k(8l/h)^{1/(M+k)}
                   \le h(\nu 2^{-k}/3)^3 .
\end{equation}
Here and in exponential bounds $e^t=\exp(t)$ for real $t$.
The constants in Lemma~\ref{lem:linear-pulse} are independent of the
subdivisions, so a finite number of subarcs of each $H$ suffices.

For fixed $x$ first consider parents with $x\notin H^+$. Then
$d(x,y_I)\ge h/8$ for each child center. The right side of
\eqref{eq:one-open-majorant} is at most
\[
       \frac{8C_kl}{h}(8l/h)^{1/m'}
       \le\frac{8C_kl}{h}\exp(-1/(m'h))\le8C_k m'l,
\]
since $t\exp(-t)\le1$ for $t\ge0$. This estimate holds for every
$m'$. For $m'\le M+k$ we instead use $8l/h<1$ and the last
condition of \eqref{eq:division} to get
\[
 \frac{8C_kl}{h}(8l/h)^{1/m'}
 \le\frac{8C_kl}{h}(8l/h)^{1/(M+k)}
 \le l(\nu 2^{-k}/3)^3 .
\]
If $x\notin O$, every parent is distant. For $m'\le M+k$, since
$\sum_{I\in\cI_k}|I|=m(O)\le1$, each of the two sums in
\eqref{eq:layer-cost} is then at most $u^3$, where $u=\nu2^{-k}/3$.
As $u\le1$ and $r_{m'}\le3$, we have
$Q_{k,m'}(x)\le u^3+2u^{3/r_{m'}}\le3u$. This proves \eqref{eq:Q-out}.

There remain at most three parents $H$. In each, the centers of the
subarcs are $l$-separated. At most four of them have distance in
$[jl,(j+1)l)$ from $x$ for each $j\in\N_0$. Hence the total of
\eqref{eq:one-open-majorant} in one parent is at most
\[
            4C_k\sum_{j\ge0}(1+j)^{-1-1/m'}\le4C_k(1+m').
\]
Adding the estimate $8C_km'\sum_I |I|\le8C_km'$ for the distant
parents, we see that each sum in \eqref{eq:layer-cost} is at most
$8C_km'+12C_k(1+m')\le20C_k(1+m')$. Thus in \eqref{eq:Q-global}
we can take
\[
 B_{k,m'}=20C_k(1+m')+2\big(20C_k(1+m')\big)^{1/r_{m'}} .
\]
In particular these constants can be fixed before choosing $O$, $M$,
$\nu$, the subdivisions or any of the frequencies.
\end{proof}

\subsection{Choosing the layers and identifying the Fourier series}

\begin{proof}[Proof of Theorem~\ref{thm:finitep}]
For $E=\varnothing$ take $F=P$. Suppose henceforth that $E\ne\varnothing$.
We choose the variation bounds first, then the open sets, and finally
the frequency intervals. This order ensures that arbitrarily rapid
growth of $\Psi$ is allowed.

To obtain \eqref{eq:gauge}, choose $M\in\N$ so that $r_M\le r_*$, and $0<\nu\le1$ so small that
$\Psi(\nu/\eps)<\eps/2$. With the constants of
Lemma~\ref{lem:one-open} define for $j\in\N_0$, $m'\in\N$,
\begin{equation}\label{eq:collar-bound}
 C_{j,m'}=\nu+\sum_{1\le k\le\max\{j,m'-M\}}B_{k,m'} .
\end{equation}
The empty sum is zero. In particular $C_{0,M}=\nu$.
Choose decreasing open sets $O_j$, $j\ge1$, of intersection $E$, with
\begin{equation}\label{eq:open-size}
 \begin{aligned}
  m(O_j)&<1/4,\\
  m(O_j)\Psi(C_{j,M}/\eps)&<2^{-j-1}\eps,\\
  m(O_j)\sum_{m'=1}^j
        \big(\Psi(C_{j,m'})+\exp(C_{j,m'})\big)&<2^{-j}.
 \end{aligned}
\end{equation}
Indeed, first express $E$ as an intersection of open sets. At step $j$
intersect the first $j$ of those sets and the previous neighborhood with
an open cover of $E$ of sufficiently small measure. This is possible
because $E$ is null and the constants in \eqref{eq:open-size} are
finite and fixed beforehand. Put $O_0=\T$.

We next construct the coefficients and estimate the variation on
each $O_j\setminus O_{j+1}$. For each $k\ge1$ apply Lemma~\ref{lem:one-open} to $O_k$, with the
chosen $M,\nu$. Enumerate all pairs $(k,I)$ with $I\in\cI_k$ by the
positive integers, treating equal arcs from different layers separately.
The family is countably infinite since $E\ne\varnothing$. Start with the
coefficients $c_j=\wh P(j)$ for $0\le j\le a$ and concatenate the
polynomials of Lemma~\ref{lem:linear-pulse}, each time taking $q$ to be
the next unused frequency. This defines $c_j\in\C$ for every $j\ge0$.
For $n\ge a$ put
\[
                   Y_n(x)=\sum_{j=0}^n c_j e(jx).
\]
At this stage $Y_n$ is a sequence of polynomials. We will identify
its limit in $L^1$ before interpreting it as the sequence of Fourier
partial sums of a function.

For $x\in\T$ and $1\le r<\infty$ put $W_r(x)=V_r((Y_n(x))_{n\ge a};[a,\infty)\cap\Z)$.
The interval of coefficients $[q,q+3L)$ corresponds to the interval
of orders $[q-1,q+3L-1]$ in this variation. For $q\le v\le q+3L$,
\[
    Y_{v-1}(x)-Y_{q-1}(x)=(P_I)_{q,v}(x)=z_v(x).
\]
The change across the entire interval has modulus $|P_I(e(x))|$,
and its variation is $v_r(I,x)$ since translation by the initial
value preserves all increments. Applying \eqref{eq:joinvar} first to any finite
partition, then increasing the sums of nonnegative quantities, gives
\[
 \begin{aligned}
 W_{r_{m'}}(x)
 &\le\sum_{k,I}|P_I(e(x))|
       +2\left(\sum_{k,I}v_{r_{m'}}(I,x)^{r_{m'}}\right)^{1/r_{m'}}\\
 &\le\sum_{k\ge1}Q_{k,m'}(x).
 \end{aligned}
\]
Here the frequency intervals are taken in their original order in
\eqref{eq:joinvar}. Only after bounding the increments do we group
nonnegative terms by layer, using, for $r=r_{m'}$,
\[
 \left(\sum_{k\ge1}\sum_{I\in\cI_k}v_r(I,x)^r\right)^{1/r}
 \le\sum_{k\ge1}\left(\sum_{I\in\cI_k}v_r(I,x)^r\right)^{1/r}.
\]
This explains why the arcs from different layers can be interlaced.
For $x\in O_j\setminus O_{j+1}$ and
$k>\max\{j,m'-M\}$ we have $x\notin O_k$ and $m'\le M+k$.
By \eqref{eq:Q-out} the sum over these $k$ is at most $\nu$.
For the remaining $k$ use \eqref{eq:Q-global}. Thus
\begin{equation}\label{eq:collar}
       W_{r_{m'}}(x)\le C_{j,m'}\qquad(x\in O_j\setminus O_{j+1}).
\end{equation}
Every $x\notin E$ lies in one such difference of sets. For each $r>2$
choose $m'$ with $r_{m'}\le r$ and use $W_r\le W_{r_{m'}}$.
This proves finiteness on the entire complement for every $r>2$.

We can now identify $Y_n$ as Fourier partial sums. The functions
$W_r$ are measurable, being suprema over countably many
finite partitions. By \eqref{eq:collar} and \eqref{eq:open-size},
\[
 \int_{\T\setminus E}\Psi(W_{r_*}/\eps)\,\dm
    \le\Psi(\nu/\eps)+\sum_{j\ge1}m(O_j)\Psi(C_{j,M}/\eps)<\eps.
\]
For $r>2$ choose $m'$ as above. For $j\ge m'$ the integral of
$\Psi(W_r)+\exp(W_r)$ over $O_j\setminus O_{j+1}$ is at most $2^{-j}$.
For the finitely many $0\le j<m'$ it is finite by \eqref{eq:collar}.
As $t^p\le C_p\exp(t)$ for $t\ge0$ and finite $p\ge1$, we obtain
\[
        \int_{\T\setminus E}\big(\Psi(W_r)+W_r^p\big)\,\dm<\infty .
\]

Finite $W_3$ implies that $(Y_n(x))_{n\ge a}$ is Cauchy at each
$x\notin E$. Define $F:\T\to\C$ by this limit there and by zero on $E$.
For $n\ge a$,
\[
      |Y_n(x)|\le\|P\|_\infty+W_3(x)\qquad(x\notin E).
\]
By the integral bounds and $m(E)=0$, dominated convergence gives
$Y_n\to F$ in $L^p$ for every finite $p\ge1$. In particular the $L^1$
convergence gives, for each $j\in\Z$,
\[
       \wh F(j)=\lim_{n\to\infty}\int_\T Y_n(x)e(-jx)\,\dm(x)
             =\begin{cases}c_j,&j\ge0,\\0,&j<0.\end{cases}
\]
It follows that $S_nF=Y_n$ everywhere for $n\ge a$ and
$\mathcal V_r=W_r$. This proves \eqref{eq:gauge} and convergence at
each $x\notin E$.

It remains to prove unboundedness on $E$ in \eqref{eq:allp}.
Fix $x\in E$ and $\omega\in\U$. In each layer $k$ some $I\in\cI_k$
contains $x$, including the case of a subdivision endpoint.
By \eqref{eq:pulse-proj} there are two orders $u-1,v-1$ in the
associated interval such that
\[
    |S_{v-1}(\Re(\omega F))(x)-S_{u-1}(\Re(\omega F))(x)|
             =|\Re(\omega(P_I)_{u,v}(x))|\ge k .
\]
One of the two values has modulus at least $k/2$. As $k$ is arbitrary,
the projected sequence and hence the complex sequence are unbounded.
The construction of $F$ is independent of $x$ and $\omega$.
Equation \eqref{eq:projection} gives convergence of every projection
off $E$, completing \eqref{eq:allp} and Theorem~\ref{thm:U}(iii).
\end{proof}

In particular, for every $r>2$, the set where the full $r$-variation
is infinite is exactly $E$, for $F$ and every real projection.
Indeed, the finitely many orders below $a$ add finite variation
off $E$, and unboundedness on $E$ forces infinite variation.

There is a corresponding approximation assertion for real functions.
For the same null $G_\delta$ set $E$, fix $a\in\N_0$, a real
trigonometric polynomial $g_0$ of degree at most $a$, $1\le p<\infty$
and $\eps>0$. Now take $P=0$, $r_*=3$ and $\Psi(t)=t^p$.
For $\omega\in\U$ put $g=g_0+\Re(\omega F)$. Then
\[
        S_a g=g_0,\qquad
        D(g)=\UD(g)=E,\qquad
        \|g-g_0\|_p\le\|\mathcal V_3\|_p<\eps^{1+1/p}.
\]
In fact $S_aF=0$, so $|F|\le\mathcal V_3$ off $E$ by convergence of
the partial sums there. The estimate follows from \eqref{eq:gauge}.
Adding $g_0$ translates all sums of orders $n\ge a$ by $g_0(x)$
at each point $x$.

\part{Divergence sets in the disc algebra}\label{part:disc}

Theorem~\ref{thm:disc} separates the choice of $D$ from that of $K$.
We prove in \sect{sec:analytic} that $D$ must satisfy the arc density
condition. Conversely, given such a $D$, we may prescribe any
$K\subseteq D$ that is a $G_\delta$ in $\T$. We first treat a single
compact set and its open neighborhood
(Sections~\ref{sec:testing} and~\ref{sec:blocks}). In \sect{sec:realize}
we pass from a single pair to the full array in \eqref{eq:array}.
The applications in \sect{sec:examples} include simultaneous
divergence of conjugate series.

\section{Analytic tails and the arc density condition}\label{sec:analytic}

In the proof of Lemma~\ref{lem:localapprox} the part of a symmetric
sum coming from outside an arc had two oscillating factors. At one
point they may cancel regardless of the size of their coefficients.
For $F\in\AD$ and
$l\in\N$, multiplying the Taylor tail $F(e(x))-S_{l-1}F(x)$ by
$e(-lx)$ shifts its lowest possible frequency to zero. In the integral
formula below, the factor that depends on $l$ then involves only the
integration variable. This allows us to compare tails on every arc
through a point where all sufficiently late tails are small. We then group the
orders into finite intervals to obtain the compact sets in
Definition~\ref{def:array}.

\subsection{Removing the initial frequency}
For $l\in\N_0$ define $R_l:L^2(\T;\C)\to L^2(\T;\C)$ and
$R^*:L^2(\T;\C)\to L^2(\T;\R)$ by
\begin{equation}\label{eq:tail}
 R_lg(x)=\sum_{k\ge l}\wh g(k)e((k-l)x),\qquad
 R^*g(x)=\sup_{l\ge0}|R_lg(x)|.
\end{equation}
For $g\in L^2(\T;\C)$ the series for $R_lg$ converges in $L^2$.
Changing the representatives of the countably many $R_lg$ changes
$R^*g$ only on a null set. To verify the stated
range, set $g_+=R_0g$.
Then
\[
       e(lx)R_lg(x)=g_+(x)-S_{l-1}g_+(x)
\]
in $L^2$, including $l=0$ with $S_{-1}=0$. By Parseval and
\eqref{eq:CH},
\begin{equation}\label{eq:Rstar}
             \|R^*g\|_2\le \|g_+\|_2+\|\sup_n|S_ng_+|\|_2
                                      \le C\|g\|_2 .
\end{equation}
For $F\in\AD$ we take the continuous representatives
$R_lF(x)=e(-lx)(F(e(x))-S_{l-1}F(x))$.
For a smooth $g$ we take the absolutely convergent series in
\eqref{eq:tail}.

For $0<r<1$ the operators $R_{l,r}:L^2(\T;\C)\to\CC$ defined by
\begin{equation}\label{eq:abelkernel}
 R_{l,r}g(x)=\int_\T\frac{e(-ly)g(y)}{1-r e(x-y)}\,\dm(y)
            =\sum_{k\ge l}r^{k-l}\wh g(k)e((k-l)x)
\end{equation}
are Poisson averages of $R_lg$. For fixed $0<r<1$, expanding $(1-r e(x-y))^{-1}$
in its uniformly
convergent geometric series gives the last equality. Multiplication
of the geometric series for $(1-r e(t))^{-1}$ and its conjugate
shows that the Poisson kernel
$\mathsf P_r(t)=(1-r^2)/|1-r e(t)|^2$ has Fourier coefficients
$r^{|k|}$. Hence $R_{l,r}g=\mathsf P_r*R_lg$.
This kernel is nonnegative with integral one. Hence $R_{l,r}g\to R_lg$ in
$L^2$ as $r\uparrow1$, by Parseval,
and
\begin{equation}\label{eq:poisson-max}
   \sup_l|R_{l,r}g|\le\mathsf P_r*R^*g,\qquad
   \left\|\sup_l|R_{l,r}g|\right\|_2\le C\|g\|_2 .
\end{equation}
The norm bound follows by averaging translates in $L^2$ and using
\eqref{eq:Rstar}.

\begin{prop}\label{prop:single}
Let $F\in\AD$ and write $a_n(x)=|S_nF(x)-F(e(x))|$. For every
$t,\eta>0$ there is $N_0\in\N$ such that, for all $N\ge N_0$ and
$x\in\T$,
\begin{equation}\label{eq:single}
 \sup_{n\ge N}a_n(x)\le t/8
 \quad\Longrightarrow\quad
 m\{y\in I:\sup_{n\ge N}a_n(y)>t\}\le\eta |I|
\end{equation}
for every positive-length arc $I$ containing $x$.
\end{prop}

\begin{proof}
Suppose $\sup_{n\ge N}a_n(x)\le t/8$. We first bound $R_{l,r}F(x)$
for all $l\ge N+1$ and $0<r<1$. On a short arc $I$ centered at $x$
we then estimate $R_lF(y)-R_{l,r}F(x)$ by splitting $F-P$ into its
parts on and off the concentric arc of twice the length. The polynomial
$P$ will depend on $F,t,\eta$ alone.

For any $l\ge0$ and $0<r<1$,
\begin{equation}\label{eq:Abel}
 R_{l,r}F(x)=R_lF(x)-
       (1-r)\sum_{k\ge1}r^{k-1}e(kx)R_{l+k}F(x).
\end{equation}
For polynomials the multiplier of $\wh F(l+j)e(jx)$ on the right
is $1-(1-r)\sum_{k=1}^jr^{k-1}=r^j$. For general $F$, approximate
uniformly by analytic polynomials and note from Cauchy--Schwarz and
Parseval that
\[
   \|R_j F\|_\infty
      \le\|F\|_\infty+\sum_{i=0}^{j-1}|\wh F(i)|
      \le(1+\sqrt j)\|F\|_\infty .
\]
This applies to the approximation errors as well. Since
$\sum_{k\ge1}r^{k-1}(1+\sqrt{l+k})<\infty$ for fixed $r,l$, we
can pass to the limit on the right of \eqref{eq:Abel}. On the left,
the kernel in \eqref{eq:abelkernel} has modulus at most $(1-r)^{-1}$,
so uniform approximation suffices there too. Under the hypothesis of
\eqref{eq:single}, $|R_{l+k}F(x)|=a_{l+k-1}(x)\le t/8$ for
$l\ge N+1$ and every $k\ge0$. The weights $(1-r)r^{k-1}$ for
$k\ge1$ sum to one. Bounding the two terms of \eqref{eq:Abel}
separately thus gives
\begin{equation}\label{eq:at-center}
           \sup_{l\ge N+1}|R_{l,r}F(x)|\le t/4 .
\end{equation}

Take $\epsilon>0$ to be fixed below, an analytic polynomial $P$ with
$\|F-P\|_\infty\le\epsilon$, and $N\ge\deg P$. Put $g=F-P$ on the
circle. For $l\ge N+1$, $R_lF=R_lg$ and $R_{l,r}F=R_{l,r}g$.
Consider first $I=B(x,h)$ with $0<h<1/16$, take $r=1-h$, and split
\[
                u=g\ind_{B(x,2h)},\qquad v=g-u.
\]
For almost every $y\in I$ we have
\begin{equation}\label{eq:single-split}
 \begin{aligned}
 R_lF(y)&=R_{l,r}F(x)+R_lu(y)-R_{l,r}u(x)
                           +R_lv(y)-R_{l,r}v(x),\\
 |R_lF(y)|&\le t/4+R^*u(y)+|R_{l,r}u(x)|
                              +|R_lv(y)-R_{l,r}v(x)|.
 \end{aligned}
\end{equation}
Here $|R_{l,r}u(x)|\le4\epsilon$ since
$|1-r e(x-z)|\ge h$ on the integration set of length $4h$.

To bound $|R_lv(y)-R_{l,r}v(x)|$, we represent $R_lv(y)$ on $I$ by
the integral
\eqref{eq:abelkernel} at radius one. In fact, on the support of $v$
we have $s=d(x,z)\ge2h$, so $d(y,z)\ge s/2$. As the radius tends to
one the integral converges uniformly on $I$, and the $L^2$ limit
identifies it almost everywhere. We may use this identification for all
$l$ at once by discarding a countable union of null sets. Now
\[
 \left|\frac1{1-e(y-z)}-\frac1{1-r e(x-z)}\right|
    =\frac{|e(y)-r e(x)|}{|1-e(y-z)|\,|1-r e(x-z)|}
    \le C h/s^2 .
\]
The numerator is at most $(1+2\pi)h$. For the second denominator use
$|1-r e(t)|^2=(1-r)^2+4r\sin^2(\pi t)$. Thus the last term of
\eqref{eq:single-split} is at most
$C\epsilon h\int_{2h}^{1/2}s^{-2}\,\dd s\le C'\epsilon$,
independent of $l$.

Choose $\epsilon$ so that $(4+C')\epsilon<t/4$. If the supremum in
\eqref{eq:single} exceeds $t$ at $y$, then $R^*u(y)>t/2$ outside
the discarded null set. By \eqref{eq:Rstar},
\[
   m\{y\in I:\sup_{n\ge N}a_n(y)>t\}
      \le 4t^{-2}\|R^*u\|_2^2
      \le C t^{-2}\|u\|_2^2\le C' t^{-2}\epsilon^2 |I| .
\]
For centered arcs of radius at least $1/16$, including $\T$, we have
$|I|\ge1/8$. Since $a_n=|R_{n+1}g|$ for $n\ge N$, the exceptional
set in $I$ now has measure at most
\[
 t^{-2}\|R^*g\|_2^2\le Ct^{-2}\epsilon^2
 \le 8Ct^{-2}\epsilon^2|I|.
\]
For an arbitrary arc $I$ through $x$, use the closed centered arc
of radius $\min\{|I|,1/2\}$. It contains $I$ and has length at most
$2|I|$. Endpoints have measure zero. Choosing $\epsilon$ so that
the centered estimate has coefficient at most $\eta/2$,
then choosing $P$ and
$N_0\ge\max\{1,\deg P\}$, proves the proposition.
\end{proof}

\subsection{Recovering the compact sets}
\begin{proof}[Necessity in Theorem~\ref{thm:disc}]
Fix $F\in\AD$ and recall that $a_n(x)=|S_nF(x)-F(e(x))|$.
By \eqref{eq:borel} and \eqref{eq:CH}, $D=D(F)$ is null and
$\UD(F)\subseteq D$ is a $G_\delta$ in $\T$. For any given
$(\eta_{r,j})_{r,j\ge1}$, put $t_r=2^{-r}$.
For each $r$ choose strictly increasing positive integers $N_{r,j}$ in
$j$ with $N_{r,j}\ge j$, sufficiently large for
Proposition~\ref{prop:single} with $t_r,\eta_{r,j}$. Define
\begin{equation}\label{eq:compact-open}
 \begin{aligned}
 T_{r,j}&=\{x:\max_{N_{r,j}\le n<N_{r,j+1}} a_n(x)\ge2t_r\},\\
 U_{r,j}&=\{x:\sup_{n\ge N_{r,j}}a_n(x)>t_r/8\}.
 \end{aligned}
\end{equation}
The finite maximum gives compactness of $T_{r,j}$, and the union of
open strict superlevel sets gives openness of $U_{r,j}$.
Clearly $T_{r,j}\subseteq U_{r,j}$. If $I\not\subseteq U_{r,j}$, apply
\eqref{eq:single} at any $x\in I\setminus U_{r,j}$. Since
$T_{r,j}\subseteq\{\sup_{n\ge N_{r,j}}a_n>t_r\}$, this gives
\eqref{eq:density}. At a convergence point, $a_n\to0$, so every
fixed row of open sets eventually omits the point. At a divergence
point, choose $r$ with $\limsup_n a_n(x)>2t_r$. The consecutive finite
intervals in \eqref{eq:compact-open} exhaust a tail of the orders.
Thus infinitely many $T_{r,j}$ contain $x$. This proves \eqref{eq:array}.
\end{proof}

\subsection{Restricting the open sets}
Representing a $G_\delta$ by two sequences of intervals with the
same limsup, each inner interval lying in the interior of its outer
partner, goes back to Zeller. See \cite[formula~(7.19)]{Uly57} and the lemma
preceding Theorem~7 of \cite{Kornfeld}. Here the issue is retaining
the length estimates \eqref{eq:density} while changing the sets.
For each $G_\delta$ set $K\subseteq D$ we will extract one sequence
of pairs $(T_n,U_n)$ with
$K\subseteq\limsup_n T_n\subseteq\limsup_n U_n\subseteq D$.
We will also see that one summable choice of density bounds per row
suffices in Definition~\ref{def:array}.

\begin{lem}\label{lem:clip}
Let $T$ be compact and $U\subsetneq\T$ open, and suppose that $(T,U)$
has density at most $\eta>0$ in the sense of \eqref{eq:density}. Let $O\subsetneq\T$
be open and $j\in\N$. For $d_O(x)=\dist(x,\T\setminus O)$ put
\begin{equation}\label{eq:clip}
     T'=T\cap\{d_O\ge1/j\},\qquad U'=U\cap\{d_O>1/(2j)\}.
\end{equation}
Then $T',U'$ are a compact set and an open neighborhood of it, and
they have density at most $2j\eta$.
\end{lem}
\begin{proof}
Take an arc $I$ meeting $\T\setminus U'$. If $I\cap T'=\varnothing$,
then $m(I\cap T')=0$. Otherwise, if $I$ meets $\T\setminus U$, we have
$m(I\cap T')\le m(I\cap T)\le\eta|I|$. In the remaining case $I$
meets $T'$ and contains a point where $d_O\le1/(2j)$. Since $d_O$
is $1$-Lipschitz, $|I|\ge1/(2j)$. The test with the whole circle
gives $m(T)\le\eta$ because $U$ is proper. Hence
$m(I\cap T')\le\eta\le2j\eta |I|$.
\end{proof}

\begin{prop}\label{prop:sandwich}
Let $D$ satisfy Definition~\ref{def:array} and let $K\subseteq D$ be a
$G_\delta$ in $\T$. For every sequence of positive real numbers $(\eta_n)_{n\ge1}$
there exist pairs $(T_n,U_n)$ of density at most $\eta_n$, with
$U_n\ne\T$, such that
\begin{equation}\label{eq:sandwich}
          K\subseteq\limsup_n T_n\subseteq\limsup_n U_n\subseteq D .
\end{equation}
In particular, for a null $G_\delta$ set $D$, the arc density condition
is equivalent to the single-sequence version in which
$\limsup_n T_n=\limsup_n U_n=D$ for every prescribed sequence of
density bounds, with the pairs chosen after the bounds.
\end{prop}
\begin{proof}
Since $K\subseteq D$ is null, fix a point outside $K$. Remove this
point from the open sets in a $G_\delta$ representation of $K$ and
take successive finite intersections. This gives proper open sets
$O_r\downarrow K$.
Choose a bijection $\iota:\N^2\to\N$.
Use \eqref{eq:array} with density bounds $\eta_{\iota(r,j)}/(2j)$.
In each row only finitely many $U_{r,j}$ are the whole circle,
because any fixed point outside $D$ is eventually omitted in that row.
Replace those entries by empty pairs, preserving both row limsups.
Apply Lemma~\ref{lem:clip} to the pair at $(r,j)$ with $O=O_r$ and
index $j$. Place the resulting pair at $n=\iota(r,j)$. It has the
required density bound.

For $x\in K$, choose \emph{one} row $r$ in which $x$ belongs to
infinitely many $T_{r,j}$. Since $d_{O_r}(x)>0$, all sufficiently
large such $j$ satisfy $d_{O_r}(x)\ge1/j$, so \eqref{eq:clip} gives
$x\in T_{\iota(r,j)}$.
For $x\notin D$ we have $x\notin K$, so all sufficiently large $r$
give $d_{O_r}(x)=0$. In each of the finitely many remaining rows
only finitely many original $U_{r,j}$ contain $x$. Thus the new
sequence of open sets contains $x$ only finitely often. This proves
\eqref{eq:sandwich}. For $D$ a $G_\delta$ take $K=D$.
Conversely, use a single sequence in the first row and empty pairs
elsewhere.
\end{proof}

\begin{remark}\label{rem:grouping}
In Definition~\ref{def:array} it suffices, for $D\ne\T$, to find
one array of pairs satisfying both equalities in \eqref{eq:array}
whose density bounds satisfy $\sum_j\eta_{r,j}<\infty$ for every fixed $r$.
Indeed, after replacing the whole-circle entries as above,
$m(T_{r,j})\le\eta_{r,j}$. For each fixed $r$, the limsup of the
compact sets is null, since
\[
     m\big(\limsup_j T_{r,j}\big)
       \le \inf_{N\ge1}\sum_{j\ge N}m(T_{r,j})=0 .
\]
A countable union gives $m(D)=0$. To meet new bounds $\eta'_{r,i}>0$ choose
in each row increasing integers $j_i$ with
$\sum_{j\ge j_i}\eta_{r,j}\le\eta'_{r,i}$. Take the union of the
compact sets and the union of the open sets separately over
$j_i\le j<j_{i+1}$. An arc meeting the complement of the union of
the open sets meets every individual complement. Summing
\eqref{eq:density} proves the desired bound. The limsups are unchanged
because the groups are finite, disjoint and exhaust a tail. This
grouping works also for a single sequence.
\end{remark}

\section{A conjugate function large on a compact set}\label{sec:testing}

To construct the polynomials in \sect{sec:blocks}, we need a smooth
function $a:\T\to[0,1]$ whose conjugate is large on a prescribed
compact set $T$ and whose analytic tails are uniformly bounded. The upper bound must
depend only on the prescribed height, since we will use many different
compact sets in each row of \eqref{eq:array}.

For a smooth real function $a:\T\to\R$ write
$\widetilde a=2\Im R_0a$. Its Fourier coefficients are
$-\ii\sgn(k)\wh a(k)$, with $\sgn(0)=0$, since
$\wh a(-k)=\ol{\wh a(k)}$. This is the conjugate function normalized
to have mean zero. Recall $R^*$ from \eqref{eq:tail}.

\begin{lem}\label{lem:dual}
There are absolute constants $c_*>0$ and $C_*\ge1$ with the following
property. For each $J\in\N$ set $\delta_J=16^{1-J}/200000$.
If $I$ is a closed arc with center $y_0$ and length $0<h\le1/32$, and
$T\subseteq I$ is a nonempty compact set with $m(T)\le\delta_J h$,
there is a smooth real function $a:\T\to[0,1]$ such that
\begin{equation}\label{eq:dual}
 \supp a\subseteq\ol{B(y_0,h)},\qquad
 \widetilde a(x)\ge c_*J\quad(x\in T),\qquad
             \|R^*a\|_\infty\le C_*J .
\end{equation}
\end{lem}

The proof proceeds in two stages. First fix a probability measure $\rho$
on $T$ and a probability measure $\nu$ on $\T$. We will choose $a$ so that
$\int_T\widetilde a\,\dd\rho\ge cJ$ and
$\int_\T R^*a\,\dd\nu\le CJ$. To obtain the lower bound we use
disjoint level sets of a cotangent integral associated with $\rho$.
For the upper bound we exclude neighborhoods of arcs $Q$ on which
$\nu(Q)/|Q|$ is large. A separation argument will then give a single
function satisfying \eqref{eq:dual} at every point. This use of a large subset
is related to the adjoint estimate for the linearized Carleson operator
discussed by Muscalu, Tao and Thiele \cite[discussion following (30)
in the preprint]{MTT}. We give the argument for arbitrary measures on
the circle, using \eqref{eq:Rstar}.

\subsection{A lower bound for the average of the conjugate function}
Let $\rho$ be a Borel probability measure on $T$. For $z\in\D$ and
$y\in\T\setminus T$, respectively, put
\begin{equation}\label{eq:herglotz}
 H_\rho(z)=\int_T\frac{e(u)+z}{e(u)-z}\,\dd\rho(u),\qquad
 k_\rho(y)=\int_T\cot(\pi(u-y))\,\dd\rho(u).
\end{equation}
For a smooth $a:\T\to\R$ with $\supp a\cap T=\varnothing$,
\begin{equation}\label{eq:pair-cot}
      \int_T\widetilde a\,\dd\rho
             =\int_{\T\setminus T} a(y) k_\rho(y)\,\dm(y).
\end{equation}
In fact $2/(1-e(t))=1+\ii\cot(\pi t)$ for $t\notin\Z$.
Take $l=0$ and let $r\uparrow1$ in \eqref{eq:abelkernel}.
Absolute summability of $(\wh a(k))_{k\ge0}$ gives uniform convergence
to $R_0a$, and the kernel on
$T\times\supp a$ stays uniformly bounded by the positive separation.
Taking twice the imaginary part and interchanging two finite integrals
gives \eqref{eq:pair-cot} with the stated sign.

\begin{lem}\label{lem:cot}
For any such $\rho$ and every $t>0$,
\begin{equation}\label{eq:cot}
 \frac1\pi\arctan(1/t)-m(T)
       \le m\{y\notin T:k_\rho(y)>t\}
       \le\frac1\pi\arctan(1/t).
\end{equation}
\end{lem}
\begin{proof}
The real part of the integrand in $H_\rho$ is
$(1-|z|^2)/|e(u)-z|^2>0$. Thus $1-\ii H_\rho(z)/t$ lies in the
lower half-plane, and
\[
       v(z)=-\arg(1-\ii H_\rho(z)/t),\qquad 0<v(z)<\pi,
\]
is harmonic, using the argument with values in $(-\pi,0)$ there.
At zero $H_\rho(0)=1$, so $v(0)=\arctan(1/t)$.
For $y\notin T$ the integral extends continuously to $z=e(y)$ and
$H_\rho(e(y))=-\ii k_\rho(y)$. The boundary value of the argument
is consequently determined by the sign of $1-k_\rho(y)/t$.
On each component of the complement of $T$,
\[
           k_\rho'(y)=\pi\int_T \csc^2(\pi(u-y))\,\dd\rho(u)>0,
\]
by differentiation locally away from $T$. Hence the level set
$k_\rho=t$ has at most one point per component and is countable.
For almost every $y\notin T$ we have
$v(r e(y))\to\pi\ind_{\{k_\rho>t\}}(y)$ as $r\uparrow1$.
By the mean value property, for $0<r<1$,
\[
      \arctan(1/t)-\pi m(T)\le
      \int_{\T\setminus T}v(r e(y))\,\dm(y)\le\arctan(1/t).
\]
Use dominated convergence on $\T\setminus T$ and divide by $\pi$.
\end{proof}

\subsection{Choosing the support for the two integral estimates}
Fix also a Borel probability measure $\nu$ on $\T$. Our immediate
goal is to find a smooth $a:\T\to[0,1]$ supported in $\ol{B(y_0,h)}$
such that
\begin{equation}\label{eq:tested}
        \int_T\widetilde a\,\dd\rho\ge cJ,\qquad
        \int_\T R^*a\,\dd\nu\le CJ
\end{equation}
with absolute constants $c>0,C\ge1$. The function may depend on both
measures. Put
\[
            t_l=100\cdot16^{l-1}/h\quad(1\le l\le J).
\]
Then $\delta_J h=1/(2000t_J)$. By continuity of measure from above,
take $0<d_0'<h/100$ such that the closed $2d_0'$-neighborhood of $T$
has length less than $1/(500t_J)$. Choose a dyadic length
$s=2^{-m_0}<d_0'/10$, $m_0\in\N$, so small that the oscillation of
$k_\rho$ on any arc of length at most $s$ at distance at least $d_0'$
from $T$ is less than $t_1/4$. The derivative formula in
Lemma~\ref{lem:cot} gives the uniform bound $C/(d_0')^2$ there.
This bound is independent of the probability measure $\rho$ on $T$.
Thus $d_0'$ and $s$ can be chosen in terms of $T,h,J$ alone.

Fix $1\le l\le J$ and abbreviate $t=t_l$. Among the half-open
dyadic arcs $[j2^{-p},(j+1)2^{-p})$ modulo one, $0\le p\le m_0$,
$0\le j<2^p$ integers, select the maximal ones under inclusion
satisfying
\begin{equation}\label{eq:heavy}
                         \nu(Q)>10^4t\,|Q|.
\end{equation}
These selected arcs depend on $l$ through $t=t_l$. For each $l$ they
are disjoint and their lengths sum to at most $1/(10^4t)$.
For $\lambda\ge1$ let $\lambda Q$ denote the closed concentric
arc of length $\min\{1,\lambda |Q|\}$. Define
\begin{equation}\label{eq:cot-level}
 E_l=\{y\notin T:2t<k_\rho(y)<4t,\ d(y,T)>2d_0'\}
                         \setminus\bigcup_{Q\ {\rm selected}}8Q .
\end{equation}
By \eqref{eq:cot} and $m\{y\notin T:k_\rho(y)=4t\}=0$,
\[
 \begin{aligned}
 m\{y\notin T:2t<k_\rho(y)<4t\}
  &\ge\frac{\arctan(1/(2t))-\arctan(1/(4t))}{\pi}-m(T)\\
  &\ge\frac1{8\pi t}-m(T).
 \end{aligned}
\]
Indeed $(\arctan u)'\ge1/2$ on $[0,1]$ and $t\ge1$.
Removing the neighborhood of $T$ and the enlarged arcs $8Q$ decreases
this measure by at most $1/(500t_J)+8/(10^4t)$. Since $t\le t_J$, we obtain
\begin{equation}\label{eq:cot-mass}
       \frac c{t_l}\le m(E_l)\le\frac C{t_l}.
\end{equation}
For example the lower bound follows with $c=1/100$, and the upper
bound follows directly from \eqref{eq:cot}. If $d(y,y_0)\ge3h/4$,
then $d(y,T)\ge h/4$ and
$|k_\rho(y)|\le2/h$ by $\sin(\pi u)\ge2u$ on $[0,1/2]$.
Thus $E_l\subset B(y_0,3h/4)$.

Fix a nonnegative smooth $\psi:\R\to\R$ supported in $[-1/4,1/4]$
with integral one. Denote the periodization of $s^{-1}\psi(\cdot/s)$
by $\psi_s$ and put $a_l=\psi_s*\ind_{E_l}$. Then
\begin{equation}\label{eq:cot-smooth}
 \begin{gathered}
 0\le a_l\le1,\qquad
 \|a_l'\|_\infty\le\|\psi'\|_1/s,\qquad
 \int a_l\,\dm=m(E_l),\\
 \supp a_l\subseteq\{y:d(y,y_0)\le h,\ d(y,T)\ge d_0',\
                                  t_l\le k_\rho(y)\le5t_l\},\\
               a_l=0\quad\text{on }4Q\text{ for each selected }Q .
 \end{gathered}
\end{equation}
For the support assertion, smoothing moves a point at most $s/4$.
The entire segment of this displacement stays at distance at least
$d_0'$ from $T$, so $k_\rho$ changes by at most $t_1/4$. The gap
between $4Q$ and the complement of $8Q$ is at least $2|Q|\ge2s$
whenever $8Q$ is proper. The conclusion is immediate if $8Q=\T$.
These facts give \eqref{eq:cot-smooth}, including at limits of support
points.

Since $t_{l+1}=16t_l$, the supports of the $a_l$ are disjoint.
In particular $a=\sum_{l=1}^J a_l$ is smooth with $0\le a\le1$.
By \eqref{eq:pair-cot}, \eqref{eq:cot-mass} and \eqref{eq:cot-smooth},
\[
       \int_T\widetilde a\,\dd\rho
           \ge\sum_{l=1}^J t_l\int_\T a_l\,\dm
           =\sum_{l=1}^J t_l\,m(E_l)\ge cJ .
\]

\subsection{Controlling the tails against the second measure}
To prove the upper bound in \eqref{eq:tested}, it suffices to show
that $\int_\T R^*a_l\,\dd\nu\le C$ for $1\le l\le J$, uniformly in
$s,t_l$ and $\nu$. We first replace $R_i a_l$ by its Poisson average
$R_{i,r}a_l$ at $r=1-s$. We then partition $\T$ into dyadic arcs.
On each arc $Q$ we replace $\nu|_Q$ by $\nu(Q)\ind_Q\,m/|Q|$.
The error in the integral over $Q$ is bounded by the oscillation
of $\sup_i|R_{i,r}a_l|$ on $Q$ times $\nu(Q)$. The removal of the arcs
$8Q$ in \eqref{eq:cot-level} will control this oscillation.

With $r=1-s$ we claim
\begin{equation}\label{eq:smoothing-R}
       |R_i a_l(x)-R_{i,r}a_l(x)|\le C
                      \qquad(i\in\N_0,\ x\in\T).
\end{equation}
For $r<r'<1$ compare $R_{i,r'}$ and $R_{i,r}$ using
\eqref{eq:abelkernel}. For any $0<\tau<1$, the geometric series gives
\[
 \int_\T\frac{e(-iy)}{1-\tau e(x-y)}\,\dm(y)
 =\sum_{k\ge0}\tau^k e(kx)\int_\T e(-(i+k)y)\,\dm(y)
 =\begin{cases}1,&i=0,\\0,&i\ge1.\end{cases}
\]
This integral is independent of $\tau$. We can therefore subtract
the value $a_l(x)$ in both integrals without changing their difference:
\[
 \begin{aligned}
 (R_{i,r'}-R_{i,r})a_l(x)
  &=\int_\T e(-iy)(a_l(y)-a_l(x))\\
  &\quad{}\times\left(\frac{1}{1-r'e(x-y)}-\frac{1}{1-r e(x-y)}\right)
       \,\dm(y).
 \end{aligned}
\]
For $u=d(x,y)>0$ and $1/2\le\tau<1$ we have
\[
 |1-\tau e(x-y)|^2=(1-\tau)^2+4\tau\sin^2(\pi u)
 \ge (1-\tau)^2+8u^2 .
\]
Thus the two denominators have moduli at least $c u$ and $c(s+u)$,
respectively. The difference of the denominators has modulus
$r'-r\le s$. Together with the derivative bound in \eqref{eq:cot-smooth}
this gives
\[
 \left|\frac1{1-r'e(x-y)}-\frac1{1-r e(x-y)}\right|
       \le\frac{Cs}{u(s+u)},\qquad
 |a_l(y)-a_l(x)|\le C\min\{1,u/s\}.
\]
As in \sect{sec:analytic}, the factor $e(-iy)$ has modulus
one for every index $i$. Thus the integral error is at most
\[
       C\int_0^{1/2}\min\{1,u/s\}\frac{s}{u(s+u)}\,\dd u
        \le C\int_0^s\frac{\dd u}{s}
                   +C\int_s^{1/2}\frac{s}{u^2}\,\dd u\le C'.
\]
Let $r'\uparrow1$, using absolute convergence for the smooth $a_l$.
This proves \eqref{eq:smoothing-R} at every point, including atoms
of $\nu$.

For the fixed $t=t_l$ let $\cP$ consist of the maximal arcs from
\eqref{eq:heavy} and all dyadic arcs of length $s$ left over.
They form a half-open partition of $\T$. Define the probability density
\[
              w=\sum_{Q\in\cP}\frac{\nu(Q)}{|Q|}\ind_Q.
\]
The whole circle fails \eqref{eq:heavy}. Every selected arc $Q$
therefore has a dyadic parent $Q'$ that fails \eqref{eq:heavy} by
maximality. Thus
\[
 \nu(Q)\le\nu(Q')\le10^4t\,|Q'|=2\cdot10^4t\,|Q|.
\]
Every remaining arc of length $s$ fails \eqref{eq:heavy} itself.
Consequently $\|w\|_2^2\le\|w\|_\infty\int_\T w\,\dm\le2\cdot10^4t$.

On each $Q\in\cP$ the oscillation of $R_{i,r}a_l$ is at most an absolute
constant uniformly in $i$. Indeed the derivative with respect to $x$
of the kernel in \eqref{eq:abelkernel} has modulus at most
$C/(s+d(x,y))^2$, since $e(-iy)$ depends only on the integration
variable. If $|Q|=s$, integration over $\T$ bounds the derivative by
$C/s$. If $|Q|>s$, the arc is selected and $a_l$ vanishes on $4Q$.
For $x\in Q$ the support then has distance at least $|Q|$ from $x$,
and integrating over $d(x,y)\ge |Q|$ bounds the derivative by $C/|Q|$.
Multiplication by $|Q|$ gives the claim. The supremum
$B_r=\sup_i|R_{i,r}a_l|$ has the same oscillation bound, as
$|B_r(x)-B_r(x')|\le\sup_i|R_{i,r}a_l(x)-R_{i,r}a_l(x')|$.
For every $x\in Q$, averaging $B_r(x)\le B_r(y)+C$ over $y\in Q$
and then integrating in $x$ against $\nu|_Q$ yields
\[
 \int_Q B_r\,\dd\nu
 \le\frac{\nu(Q)}{|Q|}\int_Q B_r\,\dm+C\nu(Q).
\]
The pointwise comparison also covers atoms of $\nu$ at the endpoints
of the half-open arcs. Since $\sum_{Q\in\cP}\nu(Q)=1$, the errors
sum to at most $C$. Using \eqref{eq:smoothing-R} and the definition
of $w$, we conclude that
\[
 \begin{aligned}
 \int_\T R^*a_l\,\dd\nu
   &\le C+\int_\T B_r\,\dd\nu
       \le C'+\sum_{Q\in\cP}\frac{\nu(Q)}{|Q|}\int_Q B_r\,\dm\\
   &\le C'+\|B_r\|_2\|w\|_2
       \le C'+C''\|a_l\|_2\sqrt t\le C'''.
 \end{aligned}
\]
We used \eqref{eq:poisson-max} and
$\|a_l\|_2^2\le\int a_l\,\dm=m(E_l)\le C/t$. Subadditivity of $R^*$
and summation over $l$ give the second bound of \eqref{eq:tested}.

\subsection{One function for all points}
\begin{proof}[Completion of the proof of Lemma~\ref{lem:dual}]
For each pair $(\rho,\nu)$ we have constructed $a$ satisfying
\eqref{eq:tested}. To obtain a single $a$ satisfying \eqref{eq:dual},
we apply separation in a product of spaces of continuous functions.
Fix the constants $c,C$ in \eqref{eq:tested} and consider the real Banach
space $C(T;\R)\times\CR$ with the maximum
of the two supremum norms. In it let $\mathcal O$ consist of all pairs
$(u,v)$ for which some smooth $a:\T\to[0,1]$ supported in
$\ol{B(y_0,h)}$ satisfies
\begin{equation}\label{eq:openconvex}
             u<\widetilde a|_T-cJ/2,\qquad v<2CJ-R^*a .
\end{equation}
The inequalities are pointwise on $T$ and $\T$, respectively.
For fixed $a$, $R_i a\to0$ uniformly as $i\to\infty$ because the
Fourier coefficients are absolutely summable. Thus $R^*a$ is the
uniform limit of finite maxima of continuous functions. The strict
inequalities have a uniform margin by compactness. Hence $\mathcal O$
is open. It is nonempty, and convex by real linearity of
$a\mapsto\widetilde a$ and convexity of $a\mapsto R^*a$.

If $(0,0)\notin\mathcal O$, Hahn--Banach separation of an open convex
set from a point and the Riesz representation theorem give finite real
Borel measures $\rho_0,\nu_0$ on $T,\T$, not both zero, such that
\[
               \int_T u\,\dd\rho_0+\int_\T v\,\dd\nu_0\le0
                  \qquad((u,v)\in\mathcal O).
\]
To check the sign of $\rho_0$, fix $(u,v)\in\mathcal O$ and a
continuous $\varphi:T\to[0,\infty)$. For every $\lambda>0$ the
pair $(u-\lambda\varphi,v)$ still belongs to $\mathcal O$. Hence
\[
 \lambda\int_T\varphi\,\dd\rho_0
 \ge\int_T u\,\dd\rho_0+\int_\T v\,\dd\nu_0 .
\]
Dividing by $\lambda$ and letting $\lambda\to\infty$ shows that
$\rho_0$ is nonnegative. The same argument in the second coordinate
gives $\nu_0\ge0$. For a smooth $a:\T\to[0,1]$ supported
in $\ol{B(y_0,h)}$, take each coordinate of \eqref{eq:openconvex}
equal to its upper bound minus $1/n$. Letting $n\to\infty$, we obtain
\[
 \int_T (\widetilde a-cJ/2)\,\dd\rho_0
   +\int_\T(2CJ-R^*a)\,\dd\nu_0\le0.
\]
Normalize each nonzero measure to have mass one, replacing a zero
measure by any probability measure on the same space. For the function
$a$ supplied by \eqref{eq:tested} for this pair, the left-hand side
is at least $(cJ/2)\rho_0(T)+CJ\nu_0(\T)>0$.
This contradiction shows $(0,0)\in\mathcal O$ and proves \eqref{eq:dual}
with $c_*=c/2$, $C_*=2C$.
\end{proof}

\section{Analytic polynomials with controlled partial sums}\label{sec:blocks}

We use Lemma~\ref{lem:dual} to construct an analytic polynomial $P$
with small supremum norm. On the compact set $T$, every real projection has a large
increment between two partial sums. Outside a prescribed open neighborhood
$U$, all prefix sums are
small. On the whole circle we bound them in terms of the prescribed
height and error, independently of the number of arcs needed to cover $T$.

\begin{prop}\label{prop:block}
There exists an absolute $C_1\ge1$ such that for every $b>0$ and
$0<\eps\le1$ there is an $\eta>0$ with the following property.
Suppose $T\subseteq U\subsetneq\T$ form a pair of density at most
$\eta$ as in \eqref{eq:density}. For every $q\in\N$ there are
$L\in\N$ and an analytic polynomial $P$ with frequencies in
$[q,q+L)\cap\Z$ such that, with the notation \eqref{eq:prefix},
\begin{align}
  \|P\|_{C(\ol\D)}&\le\eps,\label{eq:block-end}\\
  \max_{q\le v\le q+L}|P_{q,v}(x)|
      &\le\begin{cases}
          \eps,&x\notin U,\\
          C_1 b+\eps,&x\in U ,
            \end{cases}\label{eq:block-max}\\
  \max_{q\le u<v\le q+L}|\Re(\omega P_{u,v}(x))|
      &\ge b\qquad(x\in T,\ \omega\in\U).\label{eq:block-hit}
\end{align}
If $T$ stays a prescribed distance from $\T\setminus U$, we can also
control the $2$-variation off $U$. More precisely, for $0<\rho<1/4$
there is a $\delta>0$ depending only on $b,\eps,\rho$
such that the same conclusions and
\begin{equation}\label{eq:block-var}
    V_2\big((P_{q,v}(x))_v;[q,q+L]\cap\Z\big)\le\eps
                                      \qquad(x\notin U)
\end{equation}
hold whenever $T$ is compact, $U\subsetneq\T$ is open,
$\dist(T,\T\setminus U)\ge\rho$ and $m(T)\le\delta$.
\end{prop}

\subsection{Selecting a finite family of arcs}
Our first goal is to cover $T$ by finitely many closed arcs $\ol I$
such that Lemma~\ref{lem:dual} applies to $T\cap\ol I$ on each arc.
We also need bounded overlap after enlarging the arcs.
If $T=\varnothing$, take a zero polynomial of length one. Otherwise
$T\subseteq U$ is at positive distance from the closed complement.
Take maximal half-open dyadic arcs $I$ satisfying
\[
          \dist(\ol I,\T\setminus U)\ge16h_I,\qquad h_I=|I| .
\]
They cover $U$ because every point of $U$ lies in sufficiently short
eligible arcs. They are disjoint by dyadic nesting, and $h_I\le1/32$
since any point is at distance at most $1/2$ from the nonempty
complement. The dyadic parent, of length $2h_I$, failed the condition.
Thus every $x\in\ol I$ satisfies
\begin{equation}\label{eq:Whitney}
      16h_I\le\dist(x,\T\setminus U)\le32h_I+2h_I=34h_I .
\end{equation}
Keep only those arcs for which $T_I=T\cap\ol I\ne\varnothing$.
Since $h_I\ge\dist(T,\T\setminus U)/34$, only finitely many remain.
They still cover $T$ by their closures.

With $y_I$ the center of $I$, put $I^+=B(y_I,4h_I)$. Then
\begin{equation}\label{eq:overlap}
          \sum_I h_I\le1,\qquad I^+\subset U,\qquad
                      \sum_I\ind_{I^+}\le30 .
\end{equation}
In fact, if $x\in I^+$, the distance from $x$ to $\T\setminus U$ is
between $12h_I$ and $38h_I$ by \eqref{eq:Whitney}. At most three
dyadic lengths are possible at $x$. For any one length, the centers
are spaced by at least $h_I$ and lie within $4h_I$ of $x$, giving
at most nine centers.

Choose for the moment $J\in\N$ and use $\delta_J$ from
Lemma~\ref{lem:dual}. We need
\begin{equation}\label{eq:smallTI}
                         m(T_I)\le\delta_J h_I\qquad\text{for all }I.
\end{equation}
For the first version of the proposition take $\eta=\delta_J/40$.
There is an arc of length at most $35h_I$ containing $\ol I$ and a
point of $\T\setminus U$, by joining $\ol I$ to a nearest complement
point and using \eqref{eq:Whitney}. If the length reaches one we use
$\T$. Thus $m(T_I)\le35h_I\eta$, proving \eqref{eq:smallTI}.
For the second version $h_I\ge\rho/34$, so
$\delta=\delta_J\rho/34$ suffices. It remains to specify $J$ in
advance of $T,U$.

\subsection{A polynomial on each selected arc}
For each selected arc $I$, apply Lemma~\ref{lem:dual} to $\ol I$
and $T_I$ to obtain a smooth function $a_I:\T\to[0,1]$.
Recall $c_*,C_*$ from \eqref{eq:dual} and $\kappa_0$ from
\eqref{eq:three-phase}. Define
\begin{equation}\label{eq:F-local}
       B=\frac{2b}{c_*\kappa_0},\qquad
       \alpha=B/J,\qquad
       F_I(z)=-2\ii\alpha\sum_{k=1}^\infty\wh a_I(k)z^k
                                      \quad(z\in\ol\D).
\end{equation}
Smoothness of $a_I$ gives absolute uniform convergence.
Since $a_I$ is real, $2\Re R_0a_I=a_I+\wh a_I(0)$, and
$F_I=-2\ii\alpha(R_0a_I-\wh a_I(0))$ on the circle. Consequently
\begin{align}
 \Re F_I(e(x))&=\alpha\widetilde a_I(x)\ge c_*B
                                           &&(x\in T_I),\label{eq:largeRe}\\
 \Im F_I(e(x))&=\alpha(\wh a_I(0)-a_I(x)) &&(x\in\T).\label{eq:smallIm}
\end{align}
For all $n\ge0$,
\[
 \begin{aligned}
 S_nF_I(x)&=-2\ii\alpha
      \big(e(x)R_1 a_I(x)-e((n+1)x)R_{n+1}a_I(x)\big),\\
           \|S_n F_I\|_\infty&\le4\alpha\|R^*a_I\|_\infty\le4C_*B .
 \end{aligned}
\]
If $x\notin I^+$, then $d(x,y)\ge3h_I$ on $\supp a_I$.
Using the geometric sum inside the integral gives
\begin{equation}\label{eq:farFI}
 \begin{aligned}
 |S_nF_I(x)|
   &\le 2\alpha\int_{\supp a_I}
            \left|\sum_{k=1}^ne(k(x-y))\right|\,\dm(y)\\
   &\le 2\alpha\int_{\supp a_I}\frac{\dm(y)}{2d(x,y)}
             \le C\alpha ,
 \end{aligned}
\end{equation}
since the support has length at most $2h_I$. In addition,
$0\le\wh a_I(0)\le2h_I$, so \eqref{eq:smallIm} bounds
$|\Im F_I|$ by $\alpha$ everywhere and by $2\alpha h_I$ off $I^+$.

To prove \eqref{eq:block-var}, we first bound the $2$-variation of $(S_nF_I(x))_{n\ge0}$ off $I^+$.
For fixed $x\notin I^+$ use \eqref{eq:abelkernel} at index $n+1$ and
pass to the limit in the radius, as the denominator is separated
from zero on $\supp a_I$. For every $n\in\N_0$ we obtain
\[
 F_I(e(x))-S_nF_I(x)=
    -2\ii\alpha e((n+1)x)
        \int_\T e(-(n+1)y)\frac{a_I(y)}{1-e(x-y)}\,\dm(y).
\]
The integrals are Fourier coefficients in $y$ of a single $L^2$
function, with the quotient defined as zero near $x$. Bessel's inequality
gives
\begin{equation}\label{eq:far-Bessel}
 \sum_{n\ge0}|F_I(e(x))-S_nF_I(x)|^2
 \le4\alpha^2\int_\T \frac{|a_I(y)|^2}{|1-e(x-y)|^2}\,\dm(y)
 \le C\alpha^2/h_I .
\end{equation}
Here we used $|1-e(x-y)|\ge4d(x,y)$ and integrated only on the support.
For any complex sequence $(z_n)_{n\ge0}$, $z\in\C$ and integers $0\le n_0<\cdots<n_s$,
\[
   \sum_{i=1}^s |z_{n_i}-z_{n_{i-1}}|^2
       \le2\sum_{i=1}^s(|z_{n_i}-z|^2+|z_{n_{i-1}}-z|^2)
       \le4\sum_{n\ge0}|z_n-z|^2 .
\]
Hence $V_2((S_nF_I(x))_{n\ge0})\le C\alpha h_I^{-1/2}$ outside $I^+$.

\subsection{Translation to positive frequencies}
The real part of $F_I$ is large on $T_I$ and its imaginary part is
small everywhere. We truncate $F_I$ to a polynomial $Q$ and shift
$Q-\ol Q$ into positive frequencies. The prefix ending just before
the middle frequency contains only the reflected terms, so its modulus
is $|Q|$. After the remaining frequencies have been included, the
modulus is $2|\Im Q|$. Taking three copies will allow us to select
a large increment for any real projection.

Choose $M\in\N$, depending on the arc and its function, so large that
$Q=S_M F_I$ satisfies
\[
              \|Q-F_I\|_\infty<\min\{c_* B/2,\alpha h_I\}.
\]
Write $Q(z)=\sum_{k=1}^M c_k z^k$, $Q_v(z)=\sum_{k=1}^v c_kz^k$
for $0\le v\le M$. Thus $Q_0=0$.
Starting at the first unused frequency $q'\in\N$, let
$D_0=2M+1$, $p_i=q'+iD_0$ for $i=0,1,2$. Use the three consecutive
polynomials
\begin{equation}\label{eq:reflection}
      B_i(z)=\omega_i z^{p_i+M}\big(Q(z)-\ol{Q(z)}\big)
         \quad(z\in\U),\qquad (\omega_0,\omega_1,\omega_2)=(1,1,\ii).
\end{equation}
Indeed the coefficients of $B_i$ at $p_i+M-k$ and $p_i+M+k$ are
$-\omega_i\ol{c_k}$ and $\omega_i c_k$ for $1\le k\le M$.
The coefficient at $p_i+M$ is zero. These are analytic polynomials with
frequencies in $[p_i,p_i+D_0)\cap\Z$.
For $z=e(x)$, the first $l$ frequencies, $0\le l\le M$, correspond
to $k=M,M-1,\dots,M-l+1$ in the reflected coefficients. Their
unreflected sum is $Q(z)-Q_{M-l}(z)$. Passing the middle frequency
includes all $M$ reflected terms, after which the next $l$ terms
give $Q_l(z)$ up to the common factor $\omega_i z^{p_i+M}$. Hence
\begin{equation}\label{eq:reflect-prefix}
 \begin{aligned}
 (B_i)_{p_i,p_i+l}(x)
  &=-\omega_i z^{p_i+M}\ol{Q(z)-Q_{M-l}(z)},\\
 (B_i)_{p_i,p_i+M+1+l}(x)
  &=\omega_i z^{p_i+M}\big(Q_l(z)-\ol{Q(z)}\big).
 \end{aligned}
\end{equation}
The two middle prefix sums agree since the coefficient at $p_i+M$
vanishes. On $T_I$ we have $|Q|\ge c_*B/2$ by
\eqref{eq:largeRe}. For any $\omega\in\U$, multiply the middle values
by $\omega$ and apply \eqref{eq:three-phase} with
\[
     \alpha_0=-\omega z^{q'+M}\ol{Q(z)}/|Q(z)|,\qquad
     \beta_0=z^{D_0}.
\]
For each $x\in T_I$ and $\omega\in\U$, it follows that
\[
 \max_{0\le i\le2}
 |\Re(\omega(B_i)_{p_i,p_i+M}(x))|\ge\kappa_0c_*B/2=b.
\]

For the upper bounds, $Q_l=S_lF_I$ for $0\le l\le M$.
By the two formulas \eqref{eq:reflect-prefix}, all prefixes of each
$B_i$ have modulus at most $CB$ on $\T$ and at most $C\alpha$ off
$I^+$, by \eqref{eq:farFI}. The full polynomial satisfies the stronger
bound
\begin{equation}\label{eq:completed}
 |B_i(e(x))|=2|\Im Q(e(x))|
       \le C\alpha\big(\ind_{I^+}(x)+h_I\big).
\end{equation}
This uses \eqref{eq:smallIm} and the approximation within $\alpha h_I$.
For $x\notin I^+$, we estimate the variation of the prefixes of
$B_i$ by splitting the list at the middle frequency. The first line of
\eqref{eq:reflect-prefix} is a translation, conjugation and rotation of
the reversed list $(Q_l(z))_{l=0}^M$. The second line gives a rotation
and translation of the forward list. These operations preserve variation,
and repeating the middle value adds zero. Thus \eqref{eq:sumvar}
and the estimate following \eqref{eq:far-Bessel} give
\[
 \begin{aligned}
 V_2\big(((B_i)_{p_i,v}(x))_v;[p_i,p_i+D_0]\cap\Z\big)
 &\le 2V_2\big((Q_l(z))_{l=0}^M;[0,M]\cap\Z\big)\\
 &\le C\alpha h_I^{-1/2}.
 \end{aligned}
\]

\begin{proof}[Completion of the proof of Proposition~\ref{prop:block}]
Order the finitely many arcs arbitrarily. Starting at $q$, concatenate
the three polynomials \eqref{eq:reflection} for each arc, updating $q'$
to the next unused frequency. Denote the sum by $P$ and the sum of the
lengths of its frequency intervals by $L$. At each point $x$, by
\eqref{eq:completed} and \eqref{eq:overlap} the sum of the absolute
values of all complete polynomials in this list is at most
\[
               C\alpha\left(\sum_I\ind_{I^+}(x)+\sum_I h_I\right)
                     \le C'\alpha .
\]
Each $P_{q,v}$ is a sum of complete polynomials and at most one
partial sum of the next polynomial. This last prefix has modulus at most $CB$ everywhere
and at most $C\alpha$ outside $U$. The full sum has norm at most
$C'\alpha$ on the closed disc by the maximum modulus principle.
At each $x\in T$ at least one $T_I$ contains $x$. Taking the difference
of the two partial sums at the start and middle of the selected
$B_i$ cancels every earlier polynomial and gives \eqref{eq:block-hit}.

All constants multiplying $\alpha$ and $B$ are absolute. For the first
version choose $J$ so large that the total required multiple of
$\alpha=B/J$ is at most $\eps$. Then $\eta=\delta_J/40$ works for
every pair, and $C_1$ in \eqref{eq:block-max} absorbs the absolute
multiple of $B/b$. In the second version, by \eqref{eq:sumvar} and
$h_I\ge\rho/34$ the $2$-variation of the prefix sums at any $x\notin U$
is at most
\[
          C\alpha\sum_I h_I^{-1/2}
       \le C\alpha(34/\rho)^{3/2}\sum_I h_I
       \le C\alpha(34/\rho)^{3/2}.
\]
Choose $J$ still larger so that this is at most $\eps$, and then take
$\delta=\delta_J\rho/34$. This fixes the mass requirement using only
$b,\eps,\rho$, as asserted.
\end{proof}

\subsection{Approximating a disc by prefix sums}
We will need large values with specified phases, even after previously
chosen frequencies have shifted a polynomial by an arbitrary power of
$z$. We use a finite set of rotations chosen independently of the shift. For $\tau>0$, a subset $N$ of
a metric space $(X,d)$ is a $\tau$-net of $X$ if for each $x\in X$
there exists $y\in N$ with $d(x,y)<\tau$.

\begin{lem}\label{lem:net}
For every $\delta>0$ there are $H\in\N$ and
$\omega_0,\ldots,\omega_{H-1}\in\U$ such that
\[
       \min_{0\le j<H}|\omega_j\lambda^j-\theta|<\delta
                   \qquad(\lambda,\theta\in\U).
\]
\end{lem}
\begin{proof}
Take $m_0\in\N$ so that the $m_0$th roots of unity form a
$\delta/2$-net of $\U$ in Euclidean distance. Let
$\lambda_0,\ldots,\lambda_{p-1}$ be a finite $\delta/(2m_0)$-net
of $\U$ and set
\[
 H=p m_0,\qquad
 \omega_{i m_0+t}=e(t/m_0)\lambda_i^{-t}
                 \quad(0\le i<p,\ 0\le t<m_0).
\]
For any $\lambda\in\U$ fix $i$ with
$|\lambda-\lambda_i|<\delta/(2m_0)$. For $0\le t<m_0$ the difference
between $\omega_{i m_0+t}\lambda^{i m_0+t}$ and
$\lambda^{i m_0}e(t/m_0)$ has modulus
$|\lambda^t-\lambda_i^t|\le t|\lambda-\lambda_i|<\delta/2$.
The latter rotated roots already form a $\delta/2$-net.
\end{proof}

\begin{cor}\label{cor:disc-net}
There is an absolute $C_2\ge1$ such that for $A\ge1$ and
$0<\eps,\tau\le1$ one can choose $\eta=\eta(A,\eps,\tau)>0$
as follows. For every pair $T\subseteq U\subsetneq\T$ of density at
most $\eta$ and every $q\in\N$ there is an analytic polynomial $P$
on a frequency interval $[q,q+L)$, $L\in\N$, satisfying
\begin{equation}\label{eq:net-bounds}
 \begin{aligned}
  \|P\|_{C(\ol\D)}&\le\eps,\\
  \max_{q\le v\le q+L}|P_{q,v}(x)|
    &\le\begin{cases}\eps,&x\notin U,\\ C_2 A+\eps,&x\in U,\end{cases}\\
  \min_{q\le v\le q+L}|P_{q,v}(x)-w|
    &<\tau\quad(x\in T,\ w\in\C,\ |w|\le A).
 \end{aligned}
\end{equation}
For given $0<\rho<1/4$ there is also a number
$\Delta(A,\eps,\tau,\rho)>0$ such that
\eqref{eq:net-bounds} and \eqref{eq:block-var} hold for compact
$T\subseteq U\subsetneq\T$ with $U$ open,
$\dist(T,\T\setminus U)\ge\rho$ and $m(T)\le\Delta(A,\eps,\tau,\rho)$.
\end{cor}
\begin{proof}
We will concatenate $pH$ scaled and rotated copies of one polynomial.
We first choose $p$ and $H$ in terms of $A,\tau$ alone. This allows
us to apply Proposition~\ref{prop:block} with an error small enough
for the entire sum.

Set $C_2=2C_1+1$, $\delta=\tau/(8C_2 A)$.
Take $s_1,\ldots,s_p$ forming a $\delta$-net of $[0,1]$, and use
Lemma~\ref{lem:net} with this $\delta$. Put
\[
                   \eps'=\frac{\min\{\eps,\tau/4\}}{pH}.
\]
For the desired $\eta$ or $\Delta$ take the corresponding threshold
of Proposition~\ref{prop:block} with $2A,\eps'$ and, in the second
case, $\rho$. Let $B$ be the polynomial supplied there, on $[q,q+D_0)$,
and let $Z_u(x)=B_{q,q+u}(x)$ for $0\le u\le D_0$.
For every $x\in T$, \eqref{eq:block-hit} with $\omega=1$ gives two
prefixes differing in real part by at least $2A$ in absolute value.
Thus one prefix satisfies
\begin{equation}\label{eq:net-height}
           A\le |Z_u(x)|\le2C_1 A+\eps'\le C_2 A.
\end{equation}

In lexicographic order of $1\le i\le p$, $0\le j<H$, concatenate
the $pH$ polynomials
\[
          s_i\omega_j z^{((i-1)H+j)D_0}B(z).
\]
They occupy consecutive intervals of length $D_0$. Put $P$ equal to
their sum. Each complete copy has supremum norm at most $\eps'$,
so $\|P\|_\infty\le pH\eps'$. A prefix has modulus at most $pH\eps'$
outside $U$, since at most $pH-1$ complete copies precede the current
one. Everywhere else the last prefix contributes at most $C_2 A$.
In the second version, translations of the frequency interval multiply
the prefix list at a fixed point by a unit scalar. Thus \eqref{eq:sumvar}
bounds the total variation of order two off $U$ by $pH\eps'\le\eps$.

For $x\in T$ take $u$ as in \eqref{eq:net-height} and put $\zeta=e(x)$.
The contribution from the current copy after $u$ frequencies is
\[
        s_i\omega_j(\zeta^{D_0})^j\zeta^{(i-1)HD_0}Z_u(x).
\]
For $0<|w|\le A$, the ratio $|w|/|Z_u(x)|$ lies in $[0,1]$ by
\eqref{eq:net-height}. Choose $i$ so that $s_i$ is within $\delta$
of this ratio. The factor $\zeta^{(i-1)HD_0}$ is now fixed. Put
\[
 \lambda=\zeta^{D_0},\qquad
 \theta=\frac{w}{|w|}\,\frac{|Z_u(x)|}{\zeta^{(i-1)HD_0}Z_u(x)} .
\]
Lemma~\ref{lem:net} gives $j$ with $|\omega_j\lambda^j-\theta|<\delta$.
Separating the errors in phase and radius gives
\[
 \begin{aligned}
 &\big|s_i\omega_j\lambda^j\zeta^{(i-1)HD_0}Z_u(x)-w\big|\\
 &\quad\le s_i|Z_u(x)|\,|\omega_j\lambda^j-\theta|
           +\bigl|s_i\,|Z_u(x)|-|w|\bigr|
 \le 2\delta C_2 A .
 \end{aligned}
\]
Earlier completed copies contribute at most
$pH\eps'\le\tau/4$. The total error is bounded by
$2\delta C_2 A+\tau/4<\tau$. For $w=0$ use the empty prefix.
This proves \eqref{eq:net-bounds}.
\end{proof}

\section{Prescribing the exceptional sets in the disc algebra}\label{sec:realize}

We first realize $D$ by a function with uniformly bounded Taylor
partial sums. To prescribe $\UD(F)=K\subseteq D$, choose open sets
$O_k\downarrow K$. We interleave a second family of polynomials
whose prefix sums approximate every value in the disc of radius $k$ on suitable
compact subsets of $O_k$ and are small off $O_k$. If only $K$ is
prescribed, a simpler covering argument suffices.

For a sequence $(z_n)$ in a compact metric space, let $\clust_n z_n$
be the set of limits of subsequences with indices tending to infinity.
It is closed since it equals the intersection of the closures of the
tails. For complex sequences we use the Riemann sphere
$\wh\C=\C\cup\{\infty\}$, where convergence to $\infty$ means that the
moduli tend to infinity. For real sequences we use the compactified
line $[-\infty,+\infty]$ with its two separate ends.

For convergence on $\ol\D$ we identify $S_nF$ with the polynomial
$z\mapsto\sum_{k=0}^n\wh F(k)z^k$. In this section we may prescribe
$a\in\N_0$, an analytic polynomial
$P$ of degree at most $a$, and $\eps>0$. The constructed $F\in\AD$
will satisfy
\begin{equation}\label{eq:analytic-head}
     S_aF=P,\qquad \|F-P\|_{C(\ol\D)}<\eps,
     \qquad S_{n_j}F\longrightarrow F\ \text{uniformly on }\ol\D
\end{equation}
for some strictly increasing integers $n_j$. The orders $n_j$ are the
ends of the successive intervals, as in \eqref{eq:join}.

\subsection{Uniformly bounded Taylor sums with prescribed divergence set}
Let $D$ satisfy Definition~\ref{def:array}. Put
$s=\min\{1,\eps\}/10$, fix a bijection $\iota:\N^2\to\N$ and set
\[
         b_r=2^{-r}s/C_1,\qquad
         e_{r,j}=s\,2^{-\iota(r,j)} ,
\]
where $C_1$ is the constant of Proposition~\ref{prop:block}.
Choose the density bounds $\eta_{r,j}$ for that proposition with
$b_r,e_{r,j}$ and \emph{then} use \eqref{eq:array} to obtain
$T_{r,j},U_{r,j}$. Replace whole-circle open sets by empty pairs as
in Proposition~\ref{prop:sandwich}. Enumerate the indices
$(r,j)\in\N^2$ once each, even when different indices give identical
sets. For each $(r,j)$ take $q$ to be the first unused frequency,
starting at $a+1$. Proposition~\ref{prop:block} gives
a polynomial $B_{r,j}$ with first available frequency $q$. For each
$x\in\T$ and each prefix indexed by $v$,
\begin{equation}\label{eq:small-increment}
 \|B_{r,j}\|_\infty\le e_{r,j},\qquad
 |(B_{r,j})_{q,v}(x)|\le e_{r,j}+s\,2^{-r}\ind_{U_{r,j}}(x).
\end{equation}

For $x\notin D$ we claim that
$\max_v |(B_{r,j})_{q,v}(x)|\to0$ along this enumeration.
Given $\delta>0$, choose $r_0$ with $s2^{-r}<\delta$ for $r>r_0$.
Only finitely many pairs with $r\le r_0$ satisfy $x\in U_{r,j}$.
Since $\sum_{r,j}e_{r,j}=s$, \eqref{eq:small-increment} gives
$\limsup\max_v |(B_{r,j})_{q,v}(x)|\le\delta$ along the enumeration.
For $x\in D$ fix a row $r$ with $x\in T_{r,j}$ for infinitely many
$j$. For each such $j$ and every $\omega\in\U$ there are two orders,
both in the interval for $B_{r,j}$ or at its initial boundary, at
which the real projection of the partial sum changes by at least $b_r$
in absolute value. This follows from \eqref{eq:block-hit} and
\eqref{eq:join}. The orders may depend on $\omega$ and $x$, whereas the
polynomial and the lower bound do not.

If only $D$ is prescribed, concatenate just these polynomials after
frequency $a$, leaving $P$ as the initial sum. By \eqref{eq:join} their
sum together with $P$ defines $F\in\AD$ satisfying
\eqref{eq:analytic-head}. At every $n\ge a$,
\begin{equation}\label{eq:uniform-head}
              \|S_nF-P\|_\infty
                 \le\sum_{r,j}e_{r,j}+\sup_r s2^{-r}<\eps .
\end{equation}
In this estimate $e_{r,j}$ for the current interval is counted just
once. The prefix bounds off $D$ give convergence there. The increments
on $D$ violate the Cauchy criterion for every real projection and hence
for the complex sequence. This proves the uniform assertion of
Theorem~\ref{thm:disc}.

\subsection{Cluster sets of Taylor partial sums}
We record the limiting argument used in both remaining constructions.
Consider a sum as in \eqref{eq:join} with initial polynomial $P$, and
fix $x\in\T$ with $|S_{q_j-1}F(x)|\le M_0$ for all $j$ and some
$M_0<\infty$. Suppose that there are distinct intervals indexed by
arbitrarily large integers $k$, in which the prefixes at $x$ approximate
every point of the closed disc of radius $k$ within $2^{-k}$ as in
\eqref{eq:net-bounds}. Then
\begin{equation}\label{eq:clusters}
 \clust_n S_nF(x)=\wh\C,\qquad
 \clust_n S_n(\Re(\omega F))(x)=[-\infty,+\infty]\quad(\omega\in\U).
\end{equation}
To see this, pass to intervals with both $k$ and the starting orders
strictly increasing, which is possible since each bounded range of
orders contains finitely many intervals. For a fixed $w\in\C$ use $k>|w|+M_0$.
In an interval $[q,q+L)$ with this index $k$ and polynomial $P_j$,
\[
 \begin{aligned}
       |w-S_{q-1}F(x)|&\le |w|+M_0<k,\\
       \min_{q\le v\le q+L}|S_{v-1}F(x)-w|
        &=\min_{q\le v\le q+L}
          |(P_j)_{q,v}(x)-(w-S_{q-1}F(x))|<2^{-k}.
 \end{aligned}
\]
Thus a Taylor sum is within $2^{-k}$ of $w$. These orders tend to infinity, so
all finite values are cluster points, and closedness gives $\infty$.
For $\omega\in\U$ and $t\in\R$ take $w=t\ol\omega$ and use
\eqref{eq:projection}. Every real value is then a cluster point of the
projected sums. Their closed cluster set in the compactified real line
contains both infinities.

\subsection{Prescribing the pair}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:disc}]
Let $D$ satisfy the arc density condition and let $K\subseteq D$ be
a $G_\delta$ in $\T$. The case $K=\varnothing$ was handled in
\eqref{eq:uniform-head}. For $K\ne\varnothing$ we keep the pairs
$(T_{r,j},U_{r,j})$, the heights $b_r$ and the errors $e_{r,j}$ used
in \eqref{eq:small-increment}. We introduce a second family to force
unboundedness on $K$. We choose the frequencies of both families
only after specifying their combined order.

Take proper open sets $O_k\downarrow K$. For integers $1\le k\le j$
fix
\[
      e'_{k,j}=s\,2^{-k-j},\qquad
      \eta'_{k,j}=\eta(k,e'_{k,j},2^{-k}),\qquad
      \eta_j=\frac1{2j}\min_{1\le k\le j}\eta'_{k,j},
\]
using Corollary~\ref{cor:disc-net}. Proposition~\ref{prop:sandwich}
gives pairs $(T_j,U_j)$ of density at most $\eta_j$, with $U_j$ proper,
such that
$K\subseteq\limsup_j T_j\subseteq\limsup_j U_j\subseteq D$.
Recall that $d_{O_k}(x)=\dist(x,\T\setminus O_k)$. For each
$1\le k\le j$ put
\begin{equation}\label{eq:large-clip}
  T'_{k,j}=T_j\cap\{d_{O_k}\ge1/j\},\qquad
  U'_{k,j}=U_j\cap\{d_{O_k}>1/(2j)\}.
\end{equation}
By Lemma~\ref{lem:clip}, the density is at most
$2j\eta_j\le\eta'_{k,j}$. To track the dependence on the indices, suppose that
$j=\iota(r,l)$ in Proposition~\ref{prop:sandwich}. The original density bound in
row $r$, column $l$ is
\[
       \frac{\eta_j}{2l}=\frac{1}{4jl}\min_{1\le u\le j}\eta'_{u,j}.
\]
The first application of Lemma~\ref{lem:clip} multiplies this bound
by $2l$, and the restriction in \eqref{eq:large-clip} multiplies the
result by $2j$. Thus for any prescribed first frequency $q$,
Corollary~\ref{cor:disc-net} supplies a polynomial $B'_{k,j}$ satisfying
\begin{equation}\label{eq:large-increment}
  \|B'_{k,j}\|_\infty\le e'_{k,j},\qquad
    |(B'_{k,j})_{q,v}(x)|\le e'_{k,j}+C_2 k\ind_{U'_{k,j}}(x)
\end{equation}
for every prefix, with the approximation property of
\eqref{eq:net-bounds} on $T'_{k,j}$ for $A=k$, $\tau=2^{-k}$.

Interleave the two lists of index pairs, starting at $a+1$. Construct
each $B_{r,j}$ or $B'_{k,j}$ with $q$ equal to the next unused frequency
in this combined order. If $T_{r,j}$ or $T'_{k,j}$ is empty, we use the zero polynomial
on an interval of length one. Since
\[
          \sum_{r,j}e_{r,j}+\sum_{j\ge1}\sum_{k=1}^je'_{k,j}\le2s,
\]
\eqref{eq:join} defines $F\in\AD$ satisfying \eqref{eq:analytic-head},
with all starting values bounded by $M_0=\|P\|_\infty+2s$.
We now distinguish the three possible locations of $x$.

If $x\notin D$, then $\max_v|(B_{r,j})_{q,v}(x)|\to0$ along the
enumeration by the argument following \eqref{eq:small-increment}.
There are only finitely many
$j$ with $x\in U_j$, each giving at most $j$ intervals. In all other
intervals of the second family, \eqref{eq:large-increment} bounds every
prefix by $e'_{k,j}$. Thus the largest prefixes of both families tend
to zero at $x$. The last line of \eqref{eq:join} gives convergence to
$F(e(x))$.

If $x\in D\setminus K$, take $k_x$ with $x\notin O_k$ for $k>k_x$.
Only $k\le k_x$ can contribute the second term on the right of
\eqref{eq:large-increment}, which is then at most $C_2k_x$.
Adding the starting value to the current prefix and using
\eqref{eq:small-increment} for the first family gives
\[
 \sup_{n\ge a}|S_nF(x)|\le M_0+s+\max\{s/2,C_2 k_x\}.
\]
For a fixed row $r$ with $x\in\limsup_j T_{r,j}$,
the polynomials $B_{r,j}$ still give infinitely many changes of size
at least $b_r$ in every projection.
Earlier completed intervals cancel in these differences. We obtain
bounded divergence for $F$ and all its projections.

If $x\in K$, for each fixed $k$ we have $d_{O_k}(x)>0$ and
$x\in T_j$ for infinitely many $j$. For infinitely many such $j\ge k$
the condition $d_{O_k}(x)\ge1/j$ holds. Thus for each fixed $k$,
infinitely many $j$ give $x\in T'_{k,j}$ by \eqref{eq:large-clip}.
Starting with $k=1$, choose one such interval for each successive
$k$, always beyond the last interval chosen. Its prefixes approximate
the disc of radius $k$ within $2^{-k}$, and its starting value is
bounded by $M_0$. These are exactly the hypotheses used to obtain
\eqref{eq:clusters}. In particular the sums are unbounded at $x$ in
every real projection.
\end{proof}

\subsection{Prescribing only unboundedness}
When we prescribe only $\UD(F)$, the sums need only remain bounded
off this set. We can therefore use one open neighborhood $O$ for
infinitely many compact sets $T_j$.

\begin{lem}\label{lem:cover}
Let $E$ have measure zero and $E\subseteq O\subsetneq\T$, $O$ open.
Given any positive numbers $\eta_j$, $j\in\N$, there exist compact
$T_j\subseteq O$ with
\[
     E\subseteq\bigcup_{j\ge1}T_j,\qquad
            m(I\cap T_j)\le\eta_j|I|\quad(I\not\subseteq O)
\]
for every positive-length arc $I$.
\end{lem}
\begin{proof}
Use a bijection $\iota:\N^2\to\N$. For $l\in\N$ let
$E_l=E\cap\{d_O\ge1/l\}$. We cover this set with the indices
$\iota(l,j)$, $j\ge1$. Put $\epsilon_j=\eta_{\iota(l,j)}/(2l)$.
By outer regularity choose an open $V$ with
\[
      E_l\subseteq V\subseteq\{d_O>1/(2l)\},\qquad m(V)<\epsilon_1.
\]
Let $L_0=\varnothing$ and choose increasing compact sets
$L_j\subseteq V$ exhausting $V$ such that
$m(V\setminus\intr L_j)<\epsilon_{j+1}$. For instance take
$L_j=\{x:d_V(x)\ge1/N_j\}$ for sufficiently rapidly increasing
integers $N_j$. The sets with $d_V>1/N_j$ lie in their interiors and
exhaust $V$. For $V=\varnothing$ take empty sets. Define
$T_{\iota(l,j)}=L_j\setminus\intr L_{j-1}$. They are compact, cover
$V$, and each has measure less than $\epsilon_j$. Any arc meeting
one of them and the complement of $O$ has length at least $1/(2l)$.
This proves the density bound. Finally $E=\bigcup_l E_l$ since each
point in $O$ has positive distance to its complement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:U}(i)]
Necessity follows from \eqref{eq:borel} and \eqref{eq:CH}.
Let $K$ be any null $G_\delta$ and choose proper open sets $O_k\downarrow K$.
Recall that $a\in\N_0$ and the polynomial $P$ of degree at most $a$
are fixed in \eqref{eq:analytic-head}. For $\eps>0$ take
$s=\min\{1,\eps\}/10$ as above and put $e_{k,j}=s2^{-k-j}$ for
$k,j\in\N$.
Use Lemma~\ref{lem:cover} for $E=K$, $O=O_k$ and the bounds
$\eta_j=\eta(k,e_{k,j},2^{-k})$. We obtain compact sets $T_{k,j}$
covering $K$ for each $k$, with each pair $(T_{k,j},O_k)$ eligible
for Corollary~\ref{cor:disc-net}.

Enumerate the indices $(k,j)\in\N^2$ once each and concatenate
the polynomials after the initial sum $P$ through degree $a$.
Their full norms sum to at most $s$ by \eqref{eq:net-bounds}.
Equation \eqref{eq:join} gives \eqref{eq:analytic-head} with starting
values bounded by $\|P\|_\infty+s$. For $x\in K$ and each $k\in\N$,
choose $j(k)\in\N$ with $x\in T_{k,j(k)}$. The pairs $(k,j(k))$
give distinct frequency intervals, so \eqref{eq:clusters} applies. If
$x\notin K$, choose $k_x\in\N$ with
$x\notin O_k$ for $k>k_x$. Then every prefix in a layer $k>k_x$ has
modulus at most $e_{k,j}$ at $x$, while for $k\le k_x$ each has
modulus at most $C_2 k_x+1$. It follows that
\[
        \sup_{n\ge a}|S_nF(x)|\le\|P\|_\infty+s+C_2k_x+1<\infty .
\]
For fixed $k\le k_x$, a point $x\in O_k\setminus K$ may lie in the
same open neighborhood for every $j$. Hence the estimate above
bounds the partial sums there without implying convergence.
By \eqref{eq:clusters} and \eqref{eq:projection},
$\UD(F)=\UD(\Re(\omega F))=K$ for all $\omega\in\U$. In particular
$\Re F\in\CR\subseteq L^p(\T;\R)$ realizes $K$ for every $1<p\le\infty$.
\end{proof}

\section{Conjugate series, null covers and two Cantor constructions}
\label{sec:examples}

We first apply Theorem~\ref{thm:disc} to a continuous real function
and its continuous conjugate. We then show that if a $G_\delta$ set
$E$ lies in a null $F_\sigma$, one can prescribe $D(F)=\UD(F)=E$
with finite $2$-variation at every point outside $E$. Our final
example gives the same conclusion for a set of Hausdorff dimension
zero that lies in no null $F_\sigma$.

\subsection{Simultaneous divergence of conjugate series}
For a real continuous function $u:\T\to\R$, a \emph{continuous conjugate}
is a continuous $v:\T\to\R$ with
\[
          \wh v(k)=-\ii\sgn(k)\wh u(k)\qquad(k\in\Z),
                         \qquad\sgn(0)=0 .
\]
In this normalization the mean of $v$ is zero.
A continuous conjugate $v$ exists if and only if $u$ is the real
part of some $F\in\AD$. Indeed the negative Fourier coefficients of $u+\ii v$
vanish, so its Fej\'er means are analytic polynomials. They converge
uniformly on $\T$, hence are uniformly Cauchy on $\ol\D$ by the maximum
modulus principle. Their limit has boundary values $u+\ii v$.
Conversely, if $u=\Re F$ for $F\in\AD$, write
$u=(F+\ol F)/2$. Vanishing of the negative coefficients of $F$ gives
$v=\Im F-\Im\wh F(0)$ by comparing coefficients.

If $u$ has a continuous conjugate $v$, the principal value of the
cotangent integral equals $v(x)$ at every $x\in\T$. For completeness, let $0<h<1/4$, $r=1-h$ and
\[
       Q_r(t)=2\sum_{k\ge1}r^k\sin(2\pi kt)
             =\frac{2r\sin(2\pi t)}{h^2+4r\sin^2(\pi t)} .
\]
Writing the sine as a difference of exponentials gives
$\wh Q_r(k)=-\ii\sgn(k)r^{|k|}$ for $k\in\Z$. Therefore
\[
 \wh{Q_r*u}(k)=-\ii\sgn(k)r^{|k|}\wh u(k)
              =r^{|k|}\wh v(k)=\wh{\mathsf P_r*v}(k),
\]
with $\mathsf P_r$ as in \sect{sec:analytic}. Both convolutions have
absolutely convergent Fourier series, so $Q_r*u=\mathsf P_r*v$.
This converges uniformly to $v$, since the Poisson kernel is a probability
density and its supremum outside any neighborhood of zero tends to zero.
On $|t|\le h$ we have $|Q_r(t)|\le C|t|/h^2$, and on $h<|t|\le1/2$,
\[
 |Q_r(t)-\cot(\pi t)|
        =|\cot(\pi t)|\,\frac{h^2}{h^2+4r\sin^2(\pi t)}
        \le C h^2/|t|^3 .
\]
Thus $Q_r(t)-\ind_{\{h<|t|\le1/2\}}\cot(\pi t)$ on $[-1/2,1/2]$ is odd,
has uniformly bounded $L^1$ norm and tends uniformly to zero away from
the origin. By oddness the integral of the difference of the two kernels
against the constant $u(x)$ vanishes. Thus for $0<h<\delta<1/4$,
\[
\begin{aligned}
 &\left|(Q_r*u)(x)-
              \int_{h<|t|\le1/2}u(x-t)\cot(\pi t)\,\dd t\right|\\
 &\qquad\le C\sup_{d(x,y)\le\delta}|u(x)-u(y)|+
             C\|u\|_\infty\int_\delta^{1/2}\frac{h^2}{t^3}\,\dd t\\
 &\qquad\le C\sup_{d(x,y)\le\delta}|u(x)-u(y)|+
             C\|u\|_\infty h^2/\delta^2.
\end{aligned}
\]
Letting first $h\downarrow0$ and then $\delta\downarrow0$ gives,
uniformly in $x$,
\[
             v(x)=\lim_{h\downarrow0}
                 \int_{h<|t|\le1/2}u(x-t)\cot(\pi t)\,\dd t .
\]

\begin{cor}\label{cor:conjugate}
Let $D,K\subseteq\T$. There exist a continuous $u:\T\to\R$ and a
continuous conjugate $v:\T\to\R$ with
$D(u)=D(v)=D$ if and only if $D$ satisfies the arc density condition.
One may also require $\sup_n\|S_n(u+\ii v)\|_\infty<\infty$.
If in addition to $D(u)=D(v)=D$ one prescribes
$\UD(u)=\UD(v)=K$ in place of the uniform bound, the exact condition
is that $D$ satisfy the arc density condition, $K\subseteq D$, and $K$
be a $G_\delta$ in $\T$.
\end{cor}
\begin{proof}
For necessity take $F=u+\ii v$. Convergence and boundedness of its
sums are equivalent to the respective properties for both coordinates.
For sufficiency, choose $F$ as in Theorem~\ref{thm:disc}, imposing
$a=0$ and $P=0$ in \eqref{eq:analytic-head}. Then $u=\Re F$ and
$v=\Im F$ are the projections corresponding to $\omega=1$ and
$\omega=-\ii$, and $v$ has mean zero.
\end{proof}

\subsection{Two ways to use null closed sets}
Every null $F_\sigma$ set $D$ satisfies Definition~\ref{def:array}.
Indeed, write $D=\bigcup_r L_r$ with $L_r$ compact and null. Take
$T_{r,j}=L_r$ and $U_{r,j}=\{x:d(x,L_r)<1/j\}$, using an empty pair
when $L_r$ is empty. Both limsups in row $r$ are $L_r$, and all
density bounds hold with left side zero. In particular all these sets
admit the uniform conclusion of Corollary~\ref{cor:conjugate}.

A different conclusion holds for a $G_\delta$ which is merely
\emph{contained} in a null $F_\sigma$. To state it, recall the cluster
property \eqref{eq:clusters} for all real projections and the
low-frequency requirements \eqref{eq:analytic-head}.

\begin{thm}\label{thm:hull}
Let $E$ be a $G_\delta$ in $\T$, contained in a null $F_\sigma$ set.
There is $F\in\AD$ with $D(F)=\UD(F)=E$, satisfying
\eqref{eq:clusters} on $E$ and
\begin{equation}\label{eq:quadratic-variation}
          V_2((S_nF(x))_{n\ge0})<\infty,\qquad
          S_nF(x)\to F(e(x))\qquad(x\notin E).
\end{equation}
The same convergence and variation conclusions hold for every real
projection with its own boundary values. For any prescribed $a,P,\eps$
as in \sect{sec:realize} we may impose \eqref{eq:analytic-head}.
\end{thm}

\begin{proof}
The construction uses a single sequence of compact sets with open
neighborhoods. We first explain the variation requirement in this
construction, then give the sequence for $E$.

For positive integers $n$ and $0<\rho<1/4$ let
\[
             \Delta_n(\rho)=\Delta(n,2^{-n},2^{-n},\rho)
\]
be the constant from Corollary~\ref{cor:disc-net}.
Suppose $T_n\subseteq U_n\subsetneq\T$, with $T_n$ compact,
$U_n$ open, and
\begin{equation}\label{eq:V2targets}
 \begin{gathered}
      E=\limsup_n T_n=\limsup_n U_n,\qquad 0<\rho_n<1/4,\\
      \dist(T_n,\T\setminus U_n)\ge\rho_n,\qquad
                          m(T_n)\le\Delta_n(\rho_n).
 \end{gathered}
\end{equation}
If $T_n=\varnothing$, then $\dist(T_n,\T\setminus U_n)=\infty$.
Choose $n_0$ with $\sum_{n\ge n_0}2^{-n}<\eps$. After the prescribed
polynomial through degree $a$, concatenate one interval for each
$n\ge n_0$ by the separated version of Corollary~\ref{cor:disc-net},
using the actual next frequency. The completed polynomials have
summable norms, so \eqref{eq:join} gives \eqref{eq:analytic-head}.
For each $x\in E$, infinitely many indices $n$ satisfy $x\in T_n$.
For each such $n$ and every $w\in\C$ with $|w|\le n$, some prefix
sum of the $n$th polynomial at $x$ lies within $2^{-n}$ of $w$. The starting
values of these intervals are bounded by $\|P\|_\infty+\eps$, giving
\eqref{eq:clusters} by the argument in \sect{sec:realize}.
For $x\notin E$ choose $n_x\ge n_0$ so that $x\notin U_n$ for
$n\ge n_x$. Write $P_n$ for the polynomial on the frequency
interval $[q_n,q_{n+1})$. Throughout that interval,
\[
 S_{v-1}F(x)=S_{q_n-1}F(x)+(P_n)_{q_n,v}(x)
                  \qquad(q_n\le v\le q_{n+1}).
\]
The first term is constant in $v$, so by \eqref{eq:block-var} the
$2$-variation on $[q_n-1,q_{n+1}-1]\cap\Z$ is at most $2^{-n}$
for $n\ge n_x$. These intervals of orders share endpoints. Applying
\eqref{eq:sumvar} also accounts for increments crossing several intervals:
\[
 V_2((S_mF(x))_{m\ge0})
 \le V_2((S_mF(x))_{m\ge0};[0,q_{n_x}-1]\cap\Z)
      +\sum_{n\ge n_x}2^{-n}<\infty .
\]
Hence the sequence converges, with limit fixed
by the uniformly convergent subsequence. Projection does not increase
any absolute increment, giving the same conclusion off $E$ for every
projection.

To obtain \eqref{eq:V2targets}, write
\[
     E=\bigcap_{r\ge1} O_r\ \subseteq\ \bigcup_{r\ge1}L_r
\]
with $O_r$ decreasing proper open sets and $L_r$ increasing null
compact sets, using finite intersections and finite unions.
Let $d_r(x)=\dist(x,\T\setminus O_r)$. For each $r,j\in\N$ take
\[
    T_{r,j}=L_r\cap\{1/(j+1)\le d_r\le1/j\},\qquad
    U_{r,j}=\{1/(j+2)<d_r<2/j\}.
\]
Each $T_{r,j}$ is compact and null, and $T_{r,j}\subseteq U_{r,j}
\subseteq O_r$. Choose $0<\rho_{r,j}<1/4$ with
$\rho_{r,j}<\dist(T_{r,j},\T\setminus U_{r,j})$.
For $x\in E$, all sufficiently large $r$ satisfy $x\in L_r$ and
$d_r(x)>0$. Each such $r$ gives at least one $j$ with $x\in T_{r,j}$
because $d_r(x)\le1/2$. If $x\notin E$, all sufficiently large $r$
give $d_r(x)=0$. In each of the remaining rows a positive value of
$d_r(x)$ satisfies $d_r(x)<2/j$ for only finitely many $j$.
Thus listing all the pairs by a bijection $\N^2\to\N$ gives the
two equal limsups in \eqref{eq:V2targets}. The mass requirements are
automatic for any such enumeration. The preceding construction applies.
\end{proof}

The row structure of \eqref{eq:array} also gives an immediate
extension to sets of higher Borel complexity. For the uniform
boundedness assertion this replaces the logarithmic measure hypothesis
of \cite[Theorem~1]{Slad} and \cite[p.~322]{Stan} by a length hypothesis.

\begin{cor}\label{cor:sigma-cover}
The class $\cD_A$ is closed under countable unions. In particular, if
$D$ is any $G_{\delta\sigma}$ contained in a null $F_\sigma$, then
$D\in\cD_A$. It admits the uniformly bounded realization of
Theorem~\ref{thm:disc} and, separately, every joint prescription
allowed there.
\end{cor}
\begin{proof}
Let $D=\bigcup_{s\ge1}D_s$ with $D_s\in\cD_A$. Then $D$ is null.
Given positive bounds $(\eta_{r,j})$, choose a bijection
$\iota:\N^2\to\N$. For $D_s$ use Definition~\ref{def:array}
with bounds $(\eta_{\iota(s,l),j})_{l,j\ge1}$. Put row $l$ from
this representation in row $\iota(s,l)$ for $D$. Writing
$T^{(s)}_{l,j}$ for the compact sets used for $D_s$, we have
\[
       \bigcup_r\limsup_j T_{r,j}
        =\bigcup_s\bigcup_l\limsup_j T^{(s)}_{l,j}
        =\bigcup_s D_s=D .
\]
The identical calculation for the open sets gives the other equality
in \eqref{eq:array}. Thus Theorem~\ref{thm:disc} applies to $D$.
For the particular case, write $D$ as a countable union of $G_\delta$
sets. Each lies in the same null $F_\sigma$, so belongs to $\cD_A$
by Theorem~\ref{thm:hull}.
\end{proof}

In this corollary the union is taken in $\cD_A$. T.~P.~Lukashenko
\cite[\S2, p.~545 of the Russian original]{TPLuk} asked whether the
divergence sets for Fourier series of continuous functions, or of
$L^p$ functions with $p>1$, are closed under countable or even finite
unions. For $f,g\in C_{\R}$, Corollary~\ref{cor:complex} gives
$D(f)\cup D(g)=D(f+\ii g)$. A representation by one real continuous
function would require a further argument.

As an illustration of Theorem~\ref{thm:hull}, let $H$ be a
middle-thirds Cantor set in a proper arc
and remove a countable dense subset $Z$ of $H$. Then $H\setminus Z$
is a $G_\delta$ covered by Theorem~\ref{thm:hull}, but is not
$F_\sigma$. Otherwise $H$ would be a countable union of closed subsets
of $H\setminus Z$ and singletons. All are nowhere dense in $H$ by
density of $Z$ and perfection of $H$, contrary to Baire's theorem.
In another direction, take the midpoints of the complementary arcs of
a positive-length nowhere dense perfect set $P$. Their set $E$ is
countable, and $\ol E=E\cup P$ since every neighborhood of a point of
$P$ contains an entire gap. Thus $E=\ol E\setminus P$ is a $G_\delta$
with closure of positive length, also covered by the theorem.

\subsection{Changing the lengths by a homeomorphism}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:local}]
Use the set $E$ of \eqref{eq:fat-negative} inside $R_H$. In the same
arc $H$ construct the middle-thirds Cantor set $P'$ retaining both
endpoints of $H$. Pair each infinite left-right address in $R_H$
with the same address in $P'$. Each address gives a unique point
since the interval lengths tend to zero, and every point has a unique
address because siblings are separated. This is an order-preserving
bijection, continuous in both directions since the intervals of any
fixed generation are separated and their largest lengths tend to zero.
It maps the endpoints of each complementary interval onto the endpoints
of the corresponding complementary interval.

Interpolate affinely on all those gaps. The resulting map on $H$ is
a strictly increasing surjection fixing the endpoints, hence a
homeomorphism. Extend it by the identity off $H$ to a homeomorphism
$h:\T\to\T$. Then $h(E)$ is a $G_\delta$ and is null because
$h(E)\subseteq P'$, whose length is bounded by $|H|(2/3)^n$ for every
$n$. By Theorem~\ref{thm:hull}, $h(E)$ is realizable for the disc
algebra and for a continuous real function. The original $E$ is null
by construction and unrealizable by \sect{sec:topology}.
\end{proof}

\subsection{An example with no null \texorpdfstring{$F_\sigma$}{F-sigma} cover}
\begin{prop}\label{prop:thin}
There is a $G_\delta$ set $E$ of Hausdorff dimension zero which is
contained in no null $F_\sigma$ and for which all conclusions of
Theorem~\ref{thm:hull} hold. Its closure is a nowhere dense perfect
set of positive length, and every nonempty relatively open subset of
that closure has positive length.
\end{prop}
\begin{proof}
We construct pairs satisfying \eqref{eq:V2targets} with $T_j=A_j$
a closed arc of positive length. In a closed arc $A_0$ with
$0<|A_0|<1/4$, place the set $R_{A_0}$ from \eqref{eq:fat}.
For each constructed closed arc $A_i$ and each open gap $G$ of
$A_i\setminus R_{A_i}$ perform the following operation, with a new
index $j>i$. Put $U_j$ equal to the central open half of $G$,
$\rho_j=|U_j|/4$, and choose a closed arc $A_j$ centered there with
\begin{equation}\label{eq:thinmass}
       0<|A_j|<\min\{2^{-j}|U_j|,\ 2^{-j^2},\ \Delta_j(\rho_j)\}.
\end{equation}
This ensures $\dist(A_j,\T\setminus U_j)>\rho_j$. Equip $A_j$
with its own copy $R_{A_j}$ of the same Cantor construction.

To give every operation a finite index, number the gaps at each node
by positive integers in order of generation and from left to right
within a generation. An operation has a finite address of gap numbers
from the root. Process these addresses in order of increasing sum of
their entries, breaking ties lexicographically. Each sum allows only
finitely many addresses, and the parent precedes its children.
In particular $U_j$ and $\rho_j$ are known before \eqref{eq:thinmass}.

If two nodes are incomparable under descent, their open
arcs are disjoint. If node $l$ is a strict descendant of node $j$,
then $\ol U_l\subset A_j$. Thus the indices $j$ for which $x\in U_j$
form a chain. If the chain is infinite, each such $j$ has a later
descendant $l$ with $x\in U_l\subset A_j$. Thus
\[
                  E:=\limsup_j U_j=\limsup_j A_j .
\]
This proves \eqref{eq:V2targets} with $T_j=A_j$, so the construction
in Theorem~\ref{thm:hull} gives the asserted analytic conclusions.
The set is nonempty because every infinite descending chain of closed
arcs has a common point. Since $E=\limsup_j U_j$ and each $U_j$ is
open, $E$ is a $G_\delta$. Also $E\subseteq\bigcup_{j\ge n}A_j$ for
each $n\ge1$. These covers have mesh tending to zero and, for every
$\sigma>0$,
\[
                \sum_{j\ge n}|A_j|^\sigma
                       \le\sum_{j\ge n}2^{-\sigma j^2}\longrightarrow0 .
\]
Thus $\mathcal H^\sigma(E)=0$ for every $\sigma>0$, so $\dim_{\rm H}E=0$.

Set $H=\ol{\bigcup_{i\ge0}R_{A_i}}$. Every $x\in E$ is within
$|A_j|$ of $R_{A_j}$ for infinitely many $j$, hence lies in $H$.
Conversely, every open arc meeting $R_{A_i}$ contains a whole gap
of $R_{A_i}$ inside $A_i$. Any infinite descending chain beginning
with the child in this gap
has a common point in $E$ inside the original open arc. Thus $H=\ol E$.
Moreover, in the same gap an open interval outside the closure of its
central half misses all the $R_{A_l}$, since the descendants in the
gap lie in its child. This open interval misses $H$, proving nowhere
density. Each open arc meeting $H$ meets some $R_{A_i}$ and therefore
has positive intersection length with $H$ by \eqref{eq:fat}. This also
excludes isolated points.

The lower densities in $H$ cannot be uniform. Every $R_{A_l}$
meeting $U_j$ is contained in $A_j$. Since $U_j$ is open and $A_j$
is closed, $H\cap U_j\subseteq A_j$. Fix $x\in E$. There are
infinitely many $j$ with $x\in A_j$. For each such $j$ the separation
following \eqref{eq:thinmass} gives $B(x,\rho_j)\subset U_j$, so
\[
 \frac{m(H\cap B(x,\rho_j))}{2\rho_j}
        \le \frac{2|A_j|}{|U_j|}<2^{1-j}.
\]
These indices form a descending chain of arcs. Along it $\rho_j\to0$
since each later open arc lies in the preceding closed arc and
$|A_j|<2^{-j^2}$. Thus the lower density of $H$ at $x$ is zero. This
explains why Theorem~\ref{thm:local}(i) permits $E$ to be dense in $H$.

Finally, if $E$ lay in a countable union of null closed sets, their
intersections with $H$ would be nowhere dense in $H$ by the positive
length property. This is impossible because $E$ is a dense relative
$G_\delta$ in the nonempty compact space $H$. Indeed the complement
of $E$ in $H$ is itself a countable union of nowhere dense sets,
contradicting Baire's theorem.
\end{proof}

\part{Comparison of function spaces}\label{part:comparison}

The real projections in Theorem~\ref{thm:disc} give
$\cP_A\subseteq\cP_{C_{\R}}$ and hence $\cD_A\subseteq\cD_{C_{\R}}$.
To prove that both inclusions are strict, it suffices to find one
$f\in\CR$ for which $D(f)$ fails the arc density condition.
Sections~\ref{sec:cancellation} and~\ref{sec:tree} give such an $f$
with uniformly bounded partial sums. In \sect{sec:comparison} we
compare $L^\infty_{\R}$ with $C_{\R}$ and with $L^p_{\R}$ for
$1<p<\infty$, completing the proof of Theorem~\ref{thm:classes}.

\section{Cancellation of positive and negative frequencies}
\label{sec:cancellation}

For $F\in\AD$, Proposition~\ref{prop:single} bounds the proportion
of an arc on which the Taylor tails are large, given a bound at one
point. For a continuous real function the positive and negative
frequencies can cancel at that point. We construct an odd function
whose Fourier series converges everywhere but for which
\eqref{eq:single} fails at $0$. Its divergence set is empty and
therefore satisfies the arc density condition. In \sect{sec:tree}
we use the same polynomials to construct a nonempty divergence set
for which the condition fails.

\subsection{A modulated harmonic sum}
For $c\in\T$ and an integer $q\ge2$, let $n=q^2$ and put
\begin{equation}\label{eq:modulated}
   p_{c,q}(x)=\cos(2\pi n(x-c))
           \sum_{\ell=1}^q\frac{\sin(2\pi\ell(x-c))}{\ell},
                                \qquad x\in\T .
\end{equation}
Classical constructions with Fej\'er's polynomials use cancellation
between frequencies $n-\ell$ and $n+\ell$; see, for example,
\cite[pp.~262--263]{EHP}. We need to locate the points $x$ where
$|S_{m'}p_{c,q}(x)|$ is small simultaneously for all $m'\in\N_0$.

\begin{lem}\label{lem:harmonic}
With $u=x-c$ and $s=d(x,c)$ the real polynomial $p_{c,q}$ has
frequencies in $n-q\le |k|\le n+q$ and satisfies
\begin{align}
 \|p_{c,q}\|_\infty&\le C,\qquad
 \sup_{m'\ge0}|S_{m'}p_{c,q}(x)|\le C/s\quad(s>0),\label{eq:harm-far}\\
 \sup_{m'\ge0}|S_{m'}p_{c,q}(x)|
     &\le C\big(1+\log q\,|\sin(2\pi n u)|\big).\label{eq:harm-small}
\end{align}
The partial sum at the center frequency is
\begin{equation}\label{eq:harm-middle}
 2S_n p_{c,q}(x)=
 -\sin(2\pi nu)\sum_{\ell=1}^q\frac{\cos(2\pi\ell u)}{\ell}
 +\cos(2\pi nu)\sum_{\ell=1}^q\frac{\sin(2\pi\ell u)}{\ell}.
\end{equation}
For all sufficiently large $q$, with an absolute lower bound on $q$,
\begin{equation}\label{eq:harm-large}
 |S_n p_{c,q}(x)|\ge(\log q)/5
       \qquad\left(\frac3{16n}\le u\le\frac5{16n}\right)
\end{equation}
using the lift of $u$ to $[-1/2,1/2)$.
\end{lem}
\begin{proof}
We first separate the frequencies above and below $n$. Abel summation
will control both sums, and at $m'=n$ only the lower frequencies
will remain. The product-to-sum formula in \eqref{eq:modulated} gives, for
$m'\in\N_0$,
\begin{equation}\label{eq:harm-cut}
 2S_{m'}p_{c,q}(x)
 =\sum_{\substack{1\le\ell\le q\\ n+\ell\le m'}}
           \frac{\sin(2\pi(n+\ell)u)}{\ell}
 -\sum_{\substack{1\le\ell\le q\\ n-\ell\le m'}}
           \frac{\sin(2\pi(n-\ell)u)}{\ell}.
\end{equation}
Indeed the coefficients at the positive frequencies $n+\ell,n-\ell$
are $e(-(n+\ell)c)/(4\ii\ell)$ and $-e(-(n-\ell)c)/(4\ii\ell)$
respectively, and the negative coefficients are their conjugates.
The first index set in \eqref{eq:harm-cut} is an initial interval
and the second a final interval of $\{1,\ldots,q\}$, possibly empty.

For integers $1\le a\le b$ and $s>0$ set $s_j=\sum_{\ell=a}^j e(\ell u)$
for $a\le j\le b$. The geometric progression gives
$|s_j|\le2/|1-e(u)|\le1/(2s)$. Hence
\begin{equation}\label{eq:harm-Abel}
 \left|\sum_{\ell=a}^b\frac{e(\ell u)}\ell\right|
 =\left|\frac{s_b}b+
       \sum_{j=a}^{b-1}\left(\frac1j-\frac1{j+1}\right)s_j\right|
 \le\frac1{2as}.
\end{equation}
Factor $e(nu)$ from the corresponding exponential sums in
\eqref{eq:harm-cut} and then take imaginary parts.
Applying \eqref{eq:harm-Abel} and its conjugate gives the $C/s$ bound.
Uniformly in $u$ one also has
\begin{equation}\label{eq:harm-sine}
       \left|\sum_{\ell=a}^b\frac{\sin(2\pi\ell u)}\ell\right|
                                   \le 2\pi+1 .
\end{equation}
For $s>0$ the contribution from $\ell\le1/s$ is bounded by $2\pi$
using $|\sin(2\pi\ell u)|\le2\pi\ell s$.
On the remaining interval use \eqref{eq:harm-Abel} with the first
index greater than $1/s$. At $s=0$ the sum vanishes.

Equation \eqref{eq:harm-sine} in \eqref{eq:modulated} gives the bound
for the complete polynomial. Expanding both sines in
\eqref{eq:harm-cut}, the terms multiplied by $\cos(2\pi n u)$ are
bounded by \eqref{eq:harm-sine}. The coefficient of $\sin(2\pi n u)$ is a
signed sum of two cosine sums
and has modulus at most $2\sum_{\ell=1}^q1/\ell\le2(1+\log q)$.
This proves \eqref{eq:harm-small} for every order.
At $m'=n$ only the second sum in \eqref{eq:harm-cut} remains, giving
\eqref{eq:harm-middle}. In the range specified by \eqref{eq:harm-large}
we have $|\sin(2\pi n u)|\ge\sin(3\pi/8)$ and
$0\le2\pi\ell u\le5\pi/(8q)$. Therefore
\[
 \frac{|S_n p_{c,q}(x)|}{\log q}
    \ge\frac12\sin(3\pi/8)\cos(5\pi/(8q))-\frac{2\pi+1}{2\log q},
\]
using $\sum_{\ell=1}^q1/\ell\ge\log q$. For sufficiently large $q$
this is at least $1/5$.
\end{proof}

\subsection{A convergence point surrounded by large deviations}

\begin{prop}\label{prop:odd}
There is an odd $f\in\CR$ with $D(f)=\varnothing$ for which,
for every $t>0$ and $N\in\N$,
\begin{equation}\label{eq:odd}
 \limsup_{h\downarrow0}
 \frac{m\{x\in B(0,h):\sup_{n\ge N}|S_nf(x)-f(x)|>t\}}{2h}=1 .
\end{equation}
\end{prop}
\begin{proof}
We use disjoint frequency intervals. On each interval the partial
sums will be small at any fixed $x\ne0$ for all sufficiently large
$j$, but the middle sum will be large on most of a shrinking arc
about zero. For integers $j\ge2$ take $q_j=2^{j^3}$, $n_j=q_j^2$ and set
\[
              f_j=j^{-2}p_{0,q_j},\qquad f=\sum_{j\ge2} f_j .
\]
By \eqref{eq:harm-far} the sum converges uniformly to a continuous odd
function. Its partial sums vanish at zero by oddness. The frequency
intervals $[n_j-q_j,n_j+q_j]$ are disjoint and increasing since
$q_{j+1}\ge2q_j$ and $q_j\ge2$. For $x\ne0$ and any order $n$
inside the $j$th interval, \eqref{eq:join} in its symmetric form gives
\[
 |S_nf(x)-f(x)|\le |S_nf_j(x)|+\sum_{l\ge j}\|f_l\|_\infty
             \le\frac{C}{j^2d(x,0)}+\frac{C'}j .
\]
If $n_j+q_j<n<n_{j+1}-q_{j+1}$, then
$S_nf-f=-\sum_{l>j} f_l$, with supremum norm at most $C/j$. Thus there is
convergence at every point.

Take $h_j=1/(8q_j)$. For $x\in B(0,h_j)$ all the cosines in the
first sum of \eqref{eq:harm-middle} are at least $1/\sqrt2$.
At the middle order $n_j$, all earlier polynomials occur in full
and all later ones are absent. Hence, by \eqref{eq:harm-middle}
and \eqref{eq:harm-sine},
\[
 \begin{aligned}
 |S_{n_j}f(x)-f(x)|
 &\ge j^{-2}|S_{n_j}p_{0,q_j}(x)|-\sum_{l\ge j}\|f_l\|_\infty\\
 &\ge \frac{|\sin(2\pi n_j x)|}{2\sqrt2\,j^2}
          \sum_{\ell=1}^{q_j}\frac1\ell-\frac{2\pi+1}{2j^2}-\frac Cj .
 \end{aligned}
\]
Using $\sum_{\ell=1}^{q_j}1/\ell\ge\log q_j=j^3\log 2$, we obtain
\begin{equation}\label{eq:odd-est}
       |S_{n_j}f(x)-f(x)|
          \ge\frac{\log 2}{2\sqrt2}j|\sin(2\pi n_jx)|-\frac Cj .
\end{equation}
The interval $(-h_j,h_j)$ has $2h_j n_j=q_j/4$ full periods of the
sine. In one period the fraction where its modulus is at most
$b\in[0,1]$ equals $2\arcsin(b)/\pi\le b$, by convexity of $\arcsin$.
Hence for fixed $t>0$ the fraction where the left side of
\eqref{eq:odd-est} is at most $t$ is bounded for large $j$ by
\[
                 \frac{2\sqrt2}{\log 2}\,\frac{t+C/j}{j}\to0 .
\]
Since $n_j\ge N$ eventually, this proves \eqref{eq:odd}.
\end{proof}

Here $S_nf(0)=f(0)$ for all $n$. In particular the conclusion of
\eqref{eq:single} fails for general continuous real functions even when
its hypothesis holds with zero on the left. To distinguish the classes
of exact sets, we must prevent all possible choices of the pairs in
\eqref{eq:array}, independently of the function used to derive them.

\section{A Fourier divergence set that no disc algebra function realizes}\label{sec:tree}

We will construct $D\in\cD_{C_{\R}}\setminus\cD_A$. The key is to
fix the density bounds in Definition~\ref{def:array} and exclude
every array satisfying those bounds for our set $D$, independently of
the function used to realize it.

\begin{thm}\label{thm:tree}
There exists $f\in\CR$ with $\sup_n\|S_nf\|_\infty<\infty$ such
that $D(f)$ is a null $G_\delta$ which does not satisfy the arc
density condition. In fact \eqref{eq:array} is impossible even for
the particular bounds $\eta_{r,j}=2^{-j}$.
\end{thm}

In each gap $G$ of a Cantor set of positive length we place two
types of child intervals. On the interval $B_G$ a partial sum of the
polynomial assigned to $G$ is large. The intervals $A_{G,j}$ lie near
zeros of the sine in \eqref{eq:harm-small}. Along any branch that
eventually uses only children of type $A$, the ratio of their widths
to the spacing of their centers tends to zero. The Fourier series
converges there. The divergence set $D$ consists exactly of the points
on branches that enter infinitely many intervals of type $B$.

Suppose that an array as in \eqref{eq:array} represents $D$. At each
stage we will pass to a descendant of type $B$ while retaining a set
of positive length that avoids all sufficiently late compact sets
in each of the first few rows. Nested intervals will then give a point
of $D$ outside $\bigcup_r\limsup_j T_{r,j}$.

\subsection{Intervals and frequency choices}
Use $H_0=[1/4,1/2]$ as root, identifying its subarcs with real intervals.
A node is a nondegenerate closed interval $H$ with an integer $k\ge1$.
The root has $k=1$. Write
\[
                          \kappa_k=2^{-k-5}.
\]
In $H$ place the Cantor set $R_H$ of \eqref{eq:fat}, called the core
of $H$. For each gap $G=(a,b)$ of $H\setminus R_H$ write
$g=b-a$, $c=(a+b)/2$. Choose an integer $q$ large enough for
Lemma~\ref{lem:harmonic}, with $\lambda=q^{-2}<g/100$.
The polynomial assigned to the gap is
\[
                 P_G(x)=\frac{p_{c,q}(x)}{\log q},\qquad n=q^2 .
\]
By \eqref{eq:harm-far} and \eqref{eq:harm-small},
\begin{align}
  \|P_G\|_\infty&\le C/\log q,\qquad
       \sup_{x\notin G,\ m'\ge0}|S_{m'}P_G(x)|
                                      \le C/(g\log q),\label{eq:gapfar}\\
  \sup_{m'\ge0}|S_{m'}P_G(x)|
        &\le C|\sin(2\pi n(x-c))|+C/\log q
                                  \qquad(x\in\T).\label{eq:gapsmall}
\end{align}
Indeed, outside $G$ we have $d(x,c)\ge g/2$.

Place the following children in $G$ as in Figure~\ref{fig:tree}.
\begin{enumerate}
\item The interval
\begin{equation}\label{eq:restart}
              B_G=[c+3\lambda/16,c+5\lambda/16]
\end{equation}
is the unique child of type $B$ in $G$. Give it index $1$.
By \eqref{eq:harm-large},
$|S_nP_G(x)|\ge1/5$ for every $x\in B_G$.
\item The children of type $A$, each of index $k+1$, are
\begin{equation}\label{eq:continuation}
 A_{G,j}=[c+j\lambda-\kappa_k\lambda/2,\ c+j\lambda+\kappa_k\lambda/2],
 \qquad j\in\Z,\quad |j|\le\lfloor g/(2\lambda)\rfloor-1.
\end{equation}
For $x$ in any such interval,
$|n(x-c)-j|\le\kappa_k/2$, so \eqref{eq:gapsmall} implies
\begin{equation}\label{eq:continue-small}
         \sup_{m'\ge0}|S_{m'}P_G(x)|
                              \le C\pi\kappa_k+C/\log q .
\end{equation}
\end{enumerate}
In a gap there are only finitely many children. The centers of the
$A_{G,j}$ are at distance at least $\lambda$ from the gap endpoints.
Since $\kappa_k\le1/64$, all closed children are mutually disjoint
and strictly inside the gap. Each has length less than $|H|/2$.
Repeat the construction in each child. On any branch, $k$ is one plus
the number of consecutive choices of type $A$ since the most recent
choice of type $B$, or since the root if all choices were of type $A$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
 \begin{scope}[x=4.4cm,y=.86cm]
  \draw[gray!70] (-1.28,0)--(1.28,0);
  \foreach \j in {-1,0,1}{
    \fill[ocean] ({\j-1/128},-.12) rectangle ({\j+1/128},.12);
    \draw[ocean] (\j,.14)--(\j,.49);
    \node[ocean,above] at (\j,.49) {$A_{G,\j}$};
  }
  \fill[ember] (3/16,-.12) rectangle (5/16,.12);
  \draw[ember] (.25,.14)--(.40,.49);
  \node[ember,above] at (.40,.49) {$B_G$};
  \draw[<->,thin] (-1,-.40)--(0,-.40)
           node[midway,fill=white,inner sep=1.2pt] {$\lambda$};
  \node[below] at (-1,-.54) {$c-\lambda$};
  \node[below] at (0,-.54) {$c$};
  \node[below] at (.25,-.54) {$c+\lambda/4$};
  \node[below] at (1,-.54) {$c+\lambda$};
 \end{scope}
 \begin{scope}[yshift=-1.67cm]
   \node (parent) at (0,0) {$H$ with index $k$};
   \node[text=ocean] (left) at (-3.0,-1.1) {$A_{G,j}$ with index $k+1$};
   \node[text=ember] (right) at (3.0,-1.1) {$B_G$ with index $1$};
   \draw[->,ocean] (parent.south west)--(left.north);
   \draw[->,ember] (parent.south east)--(right.north);
   \node[below=1pt,text=ocean] at (left.south) {$\sup_{m'\ge0}|S_{m'}P_G|\le C(\kappa_k+1/\log q)$};
   \node[below=1pt,text=ember] at (right.south) {$|S_{q^2}P_G|\ge 1/5$};
 \end{scope}
\end{tikzpicture}
\caption{The central part of one gap, to scale for $k=1$.
Each $A_{G,j}$ has width $\lambda/64$ and $B_G$ has width $\lambda/8$.
The lower diagram gives the index and the partial sum estimate for each
type of child. Each successive choice of type $A$ halves the ratio of
width to grid spacing.}
\label{fig:tree}
\end{figure}

We specify the order of choosing the integers $q$ since the number
of children in $G$ itself depends on $q$. Number the gaps of each node
by generation of the Cantor construction, from left to right within a
generation, starting at one. Number the children in each gap from left
to right, again starting at one. The address of a gap is the finite list
of alternating gap and child numbers on the path to it, ending with the
current gap number. Process possible addresses in order of increasing sum
of their entries and lexicographically for equal sums. There are only
finitely many lists for each sum. When a list is considered, every gap
needed to determine whether its child numbers exist has already been
processed. Skip nonexistent addresses. Every actual gap is reached at a
finite step.

Denote the resulting sequence by $G_i$, $i\ge1$. When $G_i$ is reached
its length is known. Choose $q_i$, writing $n_i=q_i^2$ and
$P_i=P_{G_i}$, so that all preceding requirements for this gap hold
and
\begin{align}
 n_i-q_i&>n_{i-1}+q_{i-1}\qquad(i\ge2),\label{eq:treeseparate}\\
 \|P_i\|_\infty+\sup_{x\notin G_i,\ m'\ge0}|S_{m'}P_i(x)|
                              +C/\log q_i&\le2^{-i}.\label{eq:treeerrors}
\end{align}
Here $C$ includes the constant of \eqref{eq:continue-small}.
This choice is possible by \eqref{eq:gapfar}. Only now are the children
of $G_i$ placed.

\subsection{The set of branches and the exact divergence set}
Let $P$ be the union of all cores $R_H$ and the points obtained by
intersecting infinite descending chains of nodes. Each chain has a
unique point by the length bound. A point of the root which does not
belong to $P$ must reach a gap and lie outside its finitely many
closed children. Otherwise it either stops on a core or determines an
infinite chain. In a gap, the complement of its finitely many closed
children is open and disjoint from $P$. Together with the open
complement of $H_0$ these open sets exhaust $\T\setminus P$, so
$P$ is closed. For each nonroot node $H$,
$P\cap H$ is relatively open as well as closed in $P$. In its parent
gap, $H$ is a positive distance from the endpoints and from every
sibling, and that gap contains points of $P$ only in the children.

Let $D$ consist of the points in infinitely many intervals $B_{G_i}$.
For each $i$ choose an open interval $O_i$ containing $B_{G_i}$ with
closure inside $G_i$ and avoiding its other children. Then
\begin{equation}\label{eq:treeD}
                D=\limsup_i B_{G_i}=\limsup_i O_i.
\end{equation}
Indeed $O_i\cap P=B_{G_i}\cap P$ by the choice of $O_i$. To check
the equality off $P$, follow a point $x$ down the tree. At each
level it belongs to at most one node and, within that node, to at
most one gap. To belong to a deeper gap it must lie in a child of
the current gap. Thus all gaps containing $x$ occur on a single
path, in increasing order of their enumeration indices $i$, since
each longer address extends the preceding one. Infinitely many such
gaps would give an infinite branch through $x$, forcing $x\in P$.
Hence off $P$ both limsups are empty. This proves \eqref{eq:treeD}
and shows that $D$ is $G_\delta$. It is null because
at every node the child intervals have total length at most $|H|/4$
by \eqref{eq:fat}. The union of the intervals of generation $l$ has
length at most $4^{-l}|H_0|$ and covers the points of all infinite
branches.

Define $f:\T\to\R$ by $f=\sum_{i\ge1}P_i$. It is continuous by
\eqref{eq:treeerrors}. We have $\wh P_i(k)=0$ unless $n_i-q_i\le |k|\le n_i+q_i$.
By \eqref{eq:treeseparate}, at most one of these intervals of orders
can contain a given $m'\in\N_0$. In that interval,
\begin{equation}\label{eq:treejoin}
 \begin{aligned}
    S_{m'}f&=\sum_{l<i}P_l+S_{m'}P_i,\\
    |S_{m'}f(x)-f(x)|
            &\le |S_{m'}P_i(x)|+\sum_{l\ge i}\|P_l\|_\infty .
 \end{aligned}
\end{equation}
Between intervals the error after the $i$th one is bounded by
$\sum_{l>i}\|P_l\|_\infty$. Equations \eqref{eq:gapsmall} and
\eqref{eq:treeerrors} therefore imply $\sup_{m'}\|S_{m'}f\|_\infty<\infty$.

A point outside $P$, or on any core, belongs to only finitely many
$G_i$. For all larger indices its contribution from the unfinished
interval is at most $2^{-i}$. This includes the endpoints of the
children, which belong to their cores. For a point of an infinite
branch with only finitely many choices of type $B$, all subsequent
choices are of type $A$. The node index $k$ increases by one at
each such choice. Thus $k\to\infty$ as $i\to\infty$ through the
gaps $G_i$ containing this point. On these gaps
\eqref{eq:continue-small} and \eqref{eq:treeerrors} bound every prefix
by $C\pi\kappa_k+2^{-i}\to0$. At the remaining gaps we still have
$2^{-i}$. In both cases \eqref{eq:treejoin} gives convergence to
$f(x)$. If $x\in D$, infinitely many $i$ satisfy
\[
        |S_{n_i}f(x)-S_{n_i-q_i-1}f(x)|
                       =|S_{n_i}P_i(x)|\ge1/5.
\]
Hence $D(f)=D$ with $\UD(f)=\varnothing$.

\subsection{A length bound for two generations}
To apply Lemma~\ref{lem:proportion} near a node $H$, we need a
closed subset of $P\setminus D$ with a lower density bound. We use
the core of $H$ together with the cores of its immediate children.
The bound may depend on the index $k$ of $H$.
For a node
$H$ of index $k$ define
\[
          Q_H=R_H\cup
                 \bigcup_{H'\text{ an immediate child of }H}R_{H'} .
\]
This set lies in $P\setminus D$ and is compact. To check closedness
in a gap it suffices to consider the finitely many child cores there.
Any limit in $H$ outside these gaps already belongs to $R_H$.

\begin{lem}\label{lem:two-generations}
For $c_0=1/256$ every node $H$ of index $k$ satisfies
\begin{equation}\label{eq:two-thick}
 m(Q_H\cap B(y,r))\ge c_0\kappa_k\,m(B(y,r))
                    \qquad(y\in Q_H,\ 0<r\le|H|).
\end{equation}
\end{lem}
\begin{proof}
For $y\in R_H$ use \eqref{eq:fat}.
Otherwise $y$ belongs to the core of a child $H'$ in some gap $G$.
With the spacing $\lambda$ chosen there we have
$|H'|\ge\kappa_k\lambda$ for either kind of child.

If $r\le12\lambda$, then $|H'|\ge\kappa_k\lambda\ge\kappa_k r/12$.
Apply \eqref{eq:fat} in $H'$ at radius $\min\{r,|H'|\}$. The lower bound is
\[
       (3/16)\min\{r,|H'|\}\ge\kappa_k r/64 .
\]
For $r>12\lambda$, if either endpoint $z$ of $G$ is within $r/2$ of
$y$, use $B(z,r/2)\subseteq B(y,r)$ and $z\in R_H$ to obtain $3r/32$.

In the remaining case $B(y,r/2)\subset G$ has length $r>12\lambda$.
Trim $\lambda$ at each end. An interval of length $r-2\lambda$ contains
at least $r/\lambda-3$ points of the grid $c+j\lambda$. Each of these
is at distance at least $\lambda$ from both endpoints of $G$, so
$|j|\le\lfloor g/(2\lambda)\rfloor-1$. The corresponding interval $A_{G,j}$
lies in $B(y,r/2)$. By disjointness, their cores contribute at least
\[
       (r/\lambda-3)\tfrac34\kappa_k\lambda
                                  \ge\tfrac9{16}\kappa_k r .
\]
Since $m(B(y,r))=2r$, all three bounds imply \eqref{eq:two-thick}.
\end{proof}

The factor $\kappa_k$ is positive at each fixed node and can tend to
zero along a branch of children of type $A$. In the next argument the number of compact
sets to be handled separately is chosen only after that node is known.

\subsection{Descendants of type \texorpdfstring{$B$}{B} under finitely many restrictions}
Suppose that \eqref{eq:array} holds with density bounds
$\eta_{r,j}=2^{-j}$. Fix $p\in\N$ and integers $N_1,\ldots,N_p\ge1$.
Define
\begin{equation}\label{eq:avoid-sets}
 \begin{aligned}
 A&=\bigcap_{r=1}^p\bigcap_{j\ge N_r}(\T\setminus T_{r,j}),\\
 F_s&=\bigcap_{r=1}^p\bigcap_{j\ge s}(\T\setminus U_{r,j})
                       \qquad(s\ge\max_{r\le p}N_r).
 \end{aligned}
\end{equation}
We must preserve membership in $A$ while descending through the tree.
The sets $F_s$ are closed, increase with $s$, and satisfy
\begin{equation}\label{eq:tree-cover}
                 \T\setminus D\subseteq\bigcup_s F_s.
\end{equation}
Indeed, a point outside $D$ eventually leaves the open sets in each
of the finitely many rows, so it eventually leaves them in all these
rows at once. On every arc $I$ meeting $F_s$ we have
\begin{equation}\label{eq:tree-budget}
 m\left(I\cap\bigcup_{r=1}^p\bigcup_{j\ge s}T_{r,j}\right)
 \le \sum_{r=1}^p\sum_{j\ge s}2^{-j}|I|=p\,2^{1-s}|I|.
\end{equation}
If $x\in I\cap F_s$, then $x\notin U_{r,j}$ for $r\le p$ and
$j\ge s$, so \eqref{eq:density} applies to $I$ for every such pair.

\begin{lem}\label{lem:pass}
Suppose $H$ is a node and $V\subset\intr H$ is an open interval
with $m(V\cap A\cap R_H)>0$. There is a gap $G$ in a node reached
from $H$ by zero or more choices of type $A$ such that the child
$B_G$ satisfies
\begin{equation}\label{eq:pass}
                          m(V\cap A\cap R_{B_G})>0 .
\end{equation}
\end{lem}
\begin{proof}
We first consider the cores reached from $H$ using only children of type $A$.
Baire's theorem will give an open set $O$ on which almost every
point of these cores in $V\cap A$ lies in a single $F_s$.
For a suitable node $H'$ with such a core, we then examine
$Q_{H'}$, which also contains the cores of its children of type $B$.
Any positive measure in $(O\cap V\cap A\cap Q_{H'})\setminus F_s$
must come from one of the sets $R_{B_G}$.

Let $\mathcal H$ consist of $H$ and the nodes accessible from $H$ by
choosing only children of type $A$. Put
\[
   C_H=\bigcup_{H'\in\mathcal H}R_{H'},\qquad
   L_H=(P\cap H)\setminus
          \bigcup_{\substack{B_G\text{ strictly below }H}}(P\cap B_G).
\]
The set $L_H$ is compact since each $P\cap B_G$ in the union is open
in $P$. Each point of $C_H$ lies in a core reached from $H$ using only
children of type $A$ and lies in no subsequent child. Hence
$C_H\subseteq L_H$. If $x\in L_H$, every interval of type $B$
containing $x$ must be $H$ itself or one of its ancestors: incomparable
nodes are disjoint, and all intervals of type $B$ strictly below $H$
were removed in defining $L_H$. There are only finitely many ancestors,
so $x\notin D$ by \eqref{eq:treeD}.

The measure $\nu=\ind_{V\cap A\cap C_H}\,m$ is nonzero since
$R_H\subseteq C_H$. To apply Baire's theorem we need to cover its
entire support, including any limit points of the union of cores.
Closedness of $L_H$ gives exactly this:
\[
 \supp\nu\subseteq\ol{C_H}\subseteq L_H
 \subseteq\T\setminus D\subseteq\bigcup_s F_s ,
\]
where the last inclusion is \eqref{eq:tree-cover}.
By Lemma~\ref{lem:baire}, there
exist an open set $O$ and an integer $s_0$ with
\begin{equation}\label{eq:concentrate}
              \nu(O)>0,\qquad \nu(O\setminus F_s)=0\quad(s\ge s_0).
\end{equation}

The family $\mathcal H$ is countable, so choose $H'\in\mathcal H$
such that $m(O\cap V\cap A\cap R_{H'})>0$.
Let $k$ be the index of $H'$ and $Q=Q_{H'}$. The lower density
constant $c_0\kappa_k$ in \eqref{eq:two-thick} may be arbitrarily
small as $H'$ varies. Now that $H'$ is fixed we can increase $s$
without changing $O$ or losing \eqref{eq:concentrate}. Choose
$s\ge s_0$, also at least $\max_{r\le p}N_r$, with
\[
                           p\,2^{1-s}<c_0\kappa_k/2 .
\]
Indeed $c_0\kappa_k/2=2^{-k-14}$, so imposing
$s\ge k+16+\lceil\log_2 p\rceil$ suffices for this inequality.
By \eqref{eq:concentrate}, $O\cap V\cap A\cap R_{H'}\cap F_s$
still has positive length. Choose a density point $y$ belonging to this
intersection and different from the two endpoints of $H'$.
Since $y\in A$ and only finitely many earlier compact sets occur, take
an open interval $W$ about $y$ with
\begin{equation}\label{eq:tree-early}
 \ol W\subseteq (O\cap V\cap\intr H')\setminus
                 \bigcup_{r=1}^p\bigcup_{N_r\le j<s}T_{r,j}.
\end{equation}

If some smaller neighborhood $W_0\subset W$ of $y$ satisfies
$W_0\cap Q\subseteq F_s$, choose an entire gap $G$ of $R_{H'}$ in
$W_0$, possible since $y\in R_{H'}$. The core $R_{B_G}$ lies
in $Q\cap W_0$. By membership in $F_s$ it misses all the late compact
sets in \eqref{eq:avoid-sets}, and by \eqref{eq:tree-early} it misses
all the early ones. Hence $R_{B_G}\subset V\cap A$ and its length is
positive by \eqref{eq:fat}, proving \eqref{eq:pass}.

Otherwise $y$ is approached by points of $Q\setminus F_s$.
It is a density point of $Q\cap F_s$ since it is a density point of
the smaller intersection used to choose it. Apply
Lemma~\ref{lem:proportion} to $Q$ and $Q\cap F_s$, using
\eqref{eq:two-thick}. We obtain a ball $I\subset W$ of radius at most
$|H'|$, centered in $Q$, such that
$m(I\cap Q\cap F_s)=m(I\cap Q)/2$.
We want to keep as much as possible of the other half while
imposing $A$. By \eqref{eq:tree-early}, every point of $I$ already
avoids the sets $T_{r,j}$ with $r\le p$ and $N_r\le j<s$. Therefore
\[
 (I\cap Q)\setminus
 \left(F_s\cup\bigcup_{r=1}^p\bigcup_{j\ge s}T_{r,j}\right)
 \subseteq (I\cap Q\cap A)\setminus F_s .
\]
Since $m(I\cap Q)\ge c_0\kappa_k|I|>0$, the half inside $F_s$
ensures that $I$ meets $F_s$. We can thus use \eqref{eq:tree-budget}
to estimate the length lost from the other half:
\begin{equation}\label{eq:positive-outside}
 \begin{aligned}
 m((I\cap Q\cap A)\setminus F_s)
 &\ge \tfrac12 m(I\cap Q)
         -m\left(I\cap\bigcup_{r=1}^p\bigcup_{j\ge s}T_{r,j}\right)\\
 &\ge (c_0\kappa_k/2-p\,2^{1-s})|I|>0.
 \end{aligned}
\end{equation}
The core $R_{H'}$ and the cores of all children of $H'$ of type $A$ belong to
$C_H$. Their contribution to the left side is at most
$\nu(O\setminus F_s)=0$, because $I\subset O\cap V$.
The remaining part of $Q$ is the countable union of $R_{B_G}$
over the gaps $G$ of $R_{H'}$. At least one has positive intersection in
\eqref{eq:positive-outside}, proving \eqref{eq:pass}.
\end{proof}

\subsection{Excluding every representation}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:tree}]
We construct a point that lies in infinitely many intervals of type $B$ yet
belongs to only finitely many compact sets in each row of the assumed
representation. At stage $p$ we keep a positive measure of points avoiding
$T_{r,j}$ for all $r\le p$ and $j\ge N_r$. We require the closure
of the chosen interval to avoid only the finitely many sets with
$r\le p$ and $N_r\le j\le p$. This suffices because each fixed
pair $(r,j)$ with $j\ge N_r$ is covered at stage $\max\{r,j\}$.

Set $V_0=\intr H_0$, $A_0=\T$. Suppose that after $p-1$ steps we have
a node $H_{p-1}$, an open interval $V_{p-1}\subset\intr H_{p-1}$
and starting indices $N_r$ for $1\le r<p$, with
\[
 A_{p-1}=\bigcap_{r<p}\bigcap_{j\ge N_r}(\T\setminus T_{r,j}),
 \qquad m(V_{p-1}\cap A_{p-1}\cap R_{H_{p-1}})>0 .
\]
Here $p\ge1$ and the intersection over no rows is $\T$.
Every point of $R_{H_{p-1}}$ is outside $D$, so eventually it misses
all $U_{p,j}$ in row $p$. In particular the sets of points of that
core avoiding all $T_{p,j}$ for $j\ge N$ increase to the full core
as $N\to\infty$. Choose $N_p$ so large that, with
\[
              A_p=A_{p-1}\cap\bigcap_{j\ge N_p}(\T\setminus T_{p,j}),
\]
the intersection $V_{p-1}\cap A_p\cap R_{H_{p-1}}$ still has positive
length. At a density point belonging to it, take an interval $W_p$
of length less than $2^{-p}$ such that
\[
 \ol W_p\subseteq V_{p-1}\setminus
             \bigcup_{r=1}^p\bigcup_{N_r\le j\le p}T_{r,j},
 \qquad m(W_p\cap A_p\cap R_{H_{p-1}})>0.
\]
The excluded union is finite and closed. Empty ranges cause no
restriction. Lemma~\ref{lem:pass} with $V=W_p$ and $A=A_p$ gives a descendant $H_p$ of type $B$ with
$m(W_p\cap A_p\cap R_{H_p})>0$. Removing the two endpoints of $H_p$
does not change this measure. We can choose an open interval $V_p$ with
\[
       \ol V_p\subset W_p\cap\intr H_p,\qquad
                         m(V_p\cap A_p\cap R_{H_p})>0
\]
by taking a small neighborhood of another density point.

The nested closures $\ol V_p$ have a unique common point $x$,
since $\diam V_p<2^{-p}$. We cannot infer $x\in A_p$ merely
from the positive measure retained at each step: the sets $A_p$
need not be closed. Instead we use the two inclusions
\[
 x\in\ol V_p\subseteq H_p,\qquad
 x\in\ol W_p\subseteq\T\setminus
              \bigcup_{r=1}^p\bigcup_{N_r\le j\le p}T_{r,j}.
\]
The point $x$ belongs to every interval $H_p$ of type $B$ chosen for $p\ge1$, so
$x\in D$ by \eqref{eq:treeD}. But for any fixed $r\in\N$ and
$j\ge N_r$, the step $p=\max\{r,j\}$ ensured $x\notin T_{r,j}$
by the closure condition on $W_p$. Hence
$x\notin\bigcup_r\limsup_j T_{r,j}$, a contradiction.
In using \eqref{eq:array} we needed just
\[
          \bigcup_r\limsup_j U_{r,j}\subseteq D,\qquad
                   D\subseteq\bigcup_r\limsup_j T_{r,j}.
\]
The first inclusion gave \eqref{eq:tree-cover} and allowed the
choice of $N_p$. The second is contradicted by $x$. Thus the argument
excludes every representation with the chosen density bounds, even
when the two limsups differ in individual rows.
\end{proof}

\section{Bounded functions and comparison of the classes}\label{sec:comparison}

To distinguish $\cD_{C_{\R}}$ from $\cD_{L^\infty_{\R}}$, we will
construct a bounded real function with uniformly bounded Fourier
partial sums whose divergence set is a dense null $G_\delta$.
By Theorem~\ref{thm:local}(i), no continuous function can have this
divergence set.

\begin{prop}\label{prop:bounded-example}
There is a real $f\in L^\infty(\T;\R)$ with
\[
        \|f\|_\infty\le1,\qquad
        \sup_{n\ge0}\|S_nf\|_\infty<\infty,\qquad
        D(f)\ \text{a dense null }G_\delta .
\]
\end{prop}
\begin{proof}
We construct smooth phases $A_j:\T\to[0,\infty)$ such that, for
each $x\in\T$ and $j\ge1$,
$0\le A_j(x)-A_{j-1}(x)\le1/j$. If $A_j(x)\to\infty$, the increments
tend to zero, so $\sin A_j(x)$ approaches both $1$ and $-1$ along
subsequences. Our goal is to choose orders $N_j$ so that
\[
 \sup_{N_{j-1}\le n<N_j}\|S_nf-\sin A_{j-1}\|_\infty\to0.
\]

Let $(r_k)_{k\ge1}$ be a countable dense sequence in $\T$. Put
$x_j=r_{1+\nu_2(j)}$, where $\nu_2(j)$ is the largest integer $s\ge0$
such that $2^s$ divides $j$. The indices
$j=2^{k-1}(2l+1)$, $l\in\N_0$, all have $x_j=r_k$, and their
reciprocals have divergent sum. Fix a smooth
$\phi:\R\to[0,1]$ supported in $(-1,1)$ with $\phi(0)=1$.
Start with $A_0=f_0=0$ and $N_0=0$. At step $j\in\N$, choose
$0<\delta_j<1/4$ so small that
\begin{equation}\label{eq:phase-delta}
       \delta_j\|A_{j-1}'\|_\infty\le1,\qquad
       (2N_{j-1}+1)\frac{2\delta_j}{j}\le2^{-j}.
\end{equation}
With $x-x_j$ represented in $[-1/2,1/2)$ define the smooth functions
\[
 \begin{aligned}
   v_j(x)&=j^{-1}\phi((x-x_j)/\delta_j),& A_j&=A_{j-1}+v_j,\\
   f_j&=\sin A_j,& w_j&=f_j-f_{j-1}.
 \end{aligned}
\]
Now choose an integer $N_j>N_{j-1}$ so large that
\begin{equation}\label{eq:phase-tail}
                \sup_{n\ge N_j}\|S_nf_j-f_j\|_\infty\le2^{-j}.
\end{equation}
This is possible since the smooth $f_j$ has absolutely summable Fourier
coefficients.

By \eqref{eq:phase-delta},
$\sum_j\|v_j\|_1\le\sum_j2\delta_j/j<\infty$.
Consequently the pointwise limit $A=\sum_jv_j$ is finite almost
everywhere. Define $f=\sin A$ there and $f=0$ on $\{A=\infty\}$.
We have $f_j\to f$ in $L^1$ by dominated convergence and
$\sum_j\|w_j\|_1<\infty$ since $|w_j|\le v_j$. For
$N_{j-1}\le n<N_j$ we therefore have
\begin{equation}\label{eq:phase-split}
 \begin{aligned}
 S_nf-f_{j-1}&=(S_nf_{j-1}-f_{j-1})+S_nw_j+\sum_{l>j}S_nw_l,\\
 \|S_nf-f_{j-1}\|_\infty
   &\le\|S_nf_{j-1}-f_{j-1}\|_\infty+\|S_nw_j\|_\infty
                             +\sum_{l>j}\|S_nw_l\|_\infty .
 \end{aligned}
\end{equation}
The identity holds in $\CC$, since $S_n:L^1\to\CC$ is bounded for
each fixed $n$. For $j>1$ the norm $\|S_nf_{j-1}-f_{j-1}\|_\infty$ is at most
$2^{1-j}$ by \eqref{eq:phase-tail}, and for $j=1$ it vanishes. For $l>j$ we have
$n<N_j\le N_{l-1}$, so
\[
       \|S_nw_l\|_\infty\le(2n+1)\|w_l\|_1
                \le(2N_{l-1}+1)\frac{2\delta_l}{l}\le2^{-l}.
\]

It remains to bound $\|S_nw_j\|_\infty$ uniformly in $n$. The
factor $2n+1$ used for $l>j$ may now be large compared with
$1/\delta_j$. We instead integrate by parts against a bounded
primitive of $D_n$. To estimate $\|w_j'\|_1$, note that
\[
 \|v_j'\|_1=\frac1{j\delta_j}
       \int_{-\delta_j}^{\delta_j}|\phi'(t/\delta_j)|\,\dd t
       =\frac1j\|\phi'\|_{L^1(\R)}.
\]
Differentiating the sine difference and using
$|\cos A_j-\cos A_{j-1}|\le v_j$ and \eqref{eq:phase-delta}, we obtain
\[
 \begin{aligned}
 w_j'&=(\cos A_j-\cos A_{j-1})A_{j-1}'+(\cos A_j)v_j',\\
 \|w_j'\|_1
     &\le\|A_{j-1}'\|_\infty\|v_j\|_1+\|v_j'\|_1
       \le\frac{2+\|\phi'\|_{L^1(\R)}}j .
 \end{aligned}
\]
Choose a cut point $y_0$ outside the support of $v_j$, hence of $w_j$.
On $[y_0,y_0+1]$, the primitive
$H(y)=\int_{y_0}^yD_n(x-t)\,\dd t$ has norm at most $C$ by
Lemma~\ref{lem:primitive}. Both endpoint values of $w_j$ vanish, so
integration by parts gives
\[
        |S_nw_j(x)|=
            \left|-\int_{y_0}^{y_0+1}H(y)w_j'(y)\,\dd y\right|
                 \le C\|w_j'\|_1\le C_\phi/j .
\]
This is uniform in $x,n$. Returning to \eqref{eq:phase-split}, we have
\begin{equation}\label{eq:phase-track}
 \sup_{N_{j-1}\le n<N_j}\|S_nf-f_{j-1}\|_\infty
               \le2^{1-j}+C_\phi/j+2^{-j}\longrightarrow0 .
\end{equation}
Since $|f_{j-1}|\le1$, all partial sums are uniformly bounded.
The intervals of orders are nonempty, consecutive and exhaust $\N_0$.
If $\sin A_j(x)$ converges, \eqref{eq:phase-track} gives the same
limit for $S_nf(x)$ since the index $j$ of the interval containing $n$
tends to infinity with $n$. Conversely, set $n=N_{j-1}$ in
\eqref{eq:phase-track}. Then $S_{N_{j-1}}f(x)-\sin A_{j-1}(x)\to0$,
so convergence of the full sequence forces convergence of $\sin A_j(x)$.

Suppose $A(x)=\infty$. For $t>0$ let $j(t)$ be the least $j\in\N$
with $A_j(x)\ge t$. Then $j(t)\to\infty$ as $t\to\infty$ and
\[
 0\le A_{j(t)}(x)-t\le v_{j(t)}(x)\le 1/j(t).
\]
Taking $t=\pi/2+2l\pi$ and $t=3\pi/2+2l\pi$ for $l\in\N$ gives
subsequences of $\sin A_j(x)$ tending to $1$ and $-1$, respectively.
If $A(x)<\infty$, then $\sin A_j(x)\to\sin A(x)$. Thus
\[
       D(f)=\{A=\infty\}=\bigcap_{b\in\N}\bigcup_{j\ge1}\{x:A_j(x)>b\}.
\]
The set is null by integrability of $A$ and is $G_\delta$ by
continuity of each $A_j$. At every $r_k$ the terms centered there give
\[
 A(r_k)\ge\sum_{l\ge0}v_{2^{k-1}(2l+1)}(r_k)
        =2^{1-k}\sum_{l\ge0}\frac1{2l+1}=\infty .
\]
Thus $D(f)$ contains a dense set, as required.
\end{proof}

\subsection{The two inclusion chains}

\begin{proof}[Proof of Theorem~\ref{thm:classes}]
We first verify the inclusions in \eqref{eq:chains} for pairs.
If $(D,K)\in\cP_A$, Theorem~\ref{thm:disc} supplies $F\in\AD$ for
which $D(\Re F)=D$ and $\UD(\Re F)=K$. This gives
$(D,K)\in\cP_{C_{\R}}$. For $1<p<q<\infty$ we have
\[
             C_{\R}\subseteq L^\infty_{\R}
                 \subseteq L^q_{\R}\subseteq L^p_{\R}
\]
by compactness and H\"older's inequality on the probability space
$(\T,m)$. The Fourier coefficients of any one function are unchanged
under these inclusions. Projecting the resulting pairs on their first
coordinate gives all the inclusions for single sets.

We now identify the examples that distinguish the classes in \eqref{eq:chains}.
\begin{enumerate}
\item Let $D$ be the set $\limsup_i B_{G_i}$ in \eqref{eq:treeD}.
By Theorem~\ref{thm:tree}, a function in $\CR$ with uniformly bounded
partial sums realizes $(D,\varnothing)$. The failure of the arc density condition
implies $D\notin\cD_A$ by Theorem~\ref{thm:disc}.
\item Let $E$ be the dense null $G_\delta$ in
Proposition~\ref{prop:bounded-example}. The bounded function
constructed there realizes $(E,\varnothing)$ with uniformly bounded
partial sums. Since $E$ is dense, Theorem~\ref{thm:local}(i) with
$P=\T$ gives $E\notin\cD_{C_{\R}}$.
\item Keep this same $E$. Theorem~\ref{thm:finitep} gives
$(E,E)\in\cP_{L^q_{\R}}$ for every finite $q>1$.
If a bounded function $f$ realized $(E,E)$, then $\UD(f)$ would
be dense while $D(f)\setminus\UD(f)$ would be empty, contrary to
Theorem~\ref{thm:obstruction}.
\end{enumerate}
The first two examples give strict inclusions in both rows.
The third gives a strict inclusion for pairs; its first coordinate
already belongs to $\cD_{L^\infty_{\R}}$.
This establishes the asserted strict inclusions in \eqref{eq:chains}.
\end{proof}

\subsection{Further questions}
Theorem~\ref{thm:disc} allows one to keep the exact set of divergence
while making all partial sums uniformly bounded. The analogous question
for continuous real functions is natural in view of
Theorem~\ref{thm:tree}. Given $f\in\CR$, does some $g\in\CR$ satisfy
\[
            D(g)=D(f),\qquad \sup_{n\ge0}\|S_ng\|_\infty<\infty ?
\]
Even prescribing $\UD(g)=\varnothing$ in Theorem~\ref{thm:geom} would
only give pointwise bounds.

For $1<p<q<\infty$, our results leave open whether either of the
following inclusions is strict.
\[
             \cD_{L^q_{\R}}\subseteq\cD_{L^p_{\R}},
            \qquad
             \cD_{L^\infty_{\R}}\subseteq\cD_{L^p_{\R}} .
\]
The partial sums in Appendix~\ref{sec:duality} are sampled on grids
of mesh $n^{-3}$. The test also uses $L^{p'}$ norms of finite
linear combinations of translates of $D_n$, where $1/p+1/p'=1$.
Can one characterize $\cD_{L^p_{\R}}$, $1<p\le\infty$, directly in
terms of lengths and locations of sets? Such a characterization
would answer the part of \cite[\S5, Problem~1]{Kar24} concerning
divergence sets in these spaces. Finally, for
continuous functions, can one simplify \eqref{eq:height} while retaining
both implications of Theorem~\ref{thm:geom}? The cancellation example
in \sect{sec:lengths} explains the difficulty with simply dropping a
layer from that formula.

\newpage

\bookmarksetup{startatroot}
\addtocontents{toc}{\protect\addvspace{3pt}}
\appendix

\section{An integer test on finite initial segments}\label{sec:integers}

We characterize $\cD_{C_{\R}}$ by a sequence of finite systems of
integer inequalities. On each dyadic partition we assign an integer
to each arc to record the size of the deviation of the partial sums
from a de la Vall\'ee Poussin mean. The inequalities test whether these
labels are compatible across levels. One infinite sequence of choices
must satisfy the tests for all finite initial segments.

We use differences of de la Vall\'ee Poussin means. Such differences
also occur in Grennberg's extraction of frequency intervals
\cite[proof of Theorem~3, pp.~316--318]{Grennberg}. We need a representation
that retains the constraints shared by consecutive intervals.

\subsection{Labels and matrices}
Choose strictly increasing integers $m_i\in\N$ for $i\ge1$, and put
\begin{equation}\label{eq:int-scale}
 M_i=2^{m_i},\qquad \cN_i=[M_i,M_{i+1})\cap\Z,\qquad
 L_i=M_{i+1}^3,\qquad R_i=8M_{i+1}.
\end{equation}
For $0\le v<L_i$, $v\in\Z$, use the half-open arc
$I_{i,v}=[v/L_i,(v+1)/L_i)$ modulo one. Let $v_i(x)$ be the unique
index with $x\in I_{i,v_i(x)}$. For each $I_{i,v}$ choose an integer
$b_{i,v}\in\{0,\ldots,i\}$. If $b_{i,v}<i$, choose also an order
$n_{i,v}\in\cN_i$ and a sign $\sigma_{i,v}\in\{-1,1\}$. Define
\begin{equation}\label{eq:int-D}
 D_b=\bigcup_{r\in\N_0}\limsup_{i\to\infty}
                 \ \bigcup_{v:\,b_{i,v}\le r}I_{i,v}.
\end{equation}
Thus $x\notin D_b$ exactly when $b_{i,v_i(x)}\to\infty$.

In the unrounded test the deviation at the left endpoint of an arc
is the difference between a partial sum and a de la Vall\'ee Poussin
mean. A label $b<i$ requires a deviation of modulus at least $2^{-b}$
with a prescribed sign at one chosen order. A label $b>0$ requires
all deviations in $\cN_i$ to have modulus at most $2^{1-b}$.
When $0<b<i$ both requirements apply. In the integer test the same
thresholds apply to the values computed with rounded cosines.
The matrices below impose both requirements on the same array of coefficients.

For $M\in\N$ let $w_M:\Z\to[0,1]$ be given by
$w_M(k)=\max\{0,\min\{1,2-|k|/M\}\}$. For $i,j\in\N$, $n\in\cN_i$
define the real trigonometric polynomial on $\T$
\begin{equation}\label{eq:int-K}
 K_{i,n;j}(x)=2\!\sum_{M_i<k<M_{i+1}}
 (\ind_{\{k\le n\}}-w_{M_i}(k))
 (w_{M_{j+1}}(k)-w_{M_j}(k))\cos(2\pi kx).
\end{equation}
All frequency indices here are integers. If $j\ge i+1$ then $k<M_j$,
so both weights in the second factor equal one. If $j\le i-2$ then
$k> M_i\ge2M_{j+1}$ and both are zero. Thus
\begin{equation}\label{eq:int-neighbors}
                  K_{i,n;j}=0\qquad(j\notin\{i-1,i\}).
\end{equation}

Fix $J\in\N$. The test through level $J$ uses $m_1,\ldots,m_{J+1}$.
The rows of the matrix are indexed by tuples $\rho=(i,v,n,\sigma,a)$
in a finite set $\cR_J$ defined as follows. For every $1\le i\le J$
and $0\le v<L_i$ put $b=b_{i,v}$ and include
\begin{enumerate}
\item if $b<i$, the row $(i,v,n_{i,v},\sigma_{i,v},2^{-b})$,
\item if $b>0$, all the rows $(i,v,n,\sigma,-2^{1-b})$ with
$n\in\cN_i$ and $\sigma=\pm1$.
\end{enumerate}
When $0<b<i$ we include both types of rows.
The columns are indexed by integers $1\le j\le J$, $0\le u<R_j$.
For the row $\rho=(i,v,n,\sigma,a)$ put
\begin{equation}\label{eq:int-A}
 a_\rho=a,\qquad
 A_{\rho,j,u}=\frac{\sigma\,2^{-j}}{R_j}
        K_{i,n;j}\left(\frac v{L_i}-\frac u{R_j}\right).
\end{equation}
We test whether
\begin{equation}\label{eq:int-real}
 \sum_{\rho\in\cR_J}a_\rho c_\rho\le
 \sum_{j=1}^J\sum_{u=0}^{R_j-1}
       \left|\sum_{\rho\in\cR_J} A_{\rho,j,u}c_\rho\right|
                  \qquad (c\in[0,\infty)^{\cR_J}).
\end{equation}
By \eqref{eq:int-neighbors}, the rows in one absolute value can come
from levels $j$ and $j+1$. Their contributions must be added with
their signs before taking the absolute value.

For the integer version set $P_i^*=2^{i+4}M_{i+1}$. At the dyadic
arguments in \eqref{eq:int-A}, replace each cosine in
\eqref{eq:int-K} by
\begin{equation}\label{eq:int-round}
             \frac{\lfloor P_i^*\cos(2\pi kx)\rfloor}{P_i^*}.
\end{equation}
Write $\wt K_{i,n;j}$ and $\wt A$ for the resulting values and matrix.
Multiply $\wt A$ and $(a_\rho)$ by the same least positive integer
clearing all denominators, to get an integer matrix $B$ and vector $b'$.
For this initial segment set
\[
        h=\#\cR_J,\qquad R=\max\{1,\max_{\rho,j,u}|B_{\rho,j,u}|\}.
\]
The integer test is
\begin{equation}\label{eq:int-integer}
 \sum_{\rho\in\cR_J} b'_\rho c_\rho\le
 \sum_{j=1}^J\sum_{u=0}^{R_j-1}
   \left|\sum_{\rho\in\cR_J}B_{\rho,j,u}c_\rho\right|
           \quad(c\in\{0,\ldots,h!R^h\}^{\cR_J}).
\end{equation}

\begin{thm}\label{thm:integer}
For $D\subseteq\T$ the following three conditions are equivalent.
\begin{enumerate}
\item There exists $f\in\CR$ with $D(f)=D$.
\item One can choose the scales, labels, orders and signs so that
$D_b=D$ and \eqref{eq:int-real} holds for every $J\ge1$.
\item One can choose the scales, labels, orders and signs so that
$D_b=D$ and \eqref{eq:int-integer} holds for every $J\ge1$.
\end{enumerate}
In each of (ii) and (iii) we choose one infinite sequence of scales,
labels, orders and signs before testing any $J$. The choices may differ
between (ii) and (iii). In (ii), for every prescribed positive summable
sequence $(\eps_j)$, the equivalence remains valid with $\eps_j$ in
place of $2^{-j}$ in \eqref{eq:int-A}. In either test we may require $m_j$ to exceed
any prescribed finite lower bound depending on
$j,m_1,\ldots,m_{j-1}$.
\end{thm}

\begin{example}\label{ex:first-grid}
Take $m_1=1$, $m_2=2$. Then $\cN_1=\{2,3\}$, $L_1=64$, $R_1=32$.
Only $k=3$ occurs in \eqref{eq:int-K}, and $w_2(3)=1/2$, $w_4(3)=1$.
Hence
\[
    K_{1,2;1}(x)=-\tfrac12\cos(6\pi x),\qquad
    K_{1,3;1}(x)= \tfrac12\cos(6\pi x).
\]
A label zero on any arc would give a row with $a_\rho=1$.
With $J=1$ and $c$ the unit vector of that row, the right side of
\eqref{eq:int-real} is at most $32(2^{-1}/32)(1/2)=1/4$.
Thus all labels at level one must be one. Every row then has $a_\rho<0$,
so \eqref{eq:int-real} holds for $J=1$.
\end{example}

\subsection{Sampling the deviations}
We first show that the maximum deviation over $\cN_i$ can be
recovered, up to a uniformly vanishing error, from a single grid point
in each $I_{i,v}$. Recall the kernels
$V_M=2\Phi_{2M}-\Phi_M$ for $M\in\N$ from Corollary~\ref{cor:head}.
By \eqref{eq:fejer} and uniform Fej\'er approximation,
\begin{equation}\label{eq:int-V}
   \wh V_M(k)=w_M(k),\qquad \|V_M\|_1\le3,\qquad
   \|V_M*f-f\|_\infty\longrightarrow0\quad(f\in\CR).
\end{equation}
For $i\in\N$ and $n\in\cN_i$ define $T_{i,n}:\CR\to\CR$ by
\begin{equation}\label{eq:int-T}
 \begin{aligned}
  T_{i,n}f(x)&=S_nf(x)-(V_{M_i}*f)(x)\\
  &=\sum_{M_i<|k|<M_{i+1}}
     (\ind_{\{|k|\le n\}}-w_{M_i}(k))\wh f(k)e(kx).
 \end{aligned}
\end{equation}
For $|k|\le M_i$ the two multipliers agree, and for $|k|\ge M_{i+1}$
they vanish since $n<M_{i+1}$ and $2M_i\le M_{i+1}$. In particular
\[
        \|(T_{i,n}f)'\|_\infty
        \le 2\pi\|f\|_\infty \sum_{|k|<M_{i+1}}|k|
        \le 2\pi M_{i+1}^2\|f\|_\infty .
\]
The points of $I_{i,v}$ are within $1/L_i$ of $v/L_i$.
Thus, with $H_{i,v}(f)=\max_{n\in\cN_i}|T_{i,n}f(v/L_i)|$,
\[
 \left|\max_{n\in\cN_i}|S_nf(x)-f(x)|-H_{i,v_i(x)}(f)\right|
 \le \|V_{M_i}*f-f\|_\infty+\frac{2\pi\|f\|_\infty}{M_{i+1}} .
\]
The error tends to zero uniformly, including at partition endpoints.
For every $j\in\N$, the consecutive ranges $\cN_i$ with $i\ge j$
partition the orders $n\ge M_j$. Thus
\[
 \sup_{n\ge M_j}|S_nf(x)-f(x)|
 =\sup_{i\ge j}\max_{n\in\cN_i}|S_nf(x)-f(x)|.
\]
Letting $j\to\infty$ and using the uniform error estimate gives
\begin{equation}\label{eq:int-detect}
       \Lambda_f(x)=\limsup_i H_{i,v_i(x)}(f)\qquad(x\in\T).
\end{equation}

\subsection{The same coefficients at two consecutive levels}
Use positive $\eps_j$ with $\sum_{j\ge1}\eps_j<\infty$ in place of
$2^{-j}$ for the real test. For a real array
$z=(z_{j,u})_{j\ge1,\,0\le u<R_j}$ with $|z_{j,u}|\le1$ put
\begin{equation}\label{eq:int-band}
 \begin{aligned}
 B_j&=V_{M_{j+1}}-V_{M_j},\\
 P_j(z;x)&=\frac{\eps_j}{R_j}\sum_{u=0}^{R_j-1}
                     z_{j,u}B_j(x-u/R_j),\qquad
 f_z(x)=\sum_{j\ge1}P_j(z;x)\quad(x\in\T).
 \end{aligned}
\end{equation}
Here $B_j$ denotes a trigonometric polynomial, distinguished by its
index from the integer matrix $B$ in \eqref{eq:int-integer}.
The nonzero frequencies of $B_j$ and $P_j(z;\cdot)$ satisfy
$M_j<|k|<2M_{j+1}$. We claim that $f_z\in\CR$ and that every unrounded
row at level $i\le J$ satisfies
\begin{equation}\label{eq:int-row}
    \sum_{j=1}^J\sum_{u=0}^{R_j-1} A_{\rho,j,u}z_{j,u}
                       =\sigma T_{i,n}f_z(v/L_i).
\end{equation}

We first establish uniform convergence of the series defining $f_z$.
For every $R\in\N$,
\begin{equation}\label{eq:int-grid}
    R^{-1}\sum_{u=0}^{R-1} e(ku/R)=\ind_{\{R\mid k\}}\quad(k\in\Z).
\end{equation}
Thus the average on the $R$-point grid of a polynomial of degree
less than $R$ equals its integral. For $1\le a\le2M_{j+1}$ the
average of $\Phi_a(x-u/R_j)$ over $u$ is one, since $a-1<R_j$.
Since each Fej\'er kernel is nonnegative and has grid average one,
the triangle inequality applied to the four kernels below gives
\[
 \begin{aligned}
 B_j&=2\Phi_{2M_{j+1}}-\Phi_{M_{j+1}}-2\Phi_{2M_j}+\Phi_{M_j},\\
 \|P_j(z;\cdot)\|_\infty
    &\le\eps_j\sup_{x\in\T}\frac1{R_j}
                  \sum_{u=0}^{R_j-1}|B_j(x-u/R_j)|\le6\eps_j.
 \end{aligned}
\]
This proves uniform convergence in \eqref{eq:int-band}.
By pairing frequencies $k$ and $-k$ in \eqref{eq:int-T} we obtain
$T_{i,n} B_j=K_{i,n;j}$. Each $T_{i,n}$ commutes with translations
and depends on only finitely many Fourier coefficients, so
\begin{equation}\label{eq:int-action}
 T_{i,n}f_z(x)=
 \sum_{\substack{j\in\{i-1,i\}\\ j\ge1}}
     \frac{\eps_j}{R_j}\sum_{u=0}^{R_j-1}
           z_{j,u} K_{i,n;j}(x-u/R_j).
\end{equation}
Here \eqref{eq:int-neighbors} leaves only $j=1$ when $i=1$.
Taking $x=v/L_i$ and multiplying by $\sigma$ gives \eqref{eq:int-row}.
The same coordinates $z_{j,u}$ occur at levels $j$ and $j+1$.

\begin{lem}\label{lem:int-recover}
For every $f\in\CR$ and every prescribed positive summable sequence
$(\eps_j)$ one can choose the integers $m_j$ and an array as in
\eqref{eq:int-band} such that
\begin{equation}\label{eq:int-recover}
                         f=V_{M_1}*f+f_z .
\end{equation}
The lower bounds on $m_j$ in Theorem~\ref{thm:integer} are allowed.
\end{lem}
\begin{proof}
It suffices to obtain
$P_j(z;\cdot)=V_{M_{j+1}}*f-V_{M_j}*f$ for every $j$. The partial
sum through $j=l$ will then be $V_{M_{l+1}}*f-V_{M_1}*f$, and
\eqref{eq:int-V} gives the desired limit.

Choose real trigonometric polynomials $Q_j$ with
$\|f-Q_j\|_\infty\le\eps_j/3$ by \eqref{eq:int-V}. Select $m_j$
successively, increasing and satisfying all the required lower bounds
as well as $M_j\ge\deg Q_j$. The zero polynomial is allowed, with degree
taken as zero. Since $\wh B_j(k)=0$ for $|k|\le M_j$,
\[
             B_j*f=B_j*(f-Q_j).
\]
Put $g_j=V_{2M_{j+1}}*(f-Q_j)$ and $z_{j,u}=g_j(u/R_j)/\eps_j$.
Then $\|g_j\|_\infty\le\eps_j$ and $|z_{j,u}|\le1$ by
\eqref{eq:int-V}. For each $k\in\Z$,
\[
 \begin{aligned}
 \wh{B_j*g_j}(k)
 &=\wh B_j(k)\wh V_{2M_{j+1}}(k)
     \big(\wh f(k)-\wh Q_j(k)\big)\\
 &=\wh B_j(k)\wh f(k).
 \end{aligned}
\]
Indeed, whenever $\wh B_j(k)\ne0$, we have $M_j<|k|<2M_{j+1}$.
The lower bound gives $\wh Q_j(k)=0$ and the upper bound gives
$\wh V_{2M_{j+1}}(k)=1$. Thus $B_j*g_j=B_j*f$.

For fixed $x\in\T$ the degree in $y$ of $B_j(x-y)g_j(y)$ is less
than $2M_{j+1}+4M_{j+1}<R_j$. By \eqref{eq:int-grid},
\[
 \begin{aligned}
 (B_j*f)(x)&=\int_\T B_j(x-y)g_j(y)\,\dm(y)\\
    &=\frac1{R_j}\sum_{u=0}^{R_j-1} B_j(x-u/R_j)g_j(u/R_j)=P_j(z;x).
 \end{aligned}
\]
This is the required identity for each $j$.
\end{proof}

The polynomial $V_{M_1}*f$ in \eqref{eq:int-recover} may affect the
first level. Its degree is less than $2M_1\le M_2$, so for $n\ge M_2$
we have $S_nf-f=S_nf_z-f_z$. Since $\Lambda_{f_z}=\Lambda_f$ everywhere, we can
choose labels using the deviations for $f_z$ or, in the integer
test, their rounded approximations from the same array $z$.

\subsection{Finite-dimensional separation and a common array}
We record the two finite-dimensional facts that justify the tests.
For a real matrix $B$ of size $h\times d$ with $h,d\in\N$ and
$a\in\R^h$, consider
\begin{equation}\label{eq:int-box}
       \langle a,c\rangle\le\|B^{\mathsf T}c\|_1
                                  \qquad(c\in[0,\infty)^h),
\end{equation}
where $\|\cdot\|_1$ denotes the sum of the absolute values.

\begin{lem}\label{lem:int-box}
Condition \eqref{eq:int-box} holds if and only if $Bz\ge a$
coordinatewise for some $z\in[-1,1]^d$. It suffices in
\eqref{eq:int-box} to test finitely many vectors determined by $B$.
When the entries of $B$ are integers of modulus at most $R$, where
$R\in\N$, one may use $\{0,\ldots,h!R^h\}^h$.
\end{lem}
\begin{proof}
For $c\ge0$, $Bz\ge a$ and $\|z\|_\infty\le1$ give
$\langle a,c\rangle\le\langle B^{\mathsf T}c,z\rangle\le
\|B^{\mathsf T}c\|_1$. Conversely, the convex set
\[
                     Y=B[-1,1]^d-[0,\infty)^h
\]
is closed as a sum of a compact set and a closed set. If $a\notin Y$,
a nearest point $y\in Y$ exists by minimizing in a sufficiently large
closed ball. Put $c=a-y$. Differentiating
$\|a-y-t(v-y)\|_2^2$ at $t=0$ from the right for $v\in Y$ gives
$\langle c,v-y\rangle\le0$. Thus
\[
   \langle c,a\rangle=\langle c,y\rangle+\|c\|_2^2
                   >\sup_{v\in Y}\langle c,v\rangle .
\]
The finite supremum forces $c\ge0$ since $Y$ contains every negative
coordinate ray from $y$. Maximization over the box now gives
$\sup_{v\in Y}\langle c,v\rangle=\|B^{\mathsf T}c\|_1$ by choosing
the sign in each coordinate. This contradicts \eqref{eq:int-box}.

To see that a finite list suffices, normalize $c\ne0$ by
$\sum_{l=1}^h c_l=1$. On this simplex impose, for each choice of
$\eta\in\{-1,1\}^d$, the additional inequalities
\[
             \eta_q(B^{\mathsf T}c)_q\ge0,\qquad 1\le q\le d.
\]
These compact polytopes cover the simplex: take $\eta_q$ to be the
sign of $(B^{\mathsf T}c)_q$ when it is nonzero and either sign
otherwise. On the polytope for $\eta$ the excess is linear in $c$:
\[
 \langle a,c\rangle-\|B^{\mathsf T}c\|_1
 =\langle a,c\rangle-\sum_{q=1}^d\eta_q(B^{\mathsf T}c)_q
 =\langle a-B\eta,c\rangle .
\]
If its maximum
is positive, we may take a maximizer with $h$ independent active
equations including the normalization. Here an active constraint is one
that holds with equality. If the
active equations at a maximizer have rank less than $h$, choose a
nonzero direction annihilated by all their normals. Small moves in
either direction are feasible, so the linear functional is constant
along the resulting segment. Since the polytope is bounded, we reach
a new active constraint at an endpoint. Its normal has nonzero
pairing with the chosen direction and is therefore independent of
the previous normals. Repeating
gives the asserted rank. Only finitely many such systems of equations
can occur.

For the integer assertion let $U$ be the resulting invertible coefficient
matrix. Its rows are the normalization row $(1,\ldots,1)$, coordinate
rows from $c_l=0$, or signed columns of $B$ written as rows.
The right side consists of zeros and one unit entry. Let $U_l$ be
obtained by replacing column $l$ of $U$ by this right side. Cramer's
rule and $c_l\ge0$ give
\[
 |\det U|c_l=|\det U_l|\in\Z,\qquad
 |\det U_l|\le h!R^h,
\]
since the determinant has $h!$ terms with $h$ factors of modulus
at most $R$. Multiplying $c$ by $|\det U|>0$ preserves the strict
violation by homogeneity. Hence a violation
is always detected in the stated integer box.
\end{proof}

For \eqref{eq:int-A} with the original weights, the entries are
algebraic since all cosines are real parts of roots of unity.
For \eqref{eq:int-integer} even the floors in \eqref{eq:int-round}
can be computed using only integers. Given $P\in\N$ and a dyadic $t\in[0,1)$,
seek the largest integer $l\in[-P,P]$ such that
$\cos(2\pi t)\ge l/P$. More generally, to compare $\cos(2\pi t)$ with
$v\in\Q$, handle the quarter points $0,1/4,1/2,3/4$ directly. At all other
points the sign follows from $d(t,0)<1/4$ or $d(t,0)>1/4$. If $v=0$ or the
signs differ this decides the comparison. For equal nonzero signs,
compare
\[
                    \cos(2\pi\cdot2t)\quad\text{with}\quad 2v^2-1
\]
using the double-angle identity. Retain the direction for two positive
numbers and reverse it for two negative ones, preserving equality.
Replace $t$ by $2t\bmod1$ at each step, halving its reduced
denominator. All
rational operations and comparisons can be carried out by clearing
denominators.

\begin{proof}[Proof of Theorem~\ref{thm:integer}]
We first turn either finite test into inequalities for one infinite
array. We then compare the deviations measured by these inequalities
with the unrounded quantities in \eqref{eq:int-detect}.

Fix $J\in\N$. For (ii), Lemma~\ref{lem:int-box} applied to
\eqref{eq:int-real} gives the equivalent condition $Az^{(J)}\ge a$
for some $z^{(J)}$ with entries in $[-1,1]$. For (iii) restore the
weights $\eps_j=2^{-j}$ and let $d_J$ be the positive integer used
to clear denominators. Apply the integer assertion of
Lemma~\ref{lem:int-box} to $B=d_J\wt A$ and $b'=d_Ja$. On the same
box of possible $z^{(J)}$, the resulting inequalities are
\[
 Bz^{(J)}\ge b'
 \quad\Longleftrightarrow\quad d_J\wt A z^{(J)}\ge d_Ja
 \quad\Longleftrightarrow\quad \wt A z^{(J)}\ge a .
\]
Thus the dependence of $d_J$ on $J$ disappears before we compare
different levels.

Suppose the chosen test holds for every $J$. Extend each solution
$z^{(J)}$ by zero for $j>J$.
Solutions for successive $J$ need not agree on the columns they
share. To obtain a single array, first extract a subsequence along
which the $R_1$ coordinates with $j=1$ converge, using compactness
of $[-1,1]^{R_1}$. From it extract a further subsequence for $j=2$,
and continue. Take $J_l$ to be the $l$th index of the $l$th
subsequence. For each fixed $j$ the tail with $l\ge j$ belongs to
the $j$th subsequence, so $J_l\to\infty$ and there is an array $z$ with
\[
 z^{(J_l)}_{j,u}\longrightarrow z_{j,u}\in[-1,1]
       \qquad(j\ge1,\ 0\le u<R_j).
\]
For a fixed row $\rho$ of level $i$, the same inequality occurs for
every $J\ge i$ after canceling the common factor in (iii).
By \eqref{eq:int-neighbors} it involves only the finite groups of
coordinates with $j\in\{i-1,i\}\cap\N$. This remains true after rounding since
the multipliers in \eqref{eq:int-K} are unchanged. The inequalities
are closed, so the limiting array satisfies every row. Conversely, an
array satisfying every row restricts to a solution at each $J$.

For both tests form $f_z$ by \eqref{eq:int-band} with the original
polynomials $B_j$. Let $G_{i,n,v}(z)$ be the right side of
\eqref{eq:int-action} at $x=v/L_i$, using $K$ in case (ii) and
$\wt K$ in case (iii). Set
\[
        H^*_{i,v}(z)=\max_{n\in\cN_i}|G_{i,n,v}(z)|.
\]
For (ii) this is $H_{i,v}(f_z)$. For (iii) each cosine changes by
at most $1/P_i^*$, both multipliers in \eqref{eq:int-K} have modulus
at most one, and there are fewer than $M_{i+1}$ summands. Hence, at
all the grid arguments,
\[
 \begin{aligned}
 |\wt K_{i,n;j}-K_{i,n;j}|&\le 2M_{i+1}/P_i^*=2^{-i-3},\\
 |G_{i,n,v}(z)-T_{i,n}f_z(v/L_i)|
          &\le 2^{-i-3}\sum_{j\ge1}2^{-j}=2^{-i-3},\\
 |H^*_{i,v}(z)-H_{i,v}(f_z)|&\le2^{-i-3}.
 \end{aligned}
\]
The middle inequality uses $R_j^{-1}\sum_u|z_{j,u}|\le1$.
Consequently in both cases
\begin{equation}\label{eq:int-limit}
                \limsup_i H^*_{i,v_i(x)}(z)=\Lambda_{f_z}(x)
                                                    \quad(x\in\T).
\end{equation}

Suppose first that the common array satisfies all the rows.
By \eqref{eq:int-row} and the definition of $G_{i,n,v}(z)$,
\begin{equation}\label{eq:int-targets}
 \begin{aligned}
 b_{i,v}<i\ &\Longrightarrow\
 H^*_{i,v}(z)\ge \sigma_{i,v}G_{i,n_{i,v},v}(z)\ge2^{-b_{i,v}},\\
 b_{i,v}>0\ &\Longrightarrow\ H^*_{i,v}(z)\le2^{1-b_{i,v}}.
 \end{aligned}
\end{equation}
For the upper bound use both signs at every order. If $x\in D_b$,
some fixed $r\in\N_0$ has $b_{i,v_i(x)}\le r$ for infinitely many
$i>r$. Along these indices \eqref{eq:int-targets} gives a lower bound
$2^{-r}$. For $x\notin D_b$ the labels tend to infinity and the upper
bound tends to zero. By \eqref{eq:int-limit}, $D(f_z)=D_b$.

Conversely, given $f\in\CR$, apply Lemma~\ref{lem:int-recover} for
the weights in the chosen test. For each $i,v$ write $H=H^*_{i,v}(z)$
and choose
\[
 b_{i,v}=
 \begin{cases}
 0,& H\ge1,\\
 i,& H<2^{1-i},\\
 b,& 2^{-b}\le H<2^{1-b},\quad 1\le b<i .
 \end{cases}
\]
The possibilities are disjoint and exhaustive, including $i=1$.
For $b_{i,v}<i$ choose a maximizing order and the sign giving
$\sigma_{i,v}G_{i,n_{i,v},v}(z)=H$. Every row is now satisfied, and
the preceding argument yields $D_b=D(f_z)=D(f)$. This proves both
equivalences. The labels in (iii) have been chosen afresh from the
rounded values, since the rounding can move a number across a threshold.
\end{proof}

\section{A duality test for \texorpdfstring{$L^p$}{Lp} functions}\label{sec:duality}

Fix $1<p\le\infty$ and let $p'$ be the conjugate exponent, so that
$1/p+1/p'=1$ and $p'=1$ when $p=\infty$. We characterize
$(D,K)\in\cP_{L^p_{\R}}$ by sampling each partial sum of positive
order on a finite grid. The criterion involves the $L^{p'}$ norms of
finite linear combinations of translates of Dirichlet kernels.

For $n\in\N$ and integers $0\le v<n^3$ put $x_{n,v}=v/n^3$.
Given a table of integers $b_{n,v}$ write
\[
             s_{n,v}=b_{n,v}/n,\qquad
             s_n(x)=s_{n,\lfloor n^3x\rfloor}\quad(0\le x<1).
\]
These formulas define $s_n:\T\to\R$ using the indicated representatives.

\begin{prop}\label{prop:duality}
Let $1<p\le\infty$ and $D,K\subseteq\T$. Then
$(D,K)\in\cP_{L^p_{\R}}$ if and only if
there is a table as above satisfying
\begin{equation}\label{eq:dual-kernel}
 \left|\sum_{n,v}c_{n,v}s_{n,v}\right|
 \le\left\|\sum_{n,v}c_{n,v}D_n(x_{n,v}-\cdot)\right\|_{L^{p'}(\T)}
       +\sum_{n,v}\frac{|c_{n,v}|}{n}
\end{equation}
for every finitely supported rational array $(c_{n,v})$, and
\begin{equation}\label{eq:dual-D}
 \begin{aligned}
  D&=\{x\in\T:(s_n(x))_{n\ge1}\text{ does not converge in }\R\},\\
  K&=\{x\in\T:\sup_{n\ge1}|s_n(x)|=\infty\}.
 \end{aligned}
\end{equation}
For $\cD_{L^p_{\R}}$ one drops the condition on $K$.
\end{prop}
\begin{proof}
For $f\in L^p_{\R}$, the sets $D(f)$ and $\UD(f)$ are unchanged
when we divide $f$ by $\max\{1,\|f\|_p\}$. We may therefore use the closed unit ball
$\mathcal B_p$ of $L^p_{\R}$. Our first goal is to show that
\eqref{eq:dual-kernel} is equivalent to the existence of a single
$f\in\mathcal B_p$ satisfying
\begin{equation}\label{eq:dual-samples}
       |S_nf(x_{n,v})-s_{n,v}|\le 1/n
                  \qquad(n\ge1,\ 0\le v<n^3).
\end{equation}
For any given $f\in\mathcal B_p$ we can obtain such a table by choosing
$b_{n,v}$ to be a nearest integer to $n S_nf(x_{n,v})$.

Assuming \eqref{eq:dual-samples}, write $\sum_{n,v}c_{n,v}s_{n,v}$ as
\[
 \int_\T f(y)\sum_{n,v}c_{n,v}D_n(x_{n,v}-y)\,\dm(y)
       +\sum_{n,v}c_{n,v}\big(s_{n,v}-S_nf(x_{n,v})\big).
\]
H\"older's inequality for the integral and the triangle inequality for
the error give the claimed bound.

Conversely, identify $L^p_{\R}$ with the dual of $L^{p'}_{\R}$.
Here $1\le p'<\infty$, and in particular $(L^1_{\R})^*=L^\infty_{\R}$.
By the Banach--Alaoglu theorem $\mathcal B_p$ is weak-star compact.
Each sample is weak-star continuous since it is a pairing with
$D_n(x_{n,v}-\cdot)\in L^{p'}_{\R}$. For a finite set $I$ of index pairs
consider the compact convex set in $\R^I$
\[
 Y_I=\{(S_nf(x_{n,v}))_{(n,v)\in I}: f\in\mathcal B_p\}
                 +\prod_{(n,v)\in I}[-1/n,1/n].
\]
Membership of $(s_{n,v})_{(n,v)\in I}$ in $Y_I$ means exactly that
one function in $\mathcal B_p$ satisfies \eqref{eq:dual-samples} on
all of $I$. To prove membership, fix $c\in\R^I$ and put
$g_c=\sum_{(n,v)\in I}c_{n,v}D_n(x_{n,v}-\cdot)$. The function and
the coordinate errors in the definition of $Y_I$ can be chosen
independently. Thus
\[
 \begin{aligned}
 \max_{y\in Y_I}\langle c,y\rangle
 &=\max_{f\in\mathcal B_p}\int_\T f g_c\,\dm
   +\sum_{(n,v)\in I}\max_{|t|\le1/n}c_{n,v}t\\
 &=\|g_c\|_{p'}+\sum_{(n,v)\in I}\frac{|c_{n,v}|}{n}.
 \end{aligned}
\]
The last equality uses the dual norm formula, also valid for $p'=1$
where $f=\sgn g_c$ attains the maximum. Both sides of
\eqref{eq:dual-kernel} are continuous in the finitely many coordinates
of $c$, so the inequality extends from $\Q^I$ to $\R^I$. If the
sample vector lay outside $Y_I$, take a nearest point $y_0\in Y_I$
and put $c=(s_{n,v})_{(n,v)\in I}-y_0$. As in the proof of
Lemma~\ref{lem:int-box}, minimizing the squared distance along
each segment from $y_0$ to $y\in Y_I$ gives
$\langle c,y-y_0\rangle\le0$. Since $c\ne0$, we would have
\[
 \sum_{(n,v)\in I}c_{n,v}s_{n,v}
 =\langle c,y_0\rangle+\|c\|_2^2>
 \max_{y\in Y_I}\langle c,y\rangle ,
\]
contrary to \eqref{eq:dual-kernel}.

We have now solved \eqref{eq:dual-samples} on every finite $I$,
possibly with different functions. Each individual inequality defines
a weak-star closed subset of $\mathcal B_p$. Since every finite
intersection is nonempty, compactness gives one $f$ satisfying all
the inequalities simultaneously.

Finally, $|\wh f(k)|\le\|f\|_1\le1$ for all $k\in\Z$, so
\[
    \|(S_nf)'\|_\infty\le2\pi\sum_{|k|\le n}|k|
              =2\pi n(n+1)\le4\pi n^2\quad(n\ge1).
\]
For $v=\lfloor n^3x\rfloor$ we have $d(x,x_{n,v})\le n^{-3}$.
The derivative bound and \eqref{eq:dual-samples} give
\[
           \sup_{x\in\T}|S_nf(x)-s_n(x)|
                     \le 4\pi n^2 n^{-3}+1/n\longrightarrow0 .
\]
Thus at every $x\in\T$ the sequences $(S_nf(x))_{n\ge1}$ and
$(s_n(x))_{n\ge1}$ converge or diverge together, and one is bounded
if and only if the other is. Adding $S_0f(x)$ as the initial term
preserves both properties. Hence
\eqref{eq:dual-D} gives exactly $D(f)$ and $\UD(f)$.
\end{proof}

\bigskip

\subsection*{Acknowledgement}
During the preparation of the manuscript, the authors used ChatGPT for assistance. 
The authors take responsibility for the mathematical arguments and the final content of the paper.

\clearpage
\bibliographystyle{abbrv}
\bibliography{references}
\end{document}